\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=28mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{weillemma}{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sw}{Sw}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\red}{red}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Rec}{Rec}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Fr}{Fr}

\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}
\newcommand{\Lpsi}[1]{\mathcal L_\psi\!\left(#1\right)}
\newcommand{\Ktwo}[1]{\mathcal K_2\!\left(#1\right)}
\newcommand{\Gpsi}{\mathcal G_\psi}

\title[Stationary reduction for local Fourier transforms]{Stationary reduction for local Fourier transforms}
\author{Fukuhiro Ueda}
\address{Research Institute for Mathematical Sciences, Kyoto University, Kyoto 606--8502, Japan}
\email{fueda@kurims.kyoto-u.ac.jp}
\date{}
\begin{document}
\begin{abstract}
We prove a stationary reduction formula for local Fourier transforms over Laurent-series fields with perfect residue fields of positive characteristic, with a view to local constructions of the local Langlands correspondence. After finite taming, the transform is the invariant part of a tame contribution and induced compactly supported cohomology of residue Artin--Schreier sheaves, with explicit arithmetic descent. The formula applies to continuous finite-dimensional coefficients, including nonsplit extensions of representations, and to Weil coefficients over finite residue fields. The residue degrees are not restricted to the quadratic case, so degenerate stationary points in every positive characteristic are included. We evaluate the quadratic and additive-polynomial residue terms, including the characteristic-two cases, and obtain the classical local Fourier formulas as specializations.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

\subsection{Main result}

The purpose of this paper is to provide a general local Fourier theorem for local constructions of the local Langlands correspondence for $\GL_n$. The author's construction for $\GL_3$ in equal characteristic three leads to the local Fourier transform of a tamely induced rank-one representation, with transformed rank three. Comparing its local factors requires the full Galois representation, including the inertia and residue-field actions. Theorem~\ref{thm:main} gives a stationary reduction formula for such calculations without a quadratic nondegeneracy hypothesis.

Let $k$ be a perfect field of characteristic $p>0$, put $F=k((x))$,
and let $G_F$ be its absolute Galois group. Fix a prime $\ell\ne p$,
a finite extension $L/\Q_\ell$, and a nontrivial additive character
$\psi:\F_p\to L^\times$. For a continuous finite-dimensional
$L$-representation $V$ of $G_F$, choose a finite Galois extension
$E/F$ such that $T=V|_{G_E}$ is tame, and put $H=\Gal(E/F)$.
Write $\check F=k((t))$ for the target field, and fix an algebraic
closure $\bar k$ of $k$. On the slope domain of each local Fourier
functor, the formula is
\[
 \mathfrak F_\tau(V)\simeq
 \left(B_\tau(E,T)\oplus
 \bigoplus_{[D]}\Ind_{G_{\check F_D}}^{G_{\check F}}M_D(T)\right)^H.
\]
Here $B_\tau(E,T)$ is the transform of the tame part of
$\Ind_{G_E}^{G_F}T$, and the sum is over target Galois orbits of
stationary disks, with their residue branches. The field
$\check F_D$ is fixed by the stabilizer of $D$. If $M/\check F_D$
splits the disk and its residue data, its component has the form
\[
 M_D(T)|_{G_M}\simeq T(c_D)\otimes_L
 \Lpsi{\xi b(c_D)}\otimes_L
 H_c^1(\A^1_{\bar k},\Lpsi{P_D}).
\]
In a uniformizer $v$ of $E$, the disk has coordinate
$v=c_D+s_DY$. The source and target affine coordinates are $b$
and $\xi$, the Fourier kernel is $\Lpsi{\xi b}$, and $P_D$ is
the reduced residue of the phase after subtracting its value at
$c_D$. The factor $T(c_D)$ is the evaluation of the tame
coefficient at $v=c_D$. Section~\ref{sec:main} specifies these
objects and their descent maps. The residue cohomology has dimension
$\deg P_D-1$, which need not be one.

The isomorphism retains nonsplit coefficient extensions and the
arithmetic descent of each component. When $k$ is finite it also
holds for Weil representations with their prescribed Frobenius
operators. Characteristic two is of particular interest for the
intended study of $\GL_4$: the ordinary second derivative of a
one-variable polynomial is identically zero, and every stationary
reduced residue polynomial has odd degree at least three. When the
residue curve is of additive-polynomial type,
Section~\ref{sec:char-two} evaluates its cohomology by length-two
Witt characters under the stated rationality hypothesis.

\subsection{Previous results}

Laumon developed the local Fourier transform and proved its exactness, inversion, rank and ramification formulas, together with the determinant formula relating local Fourier transforms to local epsilon factors~\cite[Sections~2.4--2.6 and Theorem~3.6.2]{Lau87}. Abbes and Saito computed local Fourier transforms by dilatations and nearby cycles~\cite{AS10}; in the Legendre setting their formulas involve Artin--Schreier--Witt characters and quadratic Gauss factors~\cite[Theorems~3.7 and~3.9]{AS10}. Fu proved explicit formulas for power-map inductions for the three local Fourier transforms~\cite[Theorems~0.1--0.4]{Fu10}. Rojas-Le\'on proved the geometric Katz--Radon identities~\cite[Theorems~2.2, 4.1 and~4.5]{RL12} and further explicit formulas via local multiplicative convolution~\cite[Corollaries~7--8]{RL18}.

Laumon, following Malgrange, recorded conjectural explicit formulas in the Legendre setting~\cite[Section~2.6.3]{Lau87}. Fu proved corrected forms for power-map inductions and asked how far the restrictions on the pole order and the prime-to-characteristic hypotheses could be removed~\cite[Introduction]{Fu10}. Abbes and Saito interpret their ramification condition as the analogue of nondegeneracy in stationary phase and point out that a local Fourier transform need not be monomial, that is, induced from a one-dimensional representation of an open subgroup, so a Legendre triple need not exist~\cite[Sections~1.5--1.6]{AS10}.

For additive-polynomial curves, van der Geer and van der Vlugt introduced the basic family~\cite{GV92}. Takeuchi and Tsushima described the relevant cohomology by Heisenberg groups and evaluated its Frobenius factors~\cite{TT24}, while Tsushima used this cohomology to construct local Weil representations~\cite{Tsu24}. Ito, Tatematsu and Tsushima obtained the odd-characteristic Frobenius formulas~\cite{ITaT24}. Ito, Takeuchi and Tsushima determined the characteristic-two character lines and twists by Witt Lang torsors~\cite{ITT26L} and obtained additive-isogeny formulas in both characteristics~\cite{ITT26A,ITT26O}.

\subsection{Main ingredients of the proof}

Sections~\ref{sec:centres}--\ref{sec:faces} determine the stationary centres by polynomial equations. A finite Taylor bound proves termination and a root count determines the sum of the dimensions of the residue cohomology groups. In Section~\ref{sec:geometry}, the disks extend to disjoint affine lines in the special fibre of a proper model; nearby cycles and extension by zero give split maps from their compactly supported cohomology to the local Fourier stalk. Section~\ref{sec:ramification} identifies a positive ramification quotient acting nontrivially on each stationary summand and trivially on the tame contribution. Orthogonality and the rank formula then show that these summands exhaust the stalk. Section~\ref{sec:descent} defines the arithmetic actions by transport of coordinates and Artin--Schreier torsors, and compares taming covers by restriction and trace.

\subsection{Organization of the paper}

Section~\ref{sec:main} states the stationary-reduction theorem and fixes the local Fourier conventions. Sections~\ref{sec:tame}--\ref{sec:descent} prove the theorem. Sections~\ref{sec:legendre}--\ref{sec:radon} recover the classical quadratic, Legendre, power-map and Katz--Radon formulas. Sections~\ref{sec:additive}--\ref{sec:tsushima} treat additive-polynomial residue curves and the associated Weil representations. Section~\ref{sec:epsilon} gives the determinant and local epsilon-factor formula.

\section{Local Fourier functors and stationary reduction}\label{sec:main}

\subsection{Artin--Schreier sheaves}\label{sec:coefficients}

Let $k$ be a perfect field of characteristic $p>0$ and let $\ell\ne p$ be a prime. Choose a finite extension $L/\Q_\ell$ containing a primitive $p$-th root of unity, and fix a nontrivial additive character $\psi:\F_p\to L^\times$. Fix an algebraic closure $\bar k$ of $k$. For a field $K$, write $G_K=\Gal(K^{\mathrm{sep}}/K)$ for its absolute Galois group, with a chosen separable closure $K^{\mathrm{sep}}$. We write $L_X$ for the constant $L$-sheaf on a scheme $X$, and usually omit the subscript when its base is specified.
Write $\operatorname{Rep}_L(G_K)$ for the category of continuous
finite-dimensional $L$-representations of $G_K$, with $G_K$-equivariant
$L$-linear maps. A coefficient on $\Spec K$ means an object of this
category, identified with its associated lisse sheaf.

Let $X$ be a $k$-scheme and let $f\in\Gamma(X,\mathcal O_X)$ be a regular function. Define the finite \'etale cover
\[
 \pi_f:Y_f=\operatorname{Spec}_X\bigl(\mathcal O_X[z]/(z^p-z-f)\bigr)
       \longrightarrow X.
\]
It is an $\F_p$-torsor: for $a\in\F_p$, define
$\tau_a:Y_f\to Y_f$ to be the $X$-automorphism characterized by
$\tau_a^*(z)=z+a$. These automorphisms act simply transitively on each
geometric fibre. Let $(\pi_f)_*$ be the direct-image functor from
\'etale $L$-sheaves on $Y_f$ to \'etale $L$-sheaves on $X$; since $\pi_f$
is finite \'etale of degree $p$, $(\pi_f)_*L_{Y_f}$ is a lisse $L$-sheaf
of rank $p$. Since $\pi_f\circ\tau_a=\pi_f$, pullback by $\tau_a$ on sections induces
an $L$-linear automorphism
\[
 T_a:(\pi_f)_*L_{Y_f}\longrightarrow(\pi_f)_*L_{Y_f}
\]
of sheaves on $X$. Define
\[
 e_\psi=\frac1p\sum_{a\in\F_p}\psi(a)^{-1}T_a
 \in\operatorname{End}_X\bigl((\pi_f)_*L_{Y_f}\bigr).
\]
Character orthogonality gives $e_\psi^2=e_\psi$. Define
\[
 \Lpsi{f}=\operatorname{Im}(e_\psi)\subset(\pi_f)_*L_{Y_f}.
\]
Thus $\Lpsi{f}$ is the rank-one lisse summand on which every $T_a$ acts
by $\psi(a)$. For a field
$K/k$ and $f\in K$, the same notation denotes the corresponding
one-dimensional $G_K$-representation on $\Spec K$. For a smooth
integral curve $C/k$, a rational function $f\in k(C)$, and a closed
point $c\in C$, put
$F_c=\operatorname{Frac}(\widehat{\mathcal O}_{C,c})$. If
$U\subset C$ is the open set where $f$ is regular, define the local
representation of $\Lpsi{f}$ at $c$ to be its pullback along
$\Spec F_c\to U$, viewed as a one-dimensional $G_{F_c}$-representation.
We abbreviate
$\mathcal L_\psi=\Lpsi{u}$ on $\A^1_k$ with coordinate $u$.
For $h\in\Gamma(X,\mathcal O_X)$, the function $h^p-h$ is called
an Artin--Schreier coboundary: the substitution $z\mapsto z-h$ identifies the covers
for $f+h^p-h$ and $f$, and hence their character sheaves.

\subsection{Kummer sheaves}\label{sec:kummer}

For $m\ge1$ prime to $p$, put
$\mu_m(\bar k)=\{\zeta\in\bar k^\times:\zeta^m=1\}$ and define
\[
 [m]:\mathbb G_{m,z,\bar k}\longrightarrow\mathbb G_{m,y,\bar k},
 \qquad [m]^*(y)=z^m.
\]
For $\zeta\in\mu_m(\bar k)$, define
$d_\zeta:\mathbb G_{m,z,\bar k}\to\mathbb G_{m,z,\bar k}$ to be the
$\mathbb G_{m,y,\bar k}$-automorphism characterized by
$d_\zeta^*(z)=\zeta z$. Pullback of sections induces
$T_\zeta:[m]_*L\to[m]_*L$.
For a character $\chi:\mu_m(\bar k)\to L^\times$, define
\[
 e_\chi=\frac1m\sum_{\zeta\in\mu_m(\bar k)}
              \chi(\zeta)^{-1}T_\zeta
       \in\operatorname{End}_{\mathbb G_{m,y,\bar k}}([m]_*L),
 \qquad \mathcal K_\chi=\operatorname{Im}(e_\chi).
\]
This is a rank-one lisse sheaf on the target multiplicative group.
It descends to each intermediate field $k\subset k_0\subset\bar k$
over which $\chi$ is Galois-invariant; evaluation at the point $z=1$
trivializes its fibre at $y=1$.
For a $k_0$-scheme $X$ and $f\in\Gamma(X,\mathcal O_X)^\times$, let
$\varphi_f:X\to\mathbb G_{m,y,k_0}$ be the unique morphism satisfying
$\varphi_f^*(y)=f$, and define
$\mathcal K_\chi(f)=\varphi_f^*\mathcal K_\chi$, a sheaf on $X$.
For $X=\Spec K$, with $K/k_0$ a field and $f\in K^\times$, this
is a one-dimensional $G_K$-representation.

\subsection{\'Etale cohomology, Frobenius, and Tate twists}\label{sec:cohomology}

For a finite-type $k$-scheme $X$ and a constructible $L$-complex
$\mathcal U$ on $X$, write $H_c^i(X_{\bar k},\mathcal U)$ for compactly
supported \'etale cohomology and $H^i(X_{\bar k},\mathcal U)$ for
ordinary cohomology.

For $k=\F_q$, let $\Frob_k\in G_k$ denote geometric Frobenius,
the inverse of $a\mapsto a^q$ on $\bar k$. On the cohomology groups
above, it acts through the natural $G_k$-action determined by
$X$ and $\mathcal U$ over $k$. For $f\in\Gamma(X,\mathcal O_X)$,
a finite extension $k'/k$, and $u\in X(k')$, the action of
$\Frob_{k'}$ on the stalk of $\Lpsi{f}$ at $u$ is multiplication by
$\psi(\Tr_{k'/\F_p}f(u))$.
Let $\mu_{\ell^n}$ denote the sheaf of $\ell^n$th roots of unity,
with transition maps given by raising to the $\ell$th power. The Tate
twist is $L(1)=(\varprojlim_n\mu_{\ell^n})\otimes_{\Z_\ell}L$;
$L(j)$ denotes its tensor powers or duals for $j\in\Z$, and
$\mathcal U(j)=\mathcal U\otimes_L L(j)$.

\subsection{Ramification and local Fourier functors}\label{sec:fourier-conventions}

For a henselian discretely valued field $K$, write $\mathcal O_K$
for its valuation ring, $k_K$ for its residue field, and $\ord_K$
for the valuation normalized to take value one on a uniformizer.
For a finite extension $M/K$, write $e(M/K)$ for its ramification
index. When $k_K$ is perfect, write $I_K$ and $P_K$ for inertia and
wild inertia, and $G_K^a$ for the upper-numbering ramification groups.
For a coefficient $V$ on $\Spec K$, the break decomposition is
$V=\bigoplus_{a\ge0}V(a)$, where $V(0)=V^{P_K}$ and, for $a>0$,
$V(a)^{G_K^u}=0$ for $0<u\le a$ and $V(a)^{G_K^u}=V(a)$ for $u>a$.
The numbers $a$ with $V(a)\ne0$ are the slopes. Put
$\rk V=\dim_LV$ and $\Sw_K(V)=\sum_a a\dim_LV(a)$; write $\Sw V$
when the field is understood. A coefficient is tame if $P_K$ acts
trivially. A finite-order character of $I_K/P_K$ factors through
$g\mapsto g(\varpi_K^{1/m})/\varpi_K^{1/m}\in\mu_m(K^{\mathrm{sep}})$
for some $m$ prime to $p$, where $\varpi_K$ is a uniformizer.
Reduction identifies these roots of unity with those in an algebraic
closure of $k_K$. We use this identification
when denoting a geometric Kummer sheaf by its tame inertia character.

For a finite separable extension $M/K$ with perfect residue fields,
put $f_{M/K}=[k_M:k_K]$ and
$\delta_{M/K}=\ord_M(\mathfrak D_{M/K})$, where $\mathfrak D_{M/K}$
is the different. For a coefficient $U$ on $\Spec M$, conductor
induction gives
\begin{equation}\label{eq:conductor-induction}
 \Sw_K\!\left(\Ind_{G_M}^{G_K}U\right)
 =f_{M/K}\bigl(\Sw_M U+
       (\delta_{M/K}+1-e(M/K))\rk U\bigr).
\end{equation}
This follows from the Artin-conductor induction formula
\cite[Chapter~VI, \S2, Proposition~4 and its corollary]{Ser79} and
$\dim(\Ind_{G_M}^{G_K}U)^{I_K}=f_{M/K}\dim U^{I_M}$.
The Swan-character calculation uses only the finite image of wild
inertia, so the formula applies to continuous coefficients and to
the Weil coefficients considered below.

Write $\operatorname{Rep}_L(G_K)^{<1}$ and
$\operatorname{Rep}_L(G_K)^{>1}$ for the full subcategories whose
slopes lie in the indicated ranges. Define $V_{<1}=\bigoplus_{a<1}V(a)$
and $V_{>1}=\bigoplus_{a>1}V(a)$.

Consider Fourier transformation from $\A^1_{b,k}$ to $\A^1_{\xi,k}$
with kernel $\Lpsi{b\xi}$ on their product. On the projective
completions, use the local parameter $x=b$ at $b=0$ and $x=b^{-1}$
at $b=\infty$, and $t=\xi$ at $\xi=0$ and $t=\xi^{-1}$ at
$\xi=\infty$. The corresponding completed local fields are
$F=k((x))$ and $\check F=k((t))$. Write $\val_t$ for the valuation
on $\check F$ normalized by $\val_t(t)=1$ and for its extension
to an algebraic closure.
Let $T_x=\Spec(k[x]_{(x)}^h)$ and $T_t=\Spec(k[t]_{(t)}^h)$,
where ${}^h$ denotes henselization, and write $\eta_x,\eta_t$ for
their generic points. Completion identifies their Galois groups with
$G_F,G_{\check F}$, respectively. Put $X=T_x\times_kT_t$, with
projections $p_x:X\to T_x$ and $p_t:X\to T_t$. For
$j_x:\eta_x\hookrightarrow T_x$ and a coefficient $V$ on $\eta_x$,
define $V_!=j_{x!}V$, its extension by zero at the closed point.

Choose a geometric closed point $\bar s_t$ of $T_t$ and a compatible
geometric generic point. Write $R^1\Phi_{p_t}$ for degree-one
vanishing cycles for the second projection, and let $\bar o$ be the
geometric point of $X_{\bar s_t}$ over $x=0$.

For $\tau\in\{(0,\infty),(\infty,0),(\infty,\infty)\}$, set
\[
 \kappa_{(0,\infty)}=x/t,\qquad
 \kappa_{(\infty,0)}=t/x,\qquad
 \kappa_{(\infty,\infty)}=1/(xt).
\]
Write $\overline{\mathcal L}_\psi(\kappa_\tau)$ for the extension by
zero to $X$ of $\mathcal L_\psi(\kappa_\tau)$ from
$T_x\times_k\eta_t$, $\eta_x\times_kT_t$, and
$\eta_x\times_k\eta_t$, respectively. Define
\[
 \mathfrak F_\tau(V)=
 \left[R^1\Phi_{p_t}\!\left(
     p_x^*V_!\otimes_L\overline{\mathcal L}_\psi(\kappa_\tau)
                         \right)\right]_{\bar o},
\]
with its natural $G_{\check F}$-action. A coefficient morphism induces
the corresponding map on these stalks. These are Laumon's local
Fourier functors~\cite[\S2.4.1 and Definition~2.4.2.3]{Lau87}.
We use them on the following slope domains:
\[
\begin{aligned}
 \mathfrak F_{(0,\infty)} &: \operatorname{Rep}_L(G_F)
       \longrightarrow\operatorname{Rep}_L(G_{\check F})^{<1},\\
 \mathfrak F_{(\infty,0)} &: \operatorname{Rep}_L(G_F)^{<1}
       \longrightarrow\operatorname{Rep}_L(G_{\check F}),\\
 \mathfrak F_{(\infty,\infty)} &: \operatorname{Rep}_L(G_F)^{>1}
       \longrightarrow\operatorname{Rep}_L(G_{\check F})^{>1}.
\end{aligned}
\]
Each functor is exact. For a representation $V$ in its displayed domain,
\begin{equation}\label{eq:fourier-ranks}
\begin{aligned}
 \rk\mathfrak F_{(0,\infty)}V&=\rk V+\Sw V,\\
 \rk\mathfrak F_{(\infty,0)}V&=\rk V-\Sw V,\\
 \rk\mathfrak F_{(\infty,\infty)}V&=\Sw V-\rk V.
\end{aligned}
\end{equation}
Exactness and these rank formulas are given in~\cite[Theorem~2.4.3]{Lau87}. On an arbitrary representation, an infinity-source functor means its composition with the indicated slope projection. A slope-one summand can contribute at a finite nonzero target point after the corresponding linear twist. Translations of a source or target coordinate multiply the kernel by the corresponding linear Artin--Schreier character.

When $k$ is finite and $K$ is a finite extension of $F$ or $\check F$,
define $W_K\subset G_K$ to be the inverse image of
$\langle\Frob_{k_K}\rangle\subset G_{k_K}$ under the residue map
$G_K\to G_{k_K}$. Give $W_K$ the topology in which $I_K$ is open
with its profinite topology. A Weil coefficient is a finite-dimensional
$L$-representation of $W_K$ that is continuous on inertia. Its
Frobenius operator is any invertible operator compatible with the
inertia action.

\begin{weillemma}[Weil coefficients]\hypertarget{lem:weil-fourier}{}
For finite $k$, the geometric local Fourier construction defines exact
functors on Weil coefficients, with the same slope domains and rank
formulas~\eqref{eq:fourier-ranks}. They agree with the Galois functors
on coefficients extending continuously to $G_F$.
For a Weil coefficient $V$ in the stated domain and a character
$\chi:W_k\to L^\times$, where $W_k=\langle\Frob_k\rangle$, let
$\chi_F,\chi_{\check F}$ be its inflations by the residue maps.
Then naturally
\[
 \mathfrak F_\tau(V\otimes\chi_F)
       \simeq\mathfrak F_\tau(V)\otimes\chi_{\check F}.
\]
\end{weillemma}
\begin{proof}
Let $\sigma_x$ and $\sigma_t$ be the automorphisms of
$T_x\times_k\bar k$ and $T_t\times_k\bar k$, respectively, induced
by $\Frob_k$. The inertia restriction of $V$ defines a geometric
coefficient $\mathcal V$ on the generic point of the first trait,
with its prescribed descent isomorphism
$\Phi_V:\sigma_x^*\mathcal V\to\mathcal V$.
Write $\mathfrak F_\tau^{\rm geom}$ for the geometric local Fourier
functor from continuous $I_F$-representations on the chosen slope
domain to continuous $I_{\check F}$-representations.
The Fourier kernel is defined over $k$, so functoriality of vanishing
cycles gives a natural isomorphism
\[
 \beta_{\mathcal V}:\sigma_t^*\mathfrak F_\tau^{\rm geom}(\mathcal V)
       \longrightarrow
       \mathfrak F_\tau^{\rm geom}(\sigma_x^*\mathcal V).
\]
Define the output Frobenius descent map to be
$\mathfrak F_\tau^{\rm geom}(\Phi_V)\circ\beta_{\mathcal V}$.
Naturality makes coefficient morphisms equivariant. For a Galois
coefficient, base change identifies this map with its original
Frobenius descent. Exactness and the rank formulas hold on the
underlying geometric representations by
\cite[Theorem~2.4.3 and \S2.5.2]{Lau87}.
Tensoring with $\chi_F$ multiplies $\Phi_V$ by
$\chi(\Frob_k)$; the $L$-linearity of the construction gives the
asserted unramified-twist isomorphism.
\end{proof}
For an arbitrary perfect residue field, residue actions are actions of
$G_k$.

\subsection{Taming covers and stationary disks}\label{sec:taming-data}

Fix a representation $V$ in the specified Galois or Weil category.
In the Weil category, restrictions, inductions and equivariant maps
in this subsection use $W_K$ in place of $G_K$.
Choose a finite Galois extension $E/F$ over which wild inertia acts
trivially, as in Lemma~\ref{tame:finite}, and put $H=\Gal(E/F)$.
Let $\pi:\Spec E\to\Spec F$ be the induced morphism and define
$T=\pi^*V=V|_{G_E}$, where restriction uses $G_E\hookrightarrow G_F$.
For $h\in H$, let $d_h=\Spec(h):\Spec E\to\Spec E$.
These maps form a right deck action. Define
$\lambda_h:d_h^*T\to T$ by the identification
$d_h^*\pi^*V=(\pi\circ d_h)^*V=\pi^*V$.
Pullback of sections followed by $\lambda_h$ defines
\[
 D_h:\pi_*T\longrightarrow\pi_*T,\qquad
 s\longmapsto\lambda_h(d_h^*s).
\]
These are $G_F$-equivariant $L$-linear automorphisms, with
$D_hD_{h'}=D_{hh'}$. We identify $\pi_*T$ with
$\Ind_{G_E}^{G_F}T$. Set
\[
 S=\left(\Ind_{G_E}^{G_F}T\right)^{P_F}.
\]
Put $B_\tau(E,T)=\mathfrak F_\tau(S)$. Proposition~\ref{tame:boundary} gives its value; in particular $B_{(\infty,\infty)}(E,T)=0$.

Choose a uniformizer $v$ of $E$ and write $E=k_E((v))$, with $k_E$
its residue field. The inclusion $F\hookrightarrow E$ expresses the source
coordinate $b$ as a Laurent series $b(v)$. A residue branch is a
$k$-embedding $k_E\hookrightarrow\bar k$. For each such embedding, apply
Sections~\ref{sec:centres} and~\ref{sec:faces} to the phase $\xi b(v)$.
In a finite target extension $M/\check F$, this gives centres and scales
$c_D,s_D\in M$ and finitely many disjoint stationary disks with coordinates
\[
 v=c_D+s_DY,\qquad 0<\val_t(c_D)<\val_t(s_D).
\]
The disk consists of the points $v$ in an algebraic closure of $\check F$
satisfying $\val_t(v-c_D)\ge\val_t(s_D)$. A polynomial is
called reduced if its constant term is zero and every occurring exponent
is prime to $p$. On the disk, Artin--Schreier reduction of
$\xi b(c_D+s_DY)-\xi b(c_D)$ gives a reduced residue polynomial $P_D(Y)$
of degree $d_D\ge2$, with $P_D\in k_M[Y]$. We identify $k_M$ with
its chosen image in $\bar k$. Residue-field representations are inflated
to $G_M$ through $G_M\to G_{k_M}$.
Lemma~\ref{cen:finite} specifies a finite Taylor polynomial that
determines these disks and residue polynomials from the formal
Laurent series $b(v)$. The constant in the expansion is $\xi b(c_D)$,
evaluated using the series $b(v)$.

\subsection{Stationary reduction}\label{sec:stationary-theorem}

\begin{theorem}[Stationary reduction]\label{thm:main}
Let $V$ be a coefficient over $F$ in one of the categories of
Section~\ref{sec:fourier-conventions}, and let $E/F$ be a finite
Galois extension for which the restriction $T$ to $G_E$
(respectively $W_E$ in the Weil category) is tame.
In the Weil case the representation formulas below, including
restriction, induction and equivariant endomorphisms, use $W_K$
in place of $G_K$.
Put $H=\Gal(E/F)$ and retain the pullback
$H$-linearization defined in Section~\ref{sec:taming-data}.
For each local Fourier functor $\mathfrak F_\tau$, on its stated
slope domain, the stationary disks are stable under the target
Galois action and under the source deck action. For a disk $D$
together with its residue branch, let $\check F_D$ be the fixed field
in $\check F^{\rm sep}$ of its stabilizer in $G_{\check F}$.
There are representations $M_D(T)$ of $G_{\check F_D}$.
Taking one representative $D$ from each target Galois orbit $[D]$,
define
\[
 C_\tau(E,T)=B_\tau(E,T)\oplus
       \bigoplus_{[D]}\Ind_{G_{\check F_D}}^{G_{\check F}}M_D(T).
\]
The transport maps of Proposition~\ref{desc:cocycle}, grouped into
orbits as in Proposition~\ref{desc:comparison}, define commuting
source and target actions on this direct sum. For $h\in H$, denote
the resulting source operator by
$\mathcal D_h\in\operatorname{Aut}_{G_{\check F}}(C_\tau(E,T))$.
There is a natural isomorphism
\begin{equation}\label{eq:main}
 \mathfrak F_\tau(V)\simeq C_\tau(E,T)^H.
\end{equation}
A finite target extension $M/\check F$
splits $D$ and its residue branch when it contains the chosen centre and
scale and its residue field contains the chosen image of $k_E$ and the
coefficients of $P_D$. Over such an extension,
\begin{equation}\label{eq:component}
 M_D(T)|_{G_M}\simeq T(c_D)\otimes_L
 \Lpsi{\xi b(c_D)}\otimes_L
 H_c^1(\A^1_{\bar k},\Lpsi{P_D}).
\end{equation}
Here $T(c_D)$ is the pullback through the continuous embedding $k_E((v))\to M$, $v\mapsto c_D$, with the chosen residue embedding. Proposition~\ref{desc:cocycle} defines the descent operators on this tensor product. Its rank is $(\dim_L T)(d_D-1)$.

The invariant space in~\eqref{eq:main} is defined by
\[
 C_\tau(E,T)^H=\operatorname{Im}(\operatorname{Av}_H),\qquad
 \operatorname{Av}_H=\frac1{|H|}\sum_{h\in H}\mathcal D_h
          \in\operatorname{End}_{G_{\check F}}(C_\tau(E,T)).
\]
Here the source operators use the linearization $\lambda_h$ induced by $V$.
The action is on the direct sum, since $H$ may permute the target
orbits. For a finite residue extension, the direct image is the sum
over its residue embeddings with their source and target permutation
actions. Auxiliary purely inseparable extensions induce equivalences
of \'etale sites; the degree of each induction is $[\check F_D:\check F]$.
The isomorphism commutes with scalar extension of $L$ and with short
exact sequences in $V$. It is natural in $V$ and is independent of $E$
by the restriction and normalized trace maps
of Proposition~\ref{desc:refinement}. For finite-field Weil
representations it is an isomorphism of $W_{\check F}$-representations with
their specified Frobenius operators.
\end{theorem}

\begin{example}[An Artin--Schreier taming cover]\label{ex:as-cover}
Let $E/F$ be defined by $y^p-y=x^{-1}$, put $v=y^{-1}$, and
take $R=\Ind_{G_E}^{G_F}\one$. Then
\[
 x=\frac{v^p}{1-v^{p-1}}
   =v^p+v^{2p-1}+v^{3p-2}+\cdots.
\]
For the $(0,\infty)$ transform, the two active reduced weights
of the phase $t^{-1}x(v)$ are $\lambda-1/p$ and
$(2p-1)\lambda-1$. Their equality gives the unique negative face
$\lambda=1/(2p)$, of weight $-1/(2p)$, whose initial polynomial
is $cY^{2p-1}+c'Y$ for nonzero residue scalars $c,c'$.
If $p$ is odd, its derivative has $2p-2$ simple nonzero roots,
and Proposition~\ref{face:construction} gives one quadratic disk
above each. If $p=2$, its derivative has one root of multiplicity
two. The equality $\sum_D(d_D-1)=2$ and the oddness of the reduced
degrees force a single disk of degree three.

The extension has degree $p$ and different exponent $2(p-1)$.
Thus $\rk R=p$ and $\Sw R=p-1$ by
\eqref{eq:conductor-induction}, so
$\rk\mathfrak F_{(0,\infty)}R=2p-1$. Its tame contribution has
rank one, and the stationary contributions have total rank
$2p-2$, in agreement with Proposition~\ref{face:ranks}.
This computes the transform of $R$; the formula for an original
coefficient $V$ in Theorem~\ref{thm:main} additionally takes the
specified $H$-invariants.
\end{example}

\section{Finite taming and the tame contribution}\label{sec:tame}

\begin{lemma}[Finite taming]\label{tame:finite}
Every representation in the coefficient categories of
Theorem~\ref{thm:main} becomes tame over a finite Galois extension \(E/F\).
If \(\pi:\Spec E\to\Spec F\), \(H=\Gal(E/F)\), and \(T=\pi^*V\), then
\[
 V\simeq(\pi_*T)^H.
\]
With $D_h$ defined in Section~\ref{sec:taming-data}, the projector is
$\operatorname{Av}_H=|H|^{-1}\sum_{h\in H}D_h
\in\operatorname{End}_{G_F}(\pi_*T)$.
Every local Fourier functor preserves this endomorphism and its image.
\end{lemma}

\begin{proof}
The compact image of wild inertia preserves an \(\mathcal O_L\)-lattice.
A sufficiently small principal congruence subgroup of its general linear
group is pro-\(\ell\). Its intersection with the pro-\(p\) wild image is
trivial. Reduction modulo that congruence subgroup therefore embeds the
wild image in a finite group.

The kernel on \(P_F\) is open. Choose an open normal subgroup of \(G_F\)
whose intersection with \(P_F\) lies in this kernel, and take its fixed
field for \(E\). Then \(P_E=G_E\cap P_F\) acts trivially. For a Weil
representation the closed wild kernel is stable under the dense Weil
group, hence under \(G_F\); the same choice of \(E\) applies.

Finite \'etale descent identifies \(V\) with the invariant part of
\(\pi_*\pi^*V\). Averaging over \(H\) is a split projector over \(L\).
Exactness of local Fourier transformation, including its source-slope
projection, preserves this projector.
\end{proof}

\subsection{The Gauss module of a tame representation}\label{sec:tame-gauss}

Let \(S\ne0\) be a tame representation over \(F\). Choose compatible
roots of unity and roots $x^{1/m}$, for $(m,p)=1$, and a topological
generator of tame inertia $I_F/P_F$. Identify the resulting tame
fibre functor with that at $1\in\mathbb G_{m,k}$. Let $J\in\GL_L(S)$ be
the action of this generator. Define the finite-dimensional commutative $L$-algebra
$R=L[J,J^{-1}]\subset\operatorname{End}_L(S)$.
Conjugation by a lift of $g\in G_k$ defines an automorphism
$g_R:R\to R$; it is independent of the lift because $R$ is
commutative. Thus $R$ defines an unramified sheaf of $L$-algebras.

Let $\bar 1$ be the geometric point over $1\in\mathbb G_m(k)$.
Using the chosen tame fibre functors, identify the tame fundamental
group $\pi_1^{\mathrm t}(\mathbb G_{m,k},\bar 1)$ with
$(I_F/P_F)\rtimes G_k$, split by the point $1$.
Define $\mathcal L_R$ to be the $L$-local system corresponding to the
representation on the $L$-space $R$ in which the chosen tame generator
acts by $r\mapsto Jr$ and $g\in G_k$ acts by $g_R$.
Its geometric fibre is free of rank one over $R$; the residue action
is semilinear, meaning $g(rv)=g_R(r)g(v)$.
In the Weil category use the same construction with the residue Weil
group in place of $G_k$.
Write $u$ for the coordinate on $\mathbb G_{m,k}$ and define
\[
 \mathcal G_R=H_c^1(\mathbb G_{m,\bar k},
                      \mathcal L_R\otimes_L\Lpsi{u}).
\]

\begin{lemma}[The tame Gauss module]\label{tame:gauss}
The module \(\mathcal G_R\) is free of rank one over \(R\). For every
finite \(R\)-module \(U\), regarded as a constant coefficient module on
$\mathbb G_{m,\bar k}$, the natural map
\[
 \mathcal G_R\otimes_R U
 \longrightarrow
 H_c^1(\mathbb G_{m,\bar k},
       (\mathcal L_R\otimes_R U)\otimes_L\Lpsi{u})
\]
is an isomorphism, and the other compactly supported cohomology groups
vanish. If \(U\) is equipped with compatible semilinear residue
descent, these identifications are equivariant for that descent.
\end{lemma}

\begin{proof}
For a simple \(R\)-module, after extending its coefficient field, the
local system is a rank-one tame character tensored with \(\Lpsi{u}\).
It has no compactly supported sections. Its second compactly supported
cohomology vanishes because wild inertia at infinity acts nontrivially.
Its Swan conductor at infinity is one, so the curve Euler characteristic
formula gives first cohomology of dimension one.

A composition series proves the vanishing in the other degrees for
every finite \(R\)-module. The cohomology long exact sequence then makes
the displayed first-cohomology functor exact in \(U\). A finite
presentation of \(U\) identifies it with \(\mathcal G_R\otimes_R U\).
Consequently \(\mathcal G_R\) is finite and flat over \(R\), hence
free over each Artin local factor. Its simple fibres give rank one
on every factor. All the maps used here are natural, so the semilinear
residue actions are preserved.
\end{proof}

Define $S(t)$ to be the pullback of $S$ along
$\Spec\check F\to\Spec F$ induced by $x\mapsto t$.
Let $a_F:\Spec F\to\Spec F$ and
$a_{\check F}:\Spec\check F\to\Spec\check F$ be the automorphisms
induced by $x\mapsto-x$ and $t\mapsto-t$, respectively.
Define $\mathcal G_R^\vee=\operatorname{Hom}_R(\mathcal G_R,R)$,
with residue action $(g\lambda)(v)=g_R(\lambda(g^{-1}v))$.

We use the stationary-phase decomposition
\cite[Proposition~2.3.3.1(iii)]{Lau87}: the germ at target infinity
of the degree-one global Fourier transform is the sum of its local
contributions at the finite singularities and at infinity, with
direct image from the residue fields of nonrational points.

\begin{proposition}[Fourier transforms of tame coefficients]\label{tame:boundary}
For every tame coefficient \(S\), there are natural isomorphisms
\begin{align}
 \mathfrak F_{(0,\infty)}(S)
   &\simeq \mathcal G_R\otimes_R S(t),\notag\\
 \mathfrak F_{(\infty,0)}(S)
   &\simeq \mathcal G_R^\vee\otimes_R a_{\check F}^*S(t)(-1),\label{tame:formulas}\\
 \mathfrak F_{(\infty,\infty)}(S)&=0.\notag
\end{align}
For \(S=0\) all three terms are zero. For
\(S=(\Ind_{G_E}^{G_F}T)^{P_F}\), these formulas evaluate
\(B_\tau(E,T)\) defined in Section~\ref{sec:taming-data}.
\end{proposition}

\begin{proof}
Extend \(S\) tamely to \(\mathbb G_m\) using the chosen fibre functors.
Define $m:\mathbb G_{m,u}\times_k\mathbb G_{m,t}
\to\mathbb G_{m,x}$ by $m^*(x)=ut$.
In this calculation $\mathcal L_R(u)$ and $S(t)$ denote pullbacks
along the first and second projections. Then
\[
 m^*S\simeq\mathcal L_R(u)\otimes_R S(t).
\]
Indeed, each of the two geometric tame generators acts by \(J\);
on the fibre at \((1,1)\), multiplication \(R\otimes_R S\to S\)
also identifies the residue actions. In the global Fourier kernel put
\(u=x\xi\) and \(t=\xi^{-1}\). The projection formula and
Lemma~\ref{tame:gauss} give
\(\mathcal G_R\otimes_R S(t)\) on \(\xi\ne0\).
Apply the stationary-phase decomposition recalled above.
Here the coefficient is extended by zero at $0$ and is lisse on
$\mathbb G_m$, so only $0$ and infinity can contribute. The contribution
from infinity vanishes because $S$ is tame. Thus the displayed
representation is $\mathfrak F_{(0,\infty)}(S)$.
This gives the first tame formula of~\cite[2.5.3]{Lau87}.

Local Fourier inversion gives
\[
 \mathfrak F_{(\infty,0)}\mathfrak F_{(0,\infty)}(S)
       \simeq a_F^*S(-1)
       \qquad\text{\cite[2.5.6]{Lau87}}.
\]
The first functor on tame coefficients is tensor product over \(R\)
with the invertible unramified module \(\mathcal G_R\).
Its inverse is tensor product with \(\mathcal G_R^\vee\), which proves
the second formula with its sign pullback and Tate twist.
The third formula is the source-slope vanishing.

For a homomorphism of tame representations, choose a residue-stable
quotient of $L[Z,Z^{-1}]$ that annihilates the monodromy on their direct
sum. Lemma~\ref{tame:gauss} gives \eqref{tame:formulas} over this algebra
and over each of its quotients. Its naturality in the coefficient
module proves that the formulas commute with the homomorphism.
\end{proof}

For the trivial rank-one coefficient,
\(H_c^1(\mathbb G_{m,\bar k},\Lpsi{u})=L\) with trivial residue
action, so the first two outputs are \(L\) and \(L(-1)\).
For a nontrivial Kummer character, \eqref{tame:formulas} gives the usual
Gauss lines: in this case $R=L$ and $\mathcal G_R$ is their defining
cohomology. Since Lemma~\ref{tame:gauss} applies to every finite $R$-module,
\eqref{tame:formulas} applies to nonsemisimple tame monodromy as well.
It applies to infinite-order tame characters over a perfect residue
field and to Weil representations with any compatible invertible
Frobenius operator.

\subsection{Tame coefficients on a disk}

Let $M/\check F$ be a finite extension, with valuation ring $\mathcal O_M$,
uniformizer $\varpi_M$, and residue field $k_M$. In this subsection write
$\val=\val_t$ on $M$ and its algebraic closure. For $c,s\in M$ with
$0<\val(c)<\val(s)$, the closed disk $D(c,s)$ is given by
$\val(v-c)\ge\val(s)$. In the coordinate $Y=(v-c)/s$, its analytic
function ring is
\[
 M\langle Y\rangle
 =\left\{\sum_{j\ge0}a_jY^j:a_j\in M,\ \val(a_j)\longrightarrow+\infty\right\}.
\]
Its integral model is $\mathcal O_M\langle Y\rangle$. In an algebraic
model we use a smooth chart with special fibre $\A^1_{k_M}$, henselized
along that fibre; the charts constructed in Section~\ref{sec:geometry}
have $\varpi_M$-adic completion $\mathcal O_M\langle Y\rangle$.

\begin{lemma}[Tame coefficients on a stationary disk]\label{tame:disk}
On $D(c,s)$, and on its henselian chart, a tame coefficient $T$ over
$k_E((v))$ is the pullback of $T(c)$. The representation $T(c)$ is the pullback through
$k_E((v))\to M$, $v\mapsto c$, with the chosen residue embedding
$k_E\hookrightarrow k_M$.
The identification is natural for coefficient maps and for source and
target transport.
\end{lemma}

\begin{proof}
For every positive integer \(m\) prime to \(p\), the equation
\[
 q_m^m=v/c=1+(s/c)Y,\qquad \overline q_m=1
\]
has a unique solution on the henselian chart. Uniqueness makes these
solutions compatible as \(m\) varies. The product of the solutions for
two principal units is the solution with reduction one for their
product. Thus multiplication by $q_m$ identifies the Kummer cover at $c$
with the cover $v^{1/m}$, compatibly for all $m$ and with the residue
fibre functor. Passing to the inverse limit and applying the given
continuous tame representation $T$ proves the assertion.
\end{proof}

\section{Finite centres for an Artin--Schreier phase}
\label{sec:centres}

Let $K$ be a complete discretely valued field of characteristic $p$
with perfect residue field. Fix an algebraic closure $\bar K$ and extend
the valuation $\val$ to $\bar K$. For a finite extension $M/K$ in
$\bar K$, the Gauss valuation on $M\langle Y\rangle$ is
$v_G(\sum_j a_jY^j)=\min_j\val(a_j)$, with $v_G(0)=+\infty$.
Reduction of an integral restricted series gives a polynomial over the
residue field, since its coefficients tend to zero.

\begin{lemma}[Artin--Schreier equations of positive valuation]\label{cen:positive}
Let $(A,J)$ be a henselian pair of characteristic $p$, or let $A$
be a characteristic-$p$ ring complete for the $J$-adic topology.
For every $f\in J$ there is a unique $h\in J$ satisfying $h^p-h=f$.
In the complete case it is given by
\begin{equation}\label{cen:positive-primitive}
 h=-\sum_{n\ge0}f^{p^n}.
\end{equation}
\end{lemma}
\begin{proof}
In the complete case the series converges $J$-adically and telescopes.
For a henselian pair, Hensel's lemma lifts the root zero of
$Z^p-Z-\overline f$. If two solutions lie in $J$, their difference
$d$ satisfies $d(1-d^{p-1})=0$. The second factor is a unit, so $d=0$.
\end{proof}

We apply the lemma to the special-fibre ideal of a disk and to
$(A,J)=(k[[u]],(u))$ for a formal parameter $u$.

All $p$-power roots below are taken in $\bar K$ and are unique. For
a polynomial $P(X)=\sum_{j\ge1}P_jX^j$ over $K$ or a finite extension
of $K$, with zero constant term, set
\[
 \red P(X)=\sum_{\substack{n\geq1\\p\nmid n}}
       \left(\sum_{a\geq0}P_{np^a}^{1/p^a}\right)X^n.
\]
The required roots generate a finite purely inseparable extension of
the coefficient field.

\begin{lemma}[Polynomial Artin--Schreier reduction]\label{cen:reduction}
For every zero-constant polynomial $P$ above, there is a unique
$H_P\in\bar K[X]$ with $H_P(0)=0$ such that
\[
 P=\red P+H_P^p-H_P.
\]
If the coefficients of $P$ have valuation at least $-N$, where $N\ge0$,
then the coefficients of $H_P$ have valuation at least $-N/p$.
For $A\in\bar K$, any positive power $q$ of $p$, any nonzero integer
$n$, and $a\ge0$, the identity in $\bar K[X,X^{-1}]$ is
\[
 AX^{nq^a}-A^{1/q^a}X^n=H^q-H,\qquad
 H=\sum_{l=1}^a A^{1/q^l}X^{nq^{a-l}}.
\]
\end{lemma}
\begin{proof}
For a monomial $AX^{np^a}$ with $p\nmid n$, the contribution to $H_P$ is
\[
 \sum_{l=1}^{a}A^{1/p^l}X^{np^{a-l}}.
\]
Taking its $p$th power and subtracting it gives
$AX^{np^a}-A^{1/p^a}X^n$. Summing proves existence and the valuation
bound. The difference of two choices satisfies $H^p-H=0$, hence is
constant in $\F_p$; its value at zero is zero.
The last identity follows by the same telescoping, for any power $q$
and either sign of $n$.
\end{proof}

For $i\ge0$, define the $K$-linear Hasse derivative
$D^{[i]}:K[X]\to K[X]$ by the identity, for $f\in K[X]$,
$f(C+X)=\sum_iD^{[i]}f(C)X^i$, with independent variables $C,X$.
Write $[X]P$ for the coefficient of $X$ in a polynomial $P$.
Define $A_f:\bar K\to\bar K$ to be the function giving the
coefficient of $X$ after reducing the translation at $C\in\bar K$:
\[
 A_f(C)=[X]\red(f(C+X)-f(C))
       =\sum_{p^a\leq\deg f}\bigl(D^{[p^a]}f(C)\bigr)^{1/p^a}.
\]
Choose one power $Q$ of $p$ divisible by every $p^a\leq\deg f$.
Define the centre polynomial $E_f\in K[C]$ by
\begin{equation}
 E_f(C)=A_f(C)^Q
       =\sum_{p^a\leq\deg f}
             \bigl(D^{[p^a]}f(C)\bigr)^{Q/p^a}.
 \label{cen:equation}
\end{equation}
A centre is an element $c\in\bar K$ satisfying $E_f(c)=0$,
equivalently $A_f(c)=0$.
Replacing $Q$ by a larger power of $p$ raises $E_f$ to a power of $p$,
so the separable fields of definition of its roots are unchanged.

\begin{lemma}[Centre disks of a polynomial phase]\label{cen:polynomial}
Let $f\in K[X]$, $c\in\bar K$, and $s\in\bar K^\times$. For
$G(Y)=\red(f(c+sY)-f(c))$, one has
\begin{equation}
                     A_G(Z)=sA_f(c+sZ).
                     \label{cen:covariance}
\end{equation}
Suppose now that $f$ is reduced of degree $d>1$.  For each root $c$
of $E_f$, write
\[
 R_c(X)=\red(f(c+X)-f(c))=\sum_jr_{c,j}X^j,
 \qquad
 \sigma_c=\max_{r_{c,j}\ne0}\frac{-\val(r_{c,j})}{j}.
\]
Choose $s_c$ of valuation $\sigma_c$, and let
$D_c=\{z:\val(z-c)\geq\sigma_c\}$.  These disks are equal or
disjoint.  The residue $P_c(Y)$ of $R_c(s_cY)$ is reduced, has degree
$d_c\geq2$, and has zero linear coefficient.  Choosing one centre
for each distinct disk gives
\begin{equation}
                         \sum_D(d_D-1)=d-1.
                         \label{cen:rank-polynomial}
\end{equation}
\end{lemma}

\begin{proof}
Subtracting the value at a new centre takes an Artin--Schreier
coboundary to another coboundary with zero constant.  Applying this
to $f(c+sY)-f(c)=G(Y)+H(Y)^p-H(Y)$ shows that the reduced
translation of $G$ at $Z$ is the reduced translation of $f$ at
$c+sZ$, with the variable multiplied by $s$.  A term of degree
$p^a$ contributes $s$ times its former reduced linear coefficient.
This proves \eqref{cen:covariance}.

In $E_f$, the summand $(f')^Q$ has degree $Q(d-1)$ and nonzero
leading coefficient. For $a\ge1$, the summand
$(D^{[p^a]}f)^{Q/p^a}$ has degree at most $Q(d/p^a-1)<Q(d-1)$.
Hence $\deg E_f=Q(d-1)$.  Since $A_f(c)=0$, the reduced polynomial $R_c$
has no linear term.  The definition of $\sigma_c$ makes
$R_c(s_cY)$ integral with nonzero residue.  Its residue is reduced
and has no constant or linear term, so $d_c\geq2$.

If $c'\in D_c$, put $z=(c'-c)/s_c$.  Translating the integral
polynomial $R_c(s_cY)$ by the integral element $z$, subtracting its
value at $z$, and reducing again preserves integrality.  It follows
that $\sigma_{c'}\leq\sigma_c$.  If two centre disks intersect,
the ultrametric inequality makes them nested.  Strict containment
would give a strictly larger radius valuation for the smaller disk,
contrary to this inequality applied to its centre.  Thus the disks
are equal or disjoint.

Equation \eqref{cen:covariance} identifies
$s_c^QE_f(c+s_cZ)$ with $E_{R_c(s_cY)}(Z)$, using the same $Q$.
It is integral, and its reduction is the centre polynomial of
$P_c$, of degree $Q(d_c-1)$.  The Newton-polygon root count for the
closed unit disk therefore puts exactly $Q(d_c-1)$ roots of $E_f$,
with multiplicity, in $D_c$.  Every root is the centre of one of
these disks.  Summing over their disjoint union and dividing the
degree $Q(d-1)$ by $Q$ proves \eqref{cen:rank-polynomial}.
\end{proof}

\begin{lemma}[Finite determination of stationary disks]\label{cen:finite}
Let $P(X)=\sum_{j\ge1}a_jX^j\in K[[X]]$ converge for $\val(X)>0$,
with $\val(a_j)\ge-N$ for some $N>0$. Write
$P'(X)=\sum_{j\ge0}g_jX^j$ and suppose that, for an integer $r\ge1$,
\[
 \val(g_r)=-N,\qquad
 \val(g_j)>-N\ (j<r),\qquad
 \val(g_j)\ge-N\ (j>r).
\]
For every sufficiently large integer $m$, the centres of positive valuation
of $P_m(X)=\sum_{1\le j\le m}a_jX^j$ determine the same finite set
of pairwise disjoint disks in $\{\val(X)>0\}$. Their reduced residue
polynomials are identified by affine changes of residue coordinate
followed by Artin--Schreier reduction. The omitted Taylor series has
strictly positive Gauss valuation on every such disk, and the reduced
residue degrees satisfy
\begin{equation}\label{cen:rank-local}
 \sum_D(d_D-1)=r.
\end{equation}
After a finite extension $M/K$ containing the centres, scales, and
coefficient roots, the phase on $X=c+sY$ has the form
\begin{equation}\label{cen:analytic-normal-form}
 P(c+sY)=P(c)+P_D^{\sharp}(Y)
                   +H_D(Y)^p-H_D(Y)+R_D^+(Y).
\end{equation}
Here $P_D\in k_M[Y]$ is the reduced residue polynomial,
$P_D^\sharp\in\mathcal O_M[Y]$ is its lift through a coefficient-field
embedding, $H_D\in M[Y]$, and $R_D^+\in M\langle Y\rangle$ has
strictly positive Gauss valuation. All three terms depending on $Y$
vanish at zero. The disks and their residue polynomials are obtained
from finitely many polynomial equations.
\end{lemma}

\begin{proof}
Choose $\eta>0$ with $\val(g_j)\ge-N+\eta$ for $j<r$, taking
$\eta=+\infty$ if all these coefficients vanish. Put
\begin{equation}\label{cen:bounds}
 R_0=\frac{\min\{\eta,N(1-1/p)\}}r,\qquad
 S_0=\frac{N}{r+1},\qquad \rho=\min\{R_0,S_0\}.
\end{equation}
Choose an integer $m_0\ge r+1$ with $(m_0+1)\rho>N$, put
$P_{m_0}(X)=\sum_{1\le j\le m_0}a_jX^j$, and select the roots of
its centre equation having positive valuation. We prove that their
distinct disks have the asserted properties.

The terms of $A_{P_{m_0}}-P_{m_0}'$ have coefficient valuations at least
$-N/p$.  If $0<\val(c)<R_0$, the term $g_rc^r$ is the unique
term of smallest valuation in $P_{m_0}'(c)$.  For $j<r$, this follows
from $(r-j)\val(c)<\eta$; for $j>r$, it follows from
$\val(c)>0$.  Moreover,
$\val(g_rc^r)=-N+r\val(c)<-N/p$, so it cannot cancel with
$A_{P_{m_0}}(c)-P_{m_0}'(c)$.  Thus every selected root has
$\val(c)\geq R_0$.

Since $g_r=(r+1)a_{r+1}$ has valuation $-N$, one has
$p\nmid r+1$ and $\val(a_{r+1})=-N$.  On translating by an element $c$ of positive valuation,
all contributions to the coefficient of $X^{r+1}$ from higher
degrees have valuation greater than $-N$.  Contributions arising
from Frobenius reduction have valuation at least $-N/p$.
Consequently this coefficient still has valuation $-N$ in
$\red(P_{m_0}(c+X)-P_{m_0}(c))$.  Its centre radius therefore satisfies
$\sigma_c\geq S_0$.  Each selected disk lies in
$\{\val(X)\geq\rho\}$.

Choose a power $Q$ as in \eqref{cen:equation}.  Multiplication of
$E_{P_{m_0}}$ by a scalar of valuation $QN$ gives an integral
polynomial.  Its reduction is the $Q$th power of the normalized
initial derivative: all the summands with $a\geq1$ in
\eqref{cen:equation} have strictly positive normalized valuation.
That reduction has a zero of exact order $Qr$ at zero.  The
open-unit-disk Newton count consequently gives exactly $Qr$
roots of positive valuation, with multiplicity.  Each of their
centre disks is contained in this open unit disk.  The covariance
argument in Lemma~\ref{cen:polynomial} counts $Q(d_D-1)$ roots
on each one, proving \eqref{cen:rank-local}.  This argument also
applies when the leading degree of $P_{m_0}$ is divisible by $p$;
reducing $P_{m_0}$ first leaves its centre equation unchanged.

On every selected disk, the tail has Gauss valuation at least
$(m_0+1)\rho-N>0$.  Translate the finite polynomial $P_{m_0}$ by $c$,
subtract its value, and use its finite zero-constant
Artin--Schreier primitive.  The difference between its integral reduction and a
lift $P_D^{\sharp}$ through the residue field in $\mathcal O_M$ has positive Gauss valuation.  Add to this difference
$(P-P_{m_0})(c+sY)-(P-P_{m_0})(c)$ to obtain $R_D^+$.  All these differences vanish at $Y=0$, so the constant in
\eqref{cen:analytic-normal-form} is $P(c)$. Formula~\eqref{cen:positive-primitive}
gives the unique primitive of $R_D^+$ reducing to zero.

Let $m_1\ge r+1$ also satisfy $(m_1+1)\rho>N$, and let $D(c,s)$
be a disk obtained from $P_{m_0}$. Both omitted tails have positive
Gauss valuation on this disk. Therefore
\[
 G(Y)=\red\bigl(P_{m_1}(c+sY)-P_{m_1}(c)\bigr)
\]
is integral with the same residue $P_D$. Choose a common power $Q$
for the centre equations. The reduction of $E_G$ is $E_{P_D}$,
of degree $Q(d_D-1)>0$. The closed-unit-disk root count used in
Lemma~\ref{cen:polynomial} gives a root $z$ of $E_G$ with
$\val(z)\ge0$. By \eqref{cen:covariance}, $c'=c+sz$ is a centre
of $P_{m_1}$. Translating $G$ by $z$, subtracting its value, and
reducing preserves integrality and the nonzero leading term of
reduced degree $d_D$. Thus the centre radius at $c'$ is exactly
$\val(s)$, and its disk is $D(c,s)$. Interchanging $m_0$ and $m_1$
proves independence of the set of disks.

For coordinates $X=c+sY=c'+s'Y'$ on this disk, put
$a=\overline{s'/s}\ne0$ and $b=\overline{(c'-c)/s}$. The two reduced
residue polynomials satisfy
\[
 P'_D(Y')=\red\bigl(P_D(aY'+b)-P_D(b)\bigr).
\]
The constant in \eqref{cen:analytic-normal-form} for the new centre
is the exact value $P(c')$.

The positive generator of the value group of $K$
is a possible choice of $\eta$ in \eqref{cen:bounds}, since every finite
positive value $\val(g_j)+N$ is at least this generator. Thus
\eqref{cen:bounds} determines a finite Taylor degree $m_0$, and the
centres and scales are obtained from finitely many polynomial
equations. Purely inseparable adjunctions are interpreted through the
equivalence of \'etale sites.
\end{proof}

\section{Newton faces and stationary disks}
\label{sec:faces}

After separating the finite residue extension of $E/F$, fix one
branch and write $E=k((v))$ and $F=k((x))$. The calculation below
applies to any uniformizer $v$. The geometric proof in
Section~\ref{sec:geometry} first uses a uniformizer on the curve of
Lemma~\ref{geo:algebraization}; the parameter comparison in
Proposition~\ref{desc:parameter} then gives the result for the
original $v$. Write the affine source coordinate as
\begin{equation}
 b(v)=b_{\mathrm{const}}+
       \sum_{\substack{j\geq e\\j\ne0}}b_jv^j,
 \qquad b_e\ne0,\qquad e\ne0,
 \qquad
 j_0=\min\{j:b_j\ne0,\ p\nmid j\}.
 \label{face:source-series}
\end{equation}
Here $e>0$ when $b=x$, and $e<0$ when $b=x^{-1}$.  The coefficients $b_j$ and $b_{\mathrm{const}}$ lie in $k$.
Separability of $E/F$ makes $j_0$ finite. For a nonzero integer $j$,
$v_p(j)$ is the exponent of $p$ in $|j|$. Put
$r_b=|e|/p^{v_p(|e|)}$, and, when $e<0$, put
\[
 s_b=\max_{\substack{j<0\\b_j\ne0}}
                 \frac{-j}{p^{v_p(-j)}}.
\]
Write $\xi=t^\epsilon$, with $\epsilon=-1$ at target infinity
and $\epsilon=1$ at target zero.

For a nonzero exponent $j=p^an$ with $p\nmid n$, define its reduced
weight at $\lambda>0$ by
\begin{equation}\label{face:weight}
 n\lambda+\epsilon/p^a.
\end{equation}
A \emph{negative face} is a value $\lambda>0$ at which at least two
of these weights attain a common minimum $\mu<0$.

\begin{lemma}[Negative Newton faces]\label{face:negative}
All negative faces of $\xi b(v)$ are determined by the nonzero
terms with $e\le j\le j_0$. For such a face, choose a finite
extension $M/\check F$ containing the required coefficient roots and
$u,a_\mu\in M^\times$ with $\val_t(u)=\lambda$ and
$\val_t(a_\mu)=\mu$. Its initial Laurent polynomial is
\[
 P_{\lambda,\mu}(Y)=
 \overline{\displaystyle a_\mu^{-1}
 \sum_{\substack{e\le j\le j_0,\ j=p^an,\ p\nmid n,\ b_j\ne0\\
                  n\lambda+\epsilon/p^a=\mu}}
       b_j^{1/p^a}t^{\epsilon/p^a}u^nY^n}
       \ \in k_M[Y,Y^{-1}].
\]
The bar denotes coefficientwise reduction. Each summand before
reduction has valuation zero. Changing $a_\mu$ multiplies
$P_{\lambda,\mu}$ by a nonzero scalar.
\end{lemma}
\begin{proof}
The monomial calculation in Lemma~\ref{cen:reduction}, applied also
to negative exponents, identifies $b_jt^\epsilon v^j$ modulo an
Artin--Schreier coboundary with
$b_j^{1/p^a}t^{\epsilon/p^a}v^n$. Its valuation for
$\val_t(v)=\lambda$ is \eqref{face:weight}.

For $j>j_0$ one has
$j\lambda+\epsilon>j_0\lambda+\epsilon$. If the unreduced weight
is negative, division by a power of $p$ increases it; if it is
nonnegative, so is the reduced weight. Thus such a term cannot
attain a negative minimum. The lower envelope of the remaining
finitely many weights determines all negative faces.
Substituting $v=uY$, dividing the terms of weight $\mu$ by $a_\mu$,
and reducing gives the displayed polynomial and its dependence
on $a_\mu$. The terms omitted from this initial polynomial remain
in the analytic phase to which Lemma~\ref{cen:finite} is applied.
\end{proof}

\begin{proposition}[Stationary disks of a Newton face]\label{face:construction}
For each negative face, let $y_0\in\bar k^\times$ be a root of the derivative
of its initial Laurent polynomial $P_{\lambda,\mu}$ from
Lemma~\ref{face:negative}, with multiplicity $r$. Then
$p\nmid r+1$, and Lemma~\ref{cen:finite} gives finitely many disjoint
disks above $y_0$ whose residue degrees satisfy
$\sum_D(d_D-1)=r$.

Over a finite target extension, all disks obtained in this way have
coordinates $v=c_D+s_DY$ with
$0<\val_t(c_D)<\val_t(s_D)$.  They are pairwise disjoint. On each disk one has
\begin{equation}
 \xi b(c_D+s_DY)=\xi b(c_D)+P_D^{\sharp}(Y)
                    +H_D(Y)^p-H_D(Y)+R_D^+(Y).
 \label{face:normal-form}
\end{equation}
Here the extension is denoted by $M$, $P_D\in k_M[Y]$ is reduced of
degree $d_D\ge2$, and $P_D^\sharp\in\mathcal O_M[Y]$ is its
coefficient-field lift. The function $H_D\in M\langle Y\rangle$ is
algebraic over $M(Y)$ and is obtained by the finite Artin--Schreier
subtractions; $R_D^+\in M\langle Y\rangle$ has strictly positive
Gauss valuation.  The expansion of $b(c_D+s_DY)$ is taken on the branch specified
by $E/F$ and the chosen residue embedding.
\end{proposition}

\begin{proof}
Let the face have weight $-N<0$, and choose a scale $u$ with
$\val_t(u)=\lambda$.  Put $P_0(Y)=P_{\lambda,\mu}(Y)$. This initial Laurent polynomial
has extreme exponents prime to $p$, so its derivative is nonzero.
At a nonzero critical root $y_0$, expand
$P_0(y_0(1+X))=\sum_{j\geq0}\alpha_jX^j$.
The change of coordinate is \'etale at $X=0$.  Hence the derivative
of this series has its first nonzero coefficient at degree $r$,
and that coefficient is $(r+1)\alpha_{r+1}$.  It follows that
$p\nmid r+1$.

Use a lift of $y_0$ and set $v=uy_0(1+X)$.  After the finite
reductions defining the face and subtraction of the constant, the
analytic phase has coefficient valuations at least $-N$.
Its initial derivative has order $r$, so all the hypotheses of
Lemma~\ref{cen:finite} hold.  Its disks lie in $\val_t(X)>0$ and satisfy
$\sum_D(d_D-1)=r$. In the $v$-coordinate their centres have
valuation $\lambda$ and their scales have valuation greater than
$\lambda$.

Disks above different roots $y_0$ at the same face have different
leading residues after division by $u$ and hence are disjoint.
Disks from different values of $\lambda$ have centres of different
valuation and radii strictly smaller than the absolute values of
their centres, so they are also disjoint.  The disks over a fixed
root are disjoint by Lemma~\ref{cen:polynomial}.  Combining the
finite initial primitives with
\eqref{cen:analytic-normal-form} gives
\eqref{face:normal-form}.  Subtract the value of each primitive at $c_D$. Every varying
term then vanishes at $Y=0$, so the constant in the expansion of
$\xi b(c_D+s_DY)$ is $\xi b(c_D)$.
\end{proof}

In the following proposition, $\mathfrak F_{(\infty,0)}$ and
$\mathfrak F_{(\infty,\infty)}$ are applied to the slope summands
$<1$ and $>1$, respectively, as in Section~\ref{sec:main}.

\begin{proposition}[Ranks of the stationary contributions]\label{face:ranks}
Let $R=\Ind_{G_E}^{G_F}L$, and let $D$ run through the disks of
Proposition~\ref{face:construction}. Then
\[
\begin{array}{c|c|c|c}
 \tau&\rk\mathfrak F_\tau(R)&
 \rk\mathfrak F_\tau(R^{P_F})&\displaystyle\sum_D(d_D-1)\\ \hline
 (0,\infty)&j_0&r_b&j_0-r_b\\
 (\infty,0)&s_b&r_b&s_b-r_b\\
 (\infty,\infty)&j_0+s_b&0&j_0+s_b
\end{array}
\]
The first row concerns $e>0$, and the last two rows concern $e<0$.
\end{proposition}

\begin{proof}
Put $m=|e|$.  At source zero, differentiating the uniformizer
$x=b(v)$ gives different exponent $j_0-1$.  At source infinity,
$x=1/b(v)$ gives different exponent $j_0-2e-1$.  Formula~\eqref{eq:conductor-induction}
consequently gives in both cases
\begin{equation}
                          \rk R=m,\qquad \Sw(R)=j_0-e.
                          \label{face:conductor}
\end{equation}
The rank of the zero-to-infinity transform is therefore $j_0$ by
\eqref{eq:fourier-ranks}.

Suppose $e<0$, let $a\in\bar k^\times$, and group the polar terms of $ab(v)$ by their
prime-to-$p$ reduced exponents. After a power of Frobenius, the
coefficient of exponent $-s_b$ is a nonzero additive polynomial in
$a$. Outside its finite zero set, the pullback of $\Lpsi{ab}$ to
$E$ therefore has Swan conductor $s_b$. Formula~\eqref{eq:conductor-induction} gives
\[
                 \Sw(R\otimes\Lpsi{ab})=s_b+j_0-e.
\]
Choose $a$ also outside the finitely many values that lower a
slope-one constituent of the finite-image representation $R$.
A finite residue-field extension supplies such an $a$ if necessary;
ranks and Swan conductors are unchanged by this unramified extension.
If $m_\alpha$ denotes the multiplicity of a slope $\alpha$ of $R$, twisting
raises slopes below one to one and leaves slopes above one
unchanged.  Subtracting \eqref{face:conductor} yields
$\sum_{\alpha<1}(1-\alpha)m_\alpha=s_b$.  Moreover,
\[
 \sum_{\alpha>1}(\alpha-1)m_\alpha
   =\Sw(R)-\rk(R)+\sum_{\alpha<1}(1-\alpha)m_\alpha
   =j_0+s_b.
\]
The infinity-source formulas in~\eqref{eq:fourier-ranks}
give the ranks of $\mathfrak F_\tau(R)$ in the table.

Write $m=p^hr_b$.  The prime-to-$p$ root of the principal unit
$b(v)/(b_ev^e)$, chosen with residue one, gives an element
$w=v^{p^h}(1+O(v))$ for which
$b=b_ew^{\operatorname{sgn}(e)r_b}$. The field $S_0=k((w))$
is a tame intermediate field of degree $r_b$, with uniformizer $w$.  Every tame
intermediate degree is prime to $p$ and divides $m$, so
$S_0=E\cap F^{\mathrm t}$ is maximal, where $F^{\mathrm t}$
is the maximal tame extension.  The $P_F$-orbits on the $F$-embeddings of $E$ are indexed by
the embeddings of $S_0$. Hence
$R^{P_F}=\Ind_{G_{S_0}}^{G_F}L$ has rank $r_b$.  Proposition~\ref{tame:boundary} gives rank $r_b$ for the first
two transforms and zero for the third.

It remains to count the negative faces. Define the width of a face
as the difference between the largest and smallest exponents in its
initial Laurent polynomial. As $\lambda$ increases,
the exponent of a term attaining the lower envelope in
\eqref{face:weight} decreases.  For $(0,\infty)$, its exponent
starts at $j_0$ when $\lambda\to0^+$ and ends at $r_b$ when
$\lambda\to1/e$ from below; at $1/e$ only the leading source
term has weight zero.  Thus the total width of the negative
faces is $j_0-r_b$.  For $(\infty,0)$, negative weights first
occur just after $\lambda=1/|e|$, with exponent $-r_b$, and the
last exponent is $-s_b$ as $\lambda\to\infty$.  Their total
width is $s_b-r_b$.  For $(\infty,\infty)$, the envelope stays
negative, with initial exponent $j_0$ and final exponent $-s_b$;
its total width is $j_0+s_b$.

If the extreme exponents of an initial Laurent polynomial $P(Y)$ are
$n_-<n_+$, both are prime to $p$. Its Euler derivative $YP'(Y)$
has nonzero extreme coefficients.  After multiplication by
$Y^{-n_-}$ it is a polynomial of degree $n_+-n_-$ with
nonzero constant term.  It therefore has exactly that many
nonzero roots with multiplicity.  Proposition~\ref{face:construction}
replaces each multiplicity $r$ by residue degrees with sum
$r$.  Summing these multiplicities gives the last column.
\end{proof}

For a finite residue extension $k_E/k$, apply the calculation to
each embedding $\beta:k_E\hookrightarrow\bar k$ after a finite
residue splitting extension. The direct image is the sum of these
branches, with the residue Galois action permuting the embeddings.
Purely inseparable base change leaves their cohomology dimensions
unchanged.

\section{Affine components and the local Fourier stalk}
\label{sec:geometry}

Let $M/\check F$ be a finite target extension containing the centres and
scales of Proposition~\ref{face:construction}. Write $\mathcal O_M$
for its valuation ring, $\varpi_M$ for a uniformizer, and $k_M$ for its
residue field. Work on one residue branch $k_E\hookrightarrow k_M$.
A purely inseparable part of $M/\check F$ is interpreted through the
equivalence of \'etale sites.

\begin{lemma}[Algebraic realization of a finite extension]\label{geo:algebraization}
A finite separable extension of $k((x))$, together with a finite
diagram of finite separable extensions and homomorphisms, is the
completion of a corresponding diagram over the fraction field of
the henselization of $k[x]_{(x)}$.  The diagram can be represented
on an \'etale neighborhood of the source point.  After separating
the finite residue extension, its normalized source curve has a
smooth neighborhood with an \'etale uniformizer $v$.
\end{lemma}

\begin{proof}
Put $F_0=\Frac(k[x]_{(x)}^h)$, and write the given
finite separable extension of $F=k((x))$ as $E=F(\alpha)$. Approximate the monic minimal
polynomial of $\alpha$ by a monic $g\in F_0[T]$ of the same degree.
Hensel's lemma gives a root $\beta\in E$ as close to $\alpha$ as desired.
Choose it closer than every distinct $F$-conjugate of $\alpha$.
Every $F$-automorphism of a separable closure fixing $\beta$ then fixes
$\alpha$, by the ultrametric inequality. Thus $F(\beta)=E$.
Since $\deg g=[E:F]$, the polynomial $g$ is irreducible over $F$ and
hence over $F_0$, and $F\otimes_{F_0}F_0[T]/(g)\simeq E$.

For the homomorphisms, a henselian discretely valued field is separably algebraically
closed in its completion: approximate a separable root closely
enough to apply Hensel's lemma, and then use uniqueness in the
chosen root neighborhood.  This argument applies after every
finite extension.  Consequently the images of generators under
homomorphisms of the completions belong to the corresponding
henselian fields.  The homomorphisms, their compositions, and
the finitely many identities in the diagram therefore descend
together.  Finite presentation realizes them on an \'etale
neighborhood.  Normalization gives a regular curve near the
chosen point; it is smooth because the residue field is perfect.
A uniformizer at this point is \'etale after shrinking the
neighborhood.
\end{proof}

In this section, first take $v$ to be a uniformizer on the normalized
curve of Lemma~\ref{geo:algebraization}. Denote this curve by $C$
and its chosen point by $c_0$. After separating the residue extension
as above, $c_0$ is $k$-rational. Then $b(v)$ is the expansion of a
meromorphic function on $C$, and the deck transformations act on its
henselian local ring. Their expansions in $v$ give the substitutions
below. Section~\ref{sec:fourier-comparison} compares this construction
with one in an arbitrary uniformizer.

\begin{lemma}[Integrality on an affine chart]\label{geo:integral}
Let $A$ be an \'etale $k[v]$-algebra with $A/(v)=k$, and let
$c,s\in M$ satisfy $0<\val_t(c)<\val_t(s)$.  Set
\begin{equation}
 A_D=A\otimes_{k[v]}\mathcal O_M[Y],
             \qquad v\longmapsto c+sY.
 \label{geo:chart}
\end{equation}
Then $A_D$ is \'etale over $\mathcal O_M[Y]$, its special fibre is
$k_M[Y]$, and its $\varpi_M$-adic completion is
$\mathcal O_M\langle Y\rangle$.  The same assertions hold
after inverting functions whose reductions are nonzero constants.
If $f\in A_D[1/\varpi_M]$ has integral Gauss expansion in this
completion, then $f\in A_D$.  Its algebraic reduction equals
the reduction of its Gauss expansion.
\end{lemma}

\begin{proof}
The first two assertions follow by base change and
$A/(v)=k$.  Formal \'etaleness gives the unique lift of the
identity on the special fibre modulo $\varpi_M^n$ for every $n$.
Taking the inverse limit identifies the completion with
$\mathcal O_M\langle Y\rangle$.  A function with nonzero
constant reduction is invertible in this completion, so the
same argument applies after the indicated localizations.

Write $f=a/\varpi_M^N$ with $a\in A_D$. Since the image of $f$ in
$\widehat{A_D}[1/\varpi_M]$ lies in $\widehat{A_D}$, the image of $a$
vanishes modulo $\varpi_M^N$.  Since
\[
 A_D/\varpi_M^NA_D\ \simeq\
       \widehat{A_D}/\varpi_M^N\widehat{A_D},
\]
we have $a\in\varpi_M^NA_D$ and hence $f\in A_D$.  Taking the
quotient modulo $\varpi_M$ proves the assertion about reduction.
\end{proof}

\begin{lemma}[Extension to a stationary chart]\label{geo:extension}
For a disk $D$ of Proposition~\ref{face:construction}, extract the
constant character $\Lpsi{\xi b(c_D)}$ and the coboundary
$H_D^p-H_D$ from the scalar Fourier integrand. The resulting
Artin--Schreier sheaf extends to a lisse sheaf on a localization of
\eqref{geo:chart} whose reduction is $\Lpsi{P_D}$. The difference
between its phase and $P_D^\sharp$ has a unique Artin--Schreier
primitive with reduction zero on the henselization along the special fibre.
\end{lemma}
\begin{proof}
Shrink the source neighborhood so that its chosen point is the only
point over $v=0$; its ring then satisfies Lemma~\ref{geo:integral}.
Subtract $\xi b(c_D)+(H_D^p-H_D)(Y)$ from $\xi b(c_D+s_DY)$
in \eqref{face:normal-form}, and denote the resulting function by
$f_D(Y)$. It belongs to $A_D[1/\varpi_M]$ after inverting finitely many
functions with nonzero constant reduction. Indeed, a pole in $v$
becomes a base factor times a power of $1+(s_D/c_D)Y$, which
reduces to one; all other source denominators are units at the chosen
point. The finite primitive $H_D$ has the same property.
By Proposition~\ref{face:construction}, the Gauss expansion of $f_D$
is integral, and its coefficients tend to zero because
$\val_t(s_D/c_D)>0$. Lemma~\ref{geo:integral} gives $f_D\in A_D$
with reduction $P_D$. Hence
\[
 Z^p-Z=f_D(Y),\qquad \overline{f_D}=P_D
\]
defines a finite \'etale covering of the chart, since its derivative
with respect to $Z$ is $-1$. The equation
$Z^p-Z=f_D-P_D^\sharp$ has the unique solution reducing to zero from
\eqref{cen:positive-primitive} on the henselization along the special fibre.
\end{proof}

\begin{lemma}[Simultaneous realization of the stationary disks]\label{geo:model}
The finitely many disjoint disks of
Proposition~\ref{face:construction} occur as pairwise disjoint
open affine lines in the fibre over the chosen source point of
one proper modification of a source model.  This modification is an isomorphism on the generic fibre.
Each line has the smooth affine neighborhood \eqref{geo:chart},
with the permitted localizations of Lemma~\ref{geo:integral}.
\end{lemma}

\begin{proof}
Compactify the smooth source curve and base change it to
$\mathcal O_M$, obtaining a proper smooth model $X_0$.
Index the disks by $i$, with centres $c_i$ and scales $s_i$.
On the chosen neighborhood, put $I_i=(s_i,v-c_i)$.
Its zero scheme is supported at the original closed source
point, so it glues with the unit ideal on the complement.
The blowup $X_i=\operatorname{Bl}_{I_i}(X_0)$ is proper and
generically an isomorphism.  Its $s_i$-chart has ring
\[
       (A\otimes_k\mathcal O_M)[(v-c_i)/s_i]
       =A\otimes_{k[v]}\mathcal O_M[Y_i].
\]
Indeed, for $\mathcal R=A\otimes_k\mathcal O_M$, the degree-zero
part of $\mathcal R[I_iU]_{s_iU}$ is $\mathcal R[(v-c_i)/s_i]$,
by the definition of the blowup as the Proj of its Rees algebra.
The right-hand ring is
$\mathcal O_M$-flat, since it is \'etale over
$\mathcal O_M[Y_i]$, and injects into its generic fibre;
there is therefore no further base-uniformizer torsion
relation in this presentation.  Inverting
$1+(s_i/c_i)Y_i$ avoids the horizontal section $v=0$
without removing a point of the special affine line.

If $j\ne i$, disjointness gives
\[
 \val_t(c_i-c_j)<\min\{\val_t(s_i),\val_t(s_j)\}.
\]
On the $i$-chart invert also
$1+(s_i/(c_i-c_j))Y_i$, which again reduces to one.
The pullback of $I_j$ is then the invertible principal ideal
generated by $c_i-c_j$.  The universal property of a blowup
gives a unique lift of this whole neighborhood to $X_j$.
On the lift, the reciprocal $j$-coordinate is
\begin{equation}
 \frac{s_j}{v-c_j}
   =\frac{s_j/(c_i-c_j)}{1+(s_i/(c_i-c_j))Y_i},
 \label{geo:reciprocal}
\end{equation}
which is regular and reduces to zero.

Take the schematic closure of the common generic fibre in
$\prod_{X_0}X_i$.  It is proper over $X_0$ and generically
an isomorphism.  Over a chosen $i$-chart, the lifts just
constructed give a section of the separated product
projection.  Its image is closed and isomorphic to the
chart.  The common generic fibre is schematically dense
in this image by $\mathcal O_M$-flatness, so its schematic
closure is exactly this section.  Thus this chart is an open subscheme of the modification.
By \eqref{geo:reciprocal}, on
its special line $Y_i$ is finite and every other $Y_j$
is infinite.  These lines are therefore pairwise disjoint
open subsets of the proper fibre over the original
source point.
\end{proof}

Shrink $C$ around $c_0$ so that $v$ is regular with unique zero
$c_0$ and $b$ is regular on $U=C\setminus\{c_0\}$.

\begin{lemma}[Algebraic realization of a tame coefficient]\label{geo:tame-coefficient}
The tame representation $T$ over $E=k((v))$ extends to a lisse
$L$-sheaf $\mathcal T$ on $U$ whose pullback to $\Spec E$ is $T$,
with its specified residue action. The same assertion holds for a
Weil coefficient with its prescribed Frobenius descent.
\end{lemma}
\begin{proof}
The tame fibre functors of Section~\ref{sec:tame-gauss} extend $T$
to a lisse sheaf $\widetilde T$ on $\mathbb G_{m,v,k}$: use its
action of $(I_E/P_E)\rtimes G_k$ as the action of
$\pi_1^{\mathrm t}(\mathbb G_{m,k},\bar1)$ under that identification.
Define $\mathcal T=v^*\widetilde T$ on $U$.
The induced maps on tame fundamental groups identify the compatible
roots of $v$ and the residue actions, so its pullback is $T$.
For a Weil coefficient, use the prescribed Frobenius descent as in
Section~\ref{sec:fourier-conventions}.
\end{proof}

Let $q:\mathcal X\to\Spec\mathcal O_M$ be the proper model of
Lemma~\ref{geo:model}, with geometric generic and special fibres
$\mathcal X_{\bar\eta}$ and $\mathcal X_{\bar s}$. Its generic fibre
is the base change of the compactification of $C$, so
$\mathcal U_\eta=U\times_k\Spec M$ is an open subscheme of
$\mathcal X_\eta$. Let $\mathcal T$ be the lisse sheaf of
Lemma~\ref{geo:tame-coefficient}, and let $\mathcal T_\eta$ be its pullback
to $\mathcal U_\eta$. Write
$j_\eta:\mathcal U_\eta\hookrightarrow\mathcal X_\eta$ for the inclusion.
Write $D_c^b(-,L)$ for the bounded derived category of constructible
\'etale $L$-sheaves and $j_{\eta!}$ for extension by zero. Define
\[
 \mathscr K=j_{\eta!}(\mathcal T_\eta\otimes_L\Lpsi{\xi b})
       \in D_c^b(\mathcal X_\eta,L).
\]
In the scalar case take $\mathcal T_\eta=L$.
Let $Z\subset\mathcal X_{\bar s}$ be the proper fibre over the chosen
source point and let $\iota_Z:Z\hookrightarrow\mathcal X_{\bar s}$
be its inclusion. Let
$R\Psi_q:D_c^b(\mathcal X_{\bar\eta},L)
\to D_c^b(\mathcal X_{\bar s},L)$ be the nearby-cycle functor for $q$,
and define
\[
 \mathscr A=\iota_Z^*R\Psi_q(\mathscr K|_{\mathcal X_{\bar\eta}})
        \in D_c^b(Z,L).
\]
It carries the action of $G_M$ induced by $\mathscr K$; use $W_M$
for a Weil coefficient.

\begin{proposition}[The component maps]\label{geo:split}
Suppose that on the disjoint open lines $U_D\subset Z$ one has
\[
 \mathscr A|_{U_D}\simeq B_D\otimes_L\Lpsi{P_D}
\]
in degree zero, where $B_D$ is a $G_M$-representation (a $W_M$-representation in the
Weil category), constant on the geometric line, and
$P_D\in k_M[Y]$ is reduced of degree $d_D\ge2$.  Put
$C_D=B_D\otimes_LH_c^1(\A^1_{\bar k},\Lpsi{P_D})$.
There are maps
\begin{equation}
 \bigoplus_D C_D\ \xrightarrow{\ i\ }\
         H^1(Z,\mathscr A)\ \xrightarrow{\ r\ }\
         \bigoplus_D C_D,
 \qquad ri=1,
 \label{geo:split-maps}
\end{equation}
with $\dim_L C_D=(\dim_LB_D)(d_D-1)$.  The maps are equivariant for the target action and natural
for coefficient morphisms and automorphisms of the Fourier integrand.
The middle term is the degree-one nearby-cycle stalk at the
specified source point and hence the corresponding local
Fourier stalk.  In the scalar application,
$B_D=\Lpsi{\xi b(c_D)}$. For the integrand with tame coefficient
$T$, the component is $T(c_D)\otimes_L C_D$, with its tensor-product
target action and the same naturality properties.
\end{proposition}

\begin{proof}
For the open immersion $j_D:U_D\hookrightarrow Z$,
extension by zero and restriction give maps
\begin{equation}
 H_c^1(U_D,\mathscr A|_{U_D})
    \longrightarrow H^1(Z,\mathscr A)
    \longrightarrow H^1(U_D,\mathscr A|_{U_D}).
 \label{geo:adjunction}
\end{equation}
Their composite is the usual compact-support comparison.
At infinity on $U_D\simeq\A^1$, the rank-one sheaf $\Lpsi{P_D}$ has nontrivial wild inertia
of Swan conductor $d_D$.  Its wild-inertia invariants
vanish, and the higher cohomology of that pro-$p$ group
with these $\ell$-adic coefficients vanishes because
$\ell\ne p$.  The cohomology of the boundary inertia group therefore vanishes by the Hochschild--Serre sequence.
It follows that $H_c^1\longrightarrow H^1$ is an
isomorphism.  The Euler characteristic formula gives
$\dim H_c^1=d_D-1$: $H_c^0$ vanishes, and $H_c^2$
vanishes because the rank-one sheaf is geometrically
nonconstant.  Tensoring with the constant vector space
$B_D$ gives the stated dimension.

Identify $C_D$ with $H_c^1(U_D,\mathscr A|_{U_D})$.
Define $i_D:C_D\to H^1(Z,\mathscr A)$ to be the first map in
\eqref{geo:adjunction}. Define $r_D:H^1(Z,\mathscr A)\to C_D$
as restriction to $U_D$ followed by the inverse of the comparison
$H_c^1(U_D,\mathscr A|_{U_D})\to H^1(U_D,\mathscr A|_{U_D})$.
Then $r_Di_D=\operatorname{id}_{C_D}$. If $D'\ne D$, the restriction of
$j_{D!}\mathscr A|_{U_D}$ to $U_{D'}$ is zero, so $r_{D'}i_D=0$.
The direct sums of the $i_D$ and $r_D$ therefore satisfy
\eqref{geo:split-maps}. Naturality of adjunction and of the
compact-support comparison proves their equivariance.

The Artin--Schreier covering of Lemma~\ref{geo:extension} is
\'etale over a smooth chart. Smooth local acyclicity identifies the
nearby cycles of its character sheaf with $\Lpsi{P_D}$ in degree
zero. By the nearby-cycle projection formula, tensoring the integrand
with the target representation $B_D$ tensors these nearby cycles with
$B_D$. For a quadratic residue polynomial, these maps are constructed
in \cite[(4.15.1)--(4.15.2)]{AS10}. The boundary-inertia argument
above applies to every reduced $P_D$ of degree at least two.

Write $f:\mathcal X\to X_0$ for the proper modification of
Lemma~\ref{geo:model}, where $X_0$ is the base change of the chosen
smooth compactification of $C$, and let
$q_0:X_0\to\Spec\mathcal O_M$ be its structure morphism.
Put $\mathscr K_0=(f_\eta)_*\mathscr K$ on $(X_0)_\eta$.
Since $f_\eta$ is an isomorphism, proper compatibility with nearby
cycles and proper base change on the special fibre give
\[
 R\Gamma(Z,\mathscr A)
   \simeq\bigl(R\Psi_{q_0}(\mathscr K_0|_{(X_0)_{\bar\eta}})\bigr)_{\bar c_0},
\]
where $\bar c_0$ is the chosen geometric point above $c_0$;
see \cite[Expos\'e~XIII, (2.1.7.1)]{SGA7II}.
Use the extension of the integrand prescribed in
Section~\ref{sec:fourier-conventions}. Its special stalk at $\bar c_0$
is zero because of extension by zero at the source point. The
nearby-cycle triangle therefore identifies the right side with the
vanishing-cycle stalk there.

The henselian target trait is excellent. Invariance of
nearby cycles under its completion
\cite[Expos\'e~XIII, Proposition~2.1.12(a)]{SGA7II}, followed by base
change to the finite target extension $M/\check F$, identifies the
target action with restriction to $G_M$. After shrinking the
neighborhoods in Lemma~\ref{geo:algebraization}, the source morphism
$\pi_C:C\to B$ is finite, where $B$ is an \'etale neighborhood of the
source point. Proper compatibility with nearby cycles applies also
to $\pi_C$. Taking its henselian germ selects the branches defining
$E/F$, and its finite direct image is $\Ind_{G_E}^{G_F}T$.
The degree-one stalk is consequently the summand of
$\mathfrak F_\tau(\Ind_{G_E}^{G_F}T)|_{G_M}$ belonging to the
chosen residue branch. Summing over the residue branches gives the
full restriction.
These identifications commute with source and target transport.
On a common proper refinement, they identify the inclusion and
retraction attached to the same disk chart by functoriality of proper
base change and the adjunction maps.

For the integrand with coefficient $T$, Lemma~\ref{tame:disk}
identifies its nearby cycles on $U_D$ with
$T(c_D)\otimes_L B_D\otimes_L\Lpsi{P_D}$.
Tensoring the preceding maps gives the asserted coefficient version.
\end{proof}

\section{Ramification and the component decomposition}\label{sec:ramification}

Suppose first that \(E=k((v))\) is totally ramified Galois over
\(F=k((x))\). Put \(e_0=[E:F]\) and \(H=\Gal(E/F)\), and normalize
$\ord_E(v)=1$. For $h\in H\setminus\{1\}$ and real $r\ge0$, put
\[
 r_h=\operatorname{ord}_E(h(v)-v)-1,\qquad r_1=\infty,
 \qquad H_r=\{h:r_h\ge r\},\quad H_{r+}=\{h:r_h>r\}.
\]
These are the lower ramification groups; put $N=H_1$, the wild
inertia subgroup. For \(r>0\), the Herbrand function is normalized by
\(e_0\varphi(r)=\sum_{h\in H}\min(r,r_h)\).
Write \(b(v)=b_{\rm const}+\sum_{j\ne0}b_jv^j\).
For every nonempty
\(p\)-divisibility class of the nonzero exponents set
\[
 J_s=\min\{j:b_j\ne0,\ v_p(j)=s\},\qquad B_s=b_{J_s}.
\]
Here negative exponents are allowed and \(v_p(j)=v_p(|j|)\).

\subsection{A face and its ramification jump}

\begin{lemma}[Newton faces and the Herbrand function]\label{ram:support}
For \(r>0\),
\begin{equation}\label{ram:support-function}
 \min_s(J_s+p^s r)=
 \begin{cases}
  e_0(1+\varphi(r)),& b=x,\\
  e_0(\varphi(r)-1),& b=x^{-1}.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
For rational \(r>0\), work in a valued extension in which
\(w=v(1+v^rZ)\), with \(Z\) residue-transcendental.
The first nonzero term of \((1+X)^j-1\) has degree \(p^{v_p(j)}\)
and coefficient \(j/p^{v_p(j)}\) modulo \(p\). The valuation of
\(b(w)-b(v)\) is therefore the minimum on the left of
\eqref{ram:support-function}. Terms with different active values of \(s\)
have different \(Z\)-degrees and cannot cancel. In each divisibility class the least exponent gives the minimum.
If \(j_0\) is the first prime-to-\(p\) exponent and \(j>j_0\), then
\(j+p^{v_p(j)}r>j_0+r\). Thus only the finite Laurent head
through \(j_0\) contributes to the minimum.

Weierstrass preparation gives
\[
 x(w)-x(v)=U(w,v)\prod_{h\in H}(w-h(v)),
\]
where \(U\) is a unit. The factor indexed by \(h\) has valuation
\(1+\min(r,r_h)\). This proves the first row. For \(b=x^{-1}\),
division by \(x(v)x(w)\) gives
$\ord_E(b(w)-b(v))=\ord_E(x(w)-x(v))-2e_0$.
Both sides are continuous piecewise linear functions of \(r\), so the
identity holds for all real \(r>0\).
\end{proof}

Write \(\xi=t^\epsilon\), where \(\epsilon=-1\) at target infinity
and \(\epsilon=1\) at target zero. A negative face at
\(\lambda=\val_t(v)>0\), of common weight \(\mu<0\), has active weights
\((J_s\lambda+\epsilon)/p^s\). Put
\[
 r=-\mu/\lambda,\qquad C=-\epsilon/\lambda.
\]
Its equations are \(J_s+p^s r=C\) for the active indices. In particular
\(C=\min_s(J_s+p^s r)\).

\begin{corollary}[The slope of a Newton face]\label{ram:face-slope}
The number \(r\) is a positive lower ramification jump and is an integer.
If \(a=\varphi(r)\), then
\[
 \lambda=\frac1{e_0q_\tau(a)},\qquad
 q_\tau(a)=
 \begin{cases}
  1+a,&\tau=(0,\infty),\\
  a-1,&\tau=(\infty,\infty),\\
  1-a,&\tau=(\infty,0).
 \end{cases}
\]
In the last two rows the relevant ranges are \(a>1\) and \(a<1\).
A source jump \(a=1\) gives no such face at a finite positive \(\lambda\).
\end{corollary}

\begin{proof}
At least two affine functions attain the minimum in
\eqref{ram:support-function}, so its slope changes at \(r\).
This is exactly a lower jump of \(H\). The displayed formulas follow
by substituting \(C=-\epsilon/\lambda\) in
\eqref{ram:support-function}.
\end{proof}

\subsection{The character on a stationary component}

The face equations and the integrality of $r$ make $C$ a nonzero
integer. Choose $u$ in a finite target extension with $u^{|C|}=t$,
so that $\xi u^C=1$. Let $y_0$ be a nonzero critical point of the
initial face in the coordinate $v=uY$, and put $\zeta=y_0^C$.
Any purely inseparable part of this extension is interpreted through
the equivalence of \'etale sites.

\begin{proposition}[The ramification character on a component]\label{ram:character}
For $h\in H_r$, put $a_h=\overline{(h(v)-v)/v^{r+1}}$. Define
\begin{equation}\label{ram:pairing}
 Q_\zeta(A)=\sum_s\sum_{l=1}^s
       \bigl((J_s/p^s)B_s\zeta\bigr)^{1/p^l}A^{p^{s-l}},
\end{equation}
where $s$ runs over the active indices of the face and $J_s/p^s$ is
read in $\F_p^\times$. Then $Q_\zeta(a_h)\in\F_p$, and
$h\mapsto\psi(-Q_\zeta(a_h))$ is a nontrivial character of $H_r/H_{r+}$.

For every stationary disk $D$ over $y_0$, the group $H_r$ stabilizes
$D$ and fixes its residue coordinate. On
$H_c^1(\A^1_{\bar k},\Lpsi{P_D})$, source deck pullback by $h\in H_r$
acts as multiplication by $\psi(-Q_\zeta(a_h))$.
In particular, $H_{r+}$ acts trivially.
\end{proposition}

\begin{proof}
For the active indices, put
\[
 d_s=(J_s/p^s)B_s,\qquad
 P_r(A)=\sum_s d_sA^{p^s},\qquad
 P_r^\dagger(z)=\sum_s(d_sz)^{1/p^s}.
\]
We first identify the ramification quotient with $\ker P_r$.
The leading term of \(b(h(v))-b(v)=0\) is \(P_r(a_h)\).
The map on \(H_r\) is additive, with kernel \(H_{r+}\).
Let \(s_{\min}\) and \(s_{\max}\) be the least and greatest active
indices. The left and right slopes in
\eqref{ram:support-function} are respectively
\[
 |H_r|=p^{s_{\max}},\qquad |H_{r+}|=p^{s_{\min}}.
\]
The polynomial \(P_r\) has exactly
\(p^{s_{\max}-s_{\min}}\) distinct roots, since it is a
\(p^{s_{\min}}\)-th power of a separable additive polynomial.
Thus the injection \(H_r/H_{r+}\to\ker P_r\) is an isomorphism.

For every active index, the normalized scale gives
\[
 t^{\epsilon/p^s}u^{J_s/p^s}
    =(u^{J_s-C})^{1/p^s}=u^{-r},
 \qquad J_s+p^sr=C.
\]
The critical equation is therefore
\[
 \sum_s (J_s/p^s)B_s^{1/p^s}y_0^{J_s/p^s}=0.
\]
Multiplication by $y_0^r$ gives $P_r^\dagger(y_0^C)=0$.
Replacing $u$ by $\omega u$, with $\omega^{|C|}=1$, replaces $y_0$
by $\omega^{-1}y_0$ and leaves $\zeta$ unchanged.
Telescoping \eqref{ram:pairing} gives
\[
 Q_\zeta(A)^p-Q_\zeta(A)
       =\zeta P_r(A)-A P_r^\dagger(\zeta).
\]
Hence \(Q_\zeta\) is \(\F_p\)-valued on \(\ker P_r\).
If \(s_{\min}=0\), the polynomial \(Q_\zeta\) is nonzero of degree
\(p^{s_{\max}-1}\); it cannot vanish on all the
\(p^{s_{\max}}\) roots of \(P_r\).
For \(s_{\min}=j>0\), write \(P_r=P_0^{p^j}\) and
\(\zeta'=\zeta^{1/p^j}\). The pairing polynomial differs from that for
\(P_0,\zeta'\) by
\(\sum_{a=0}^{j-1}(\zeta'P_0)^{p^a}\), which vanishes on the common
kernel. This reduces to the first case. Since a nonzero additive map
to \(\F_p\) is onto, composition with the nontrivial \(\psi\)
gives the asserted nontrivial character.

We next compute the action on a stationary disk. Write
$v=uy_0(1+X)$ with the chosen $u$, and put $n=r/|C|=-\mu>0$. The reduced local phase
has coefficient valuations at least $-n$. Write a refined disk as
$X=c+s_XY$, where $c=c_D/(uy_0)-1$ and $s_X=s_D/(uy_0)$.
Put $\sigma_D=\val_t(s_X)>0$. At its centre the reduced finite
Taylor polynomial has zero linear coefficient, remaining degrees at
least two, and coefficient valuations at least \(-n\).
Its minimal integral radius therefore satisfies
\[
                  0<\sigma_D\le n/2<n.
\]
The omitted analytic tail is positive there by
Lemma~\ref{cen:finite}. For \(h\in H_r\), the change in \(X\) has
valuation at least \(r/|C|=n\). It follows that \(h\) fixes the disk
and induces the identity on its \(Y\)-line.

The primitive removing the \(p\)-divisible powers from the original
finite head of \(\xi b(v)\) is
\[
 H_0(v,t)=
  \sum_j\sum_{l=1}^{v_p(j)}
           (b_jt^\epsilon v^j)^{1/p^l}.
\]
All exponents \(j/p^l\) are integers, including when \(j<0\).
In \(H_0(h(v),t)-H_0(v,t)\), an active summand of index \(s,l\)
has residue
\((d_s\zeta)^{1/p^l}a_h^{p^{s-l}}\).
Every inactive summand is positive: its valuation is
\[
        \frac{j+p^{v_p(j)}r-C}{p^l|C|}>0.
\]
The sum of the residues is \(Q_\zeta(a_h)\).
A refined centre has the same leading \(y_0\), hence the same \(\zeta\).

The subsequent finite polynomial primitive, expressed in \(X-c\)
before scaling, has coefficient valuations at least \(-n/p\).
Its change under a displacement of valuation at least \(n\) has
valuation at least \(n-n/p>0\). The remaining positive
Artin--Schreier primitive has zero residue, as does its transform.
Normalize every primitive to be zero at the chosen centre.
The constant \(\xi b(c_D)\) and a chosen root
\(z_D^p-z_D=\xi b(c_D)\) lie in the target splitting field,
which the source operation fixes.
The source automorphism fixes the original coordinate \(z\) in
\(z^p-z=\xi b(v)\). Thus the normalized residue coordinate changes by
\[
                       Z\longmapsto Z-Q_\zeta(a_h).
\]
On the image of the character projector $e_\psi$, the induced
pullback operator acts by
\(\psi(-Q_\zeta(a_h))\). The split inclusions of
Proposition~\ref{geo:split} are functorial for these
disk-preserving automorphisms.
\end{proof}

\subsection{The tame projector}

Put $S_0=E^N$ and $I=\Ind_{G_E}^{G_F}T$.

\begin{lemma}[Projection onto the tame summand]\label{ram:tame-projector}
There is a tame coefficient $\Theta$ over $S_0$ with specified
restriction $\Theta|_{G_E}=T$. Its canonical $N$-linearization defines
$G_F$-equivariant operators $B_h:I\to I$ by deck pullback, and
\[
 p_0=\frac1{|N|}\sum_{h\in N}B_h\in\End_{G_F}(I)
\]
is the projector onto
\[
 I^{P_F}=\Ind_{G_{S_0}}^{G_F}\Theta.
\]
\end{lemma}
\begin{proof}
Restriction identifies the tame Galois quotients of $G_{S_0}$ and
$G_E$, because $P_{S_0}\cap G_E=P_E$ and
$P_{S_0}G_E=G_{S_0}$. This gives $\Theta$ with its restriction
identification. Put $I_0=\Ind_{G_{S_0}}^{G_F}\Theta$.
The projection formula and transitivity of induction identify
\[
 \Ind_{G_E}^{G_{S_0}}T
   =\Theta\otimes_L\Ind_{G_E}^{G_{S_0}}L.
\]
Its wild invariants are $\Theta$. Since $S_0/F$ is tame,
$I_0=I^{P_F}$. The operators $B_h$ are defined as in
Section~\ref{sec:taming-data}, using the linearization of
$T=\Theta|_{G_E}$. Finite restriction and normalized trace give
$\operatorname{Im}(p_0)=I_0$; averaging gives $p_0^2=p_0$.
\end{proof}

The operators $B_h$ need not be the restrictions of the original
operators $D_h$ induced by $V$: the former recover $I^{P_F}$, whereas
the latter recover $V=(\pi_*T)^H$. Set
$\mathcal F_E=\mathfrak F_\tau(I)$ and
$P_0=\mathfrak F_\tau(p_0)\in\End_{G_{\check F}}(\mathcal F_E)$.
By Lemma~\ref{ram:tame-projector}, $P_0$ is the projector onto
$B_\tau(E,T)$.

\begin{proposition}[Orthogonality to the tame summand]\label{ram:orthogonality}
Choose a common finite target extension $M$ splitting the disks.
For each disk $D$, define the $G_M$-representation
\[
 C_D(T)=T(c_D)\otimes_L\Lpsi{\xi b(c_D)}
                  \otimes_LH_c^1(\A^1_{\bar k},\Lpsi{P_D}),
\]
and let $i_D:C_D(T)\to\mathcal F_E|_{G_M}$ be the inclusion of
Proposition~\ref{geo:split}. Then $P_0i_D=0$.
\end{proposition}

\begin{proof}
Choose a uniformizer \(w\) of \(S_0\). On the disk with centre \(c_D\) in the \(v\)-coordinate, Lemma~\ref{tame:disk} identifies the coefficient with
\(\Theta(w(c_D))\), through the compatible reduction-one roots of
\(w(v)/w(c_D)\). Every \(h\in N\) fixes \(w(v)\), because
\(w\in S_0\), and fixes the target constant \(w(c_D)\).
Thus its canonical \(N\)-linearization from \(\Theta\) acts trivially
on this coefficient evaluation.

Let \(r\) be the lower jump of the disk's face. Proposition
\ref{ram:character} and functoriality of $i_D$ give
\[
 \mathfrak F_\tau(B_h)i_D
      =\chi_D(h)i_D,\qquad
 \chi_D(h)=\psi(-Q_\zeta(a_h)),\quad h\in H_r.
\]
Choose \(h\) with \(\chi_D(h)\ne1\). Since \(H_r\subset N\),
averaging over \(N\) gives
\[
 P_0i_D=P_0\mathfrak F_\tau(B_h)i_D
       =\chi_D(h)P_0i_D.
\]
Hence \(P_0i_D=0\).

For a general residue extension, separate the residue embeddings
and apply the argument on each totally ramified branch.
The projector onto \(I^{P_F}\) commutes with this base change
and with the permutation of the branches. Thus \(P_0i_D=0\)
also holds after their direct image to \(k\).
\end{proof}

\begin{proposition}[The stationary decomposition]\label{ram:exhaustion}
After a finite target extension splitting the disks and their
residue branches, \(\bigoplus_D i_D\) is an isomorphism onto
\(\ker P_0\). Together with the boundary evaluation of
Proposition~\ref{tame:boundary}, it gives an isomorphism
\[
 I_E:B_\tau(E,T)\oplus\bigoplus_D C_D(T)
             \longrightarrow \mathcal F_E,
\]
where $C_D(T)$ is defined in Proposition~\ref{ram:orthogonality},
and the maps are maps of $G_M$-representations over the splitting
extension $M$.
\end{proposition}

\begin{proof}
Lemma~\ref{tame:disk} tensors the scalar maps of Proposition~\ref{geo:split} with \(T(c_D)\).
Their ranks are multiplied by \(m=\dim_L T\), and their
cross-composites remain zero. Proposition~\ref{ram:orthogonality}
puts their direct sum inside \(\ker P_0\).

Mackey restriction to \(P_F\) gives
\[
 \left.\Ind_{G_E}^{G_F}T\right|_{P_F}
   \simeq
 \left(\left.\Ind_{G_E}^{G_F}L\right|_{P_F}\right)^{\oplus m},
\]
because every subgroup \(P_F\cap gG_Eg^{-1}=gP_Eg^{-1}\)
acts trivially on the corresponding conjugate of \(T\).
Thus every positive-break multiplicity and the tame dimension are
multiplied by \(m\). Applying \eqref{eq:fourier-ranks} on its stated source-slope
domain and Proposition~\ref{face:ranks} yields
\[
 \sum_D m(\deg P_D-1)
          =\dim_L\mathcal F_E-\dim_L\operatorname{im}P_0.
\]
The direct sum of the $i_D$ is injective by Proposition~\ref{geo:split};
its image is therefore \(\ker P_0\).
The image of \(P_0\) is the boundary module of
Proposition~\ref{tame:boundary}, so the resulting map is \(I_E\).
\end{proof}

\begin{corollary}[Projection onto a slope]\label{ram:slope-projector}
Let \(R=\Ind_{G_E}^{G_F}L\), with source deck operators $D_h$
as in Section~\ref{sec:taming-data} for $T=L$. Define
\[
 e_r=\frac1{|H_{r+}|}\sum_{h\in H_{r+}}D_h
          -\frac1{|H_r|}\sum_{h\in H_r}D_h
        \in\operatorname{End}_{G_F}(R).
\]
The induced endomorphism $\mathfrak F_\tau(e_r)$ of
$\mathfrak F_\tau(R)$ is the identity on the components of the face at lower jump \(r\),
and is zero on the components of every other lower jump and on the
tame boundary. This face therefore belongs to the source upper slope
\(a=\varphi(r)\). The assertion remains true after tensoring with a
tame coefficient pulled back from \(F\), equipped with its
canonical pullback linearization.
\end{corollary}

\begin{proof}
On a component at \(r\), Proposition~\ref{ram:character} makes
\(H_{r+}\) trivial and \(H_r\) a nontrivial scalar character.
For a smaller jump \(r'\), both groups act trivially because they
are contained in \(H_{r'+}\). For a larger jump \(r'\), both
averages vanish because their groups contain \(H_{r'}\), which
already acts by a nontrivial scalar. Both averages are the identity
on the tame boundary. This proves the projector assertion.
For a normal subgroup \(K\) of \(H\), its left and right averages
on the regular representation agree: the sums of \(f(k^{-1}u)\)
and \(f(uk)\) coincide because \(u^{-1}Ku=K\).
Applying this to \(H_r\) and \(H_{r+}\) identifies the displayed
deck projector with the source upper-slope projector.
A coefficient pulled back from \(F\)
contributes the identity to this deck action: its tame tower is the
tower in the source uniformizer \(x\), which the deck group fixes.
\end{proof}

\section{Arithmetic descent}\label{sec:descent}

Use $\val_t$ on finite target extensions and $v_G$ for the corresponding
Gauss valuation on disk functions.
Equip \(T=\pi^*V\) with its pullback \(H\)-linearization.
This source action commutes with the target Galois action on the
Fourier integrand and on \(\mathcal F_E\). The canonical tame projector
\(P_0\) commutes with both actions.

\subsection{Stability of the disks}

\begin{lemma}[Stability of the stationary disks]\label{desc:stable}
The finite set of stationary disks in the \(v\)-coordinate is stable under target
Galois transport and source deck pullback.
\end{lemma}

\begin{proof}
The disks are defined by the phase \(\xi b(v)\), so we may
take the coefficient \(L\) and its tame projector.
Target transport preserves valuations. A source local automorphism
is an isometry on a disk $D(c,s)$ with $0<\val_t(c)<\val_t(s)$ and induces an affine map with
nonzero linear coefficient on its residue line; its higher Taylor
terms have larger valuation. By Proposition~\ref{geo:split}, the induced isomorphism of
residue coverings transports the inclusion and retraction of the
component to those of its image disk.

Two strictly nested disks cannot both have reduced nonconstant
residue for that character. Restrict an integral phase from the
larger disk to the smaller one by $Y=a+qZ$, where $a,q$ lie in a
common finite target extension, $\val_t(a)\ge0$, and $\val_t(q)>0$.
Subtract its value at the smaller centre and call the resulting function
$G_{\rm large}$; it has positive Gauss valuation. Let $G_{\rm small}$
be the normalized integral phase obtained directly on the smaller disk.
Normalize both Artin--Schreier primitives to vanish at its centre.
Their difference $A$ satisfies $A^p-A=G_{\rm small}-G_{\rm large}$.
If $v_G(A)<0$, then $v_G(A^p-A)=p\,v_G(A)<0$, contrary to the
integrality of the right side.
Thus \(A\) is integral, and its convergent reduction is a polynomial.
Reduction would express the reduced nonconstant
\(G_{\rm small}\) as an Artin--Schreier coboundary, a contradiction.

A transported disk not in the chosen set would consequently be
disjoint from every chosen disk. Lemma~\ref{geo:model} gives a common model including this disk.
Proposition~\ref{geo:split} would then give an additional split
summand of positive rank. If $\gamma$ denotes the transport, write
$\gamma D$ for the transported support, let
$\gamma_D:C_D(L)\to C_{\gamma D}(L)$ be its component map, and let
$\gamma_{\mathcal F}:\mathcal F_E\to\mathcal F_E$ be its action on the
Fourier stalk. The common-model comparison in
Proposition~\ref{geo:split} gives
\[
 \begin{aligned}
 i_{\gamma D}\gamma_D&=\gamma_{\mathcal F}i_D,\\
 P_0i_{\gamma D}
   &=\gamma_{\mathcal F}(P_0i_D)\gamma_D^{-1}=0,
 \end{aligned}
\]
since $P_0$ commutes with transport and $P_0i_D=0$ by
Proposition~\ref{ram:orthogonality}. The additional summand therefore
lies in $\ker P_0$, contradicting Proposition~\ref{ram:exhaustion}.
\end{proof}

Index the stationary disks by $i$, writing $D_i$ for the disk and
$c_i,s_i$ for its centre and scale. For a source or target transport
$\gamma$, the index $\gamma i$ denotes the support to which
transport sends regular functions on $D_i$. In particular,
pullback by a source automorphism sends a support to its inverse
image.

\subsection{The scalar and coefficient cocycles}

Put $\Phi(v)=\xi b(v)$ and let $z$ be the coordinate of the original
cover $z^p-z=\Phi(v)$. For each $i$, choose $z_i$ in an algebraic
closure of $\check F$ with $z_i^p-z_i=\Phi(c_i)$, and put
$Y_i=(v-c_i)/s_i$. Choose a finite target extension containing the
centres, scales, residue branches and these roots. Write $M$ for this extension
and $k_M$ for its residue field. Lift residue polynomials through
$k_M\hookrightarrow\mathcal O_M$ and continue to denote them by $P_i$.
Let $H_i$ and $R_i^+$ be the algebraic primitive and the positive-Gauss-valuation
remainder in \eqref{face:normal-form}. Let $h_i^+$ be the unique
primitive of $R_i^+$ reducing to zero, as in \eqref{cen:positive-primitive}.
The normalization on disk $i$ is
\begin{equation}\label{desc:normalization}
 \begin{split}
 \Phi=\xi b
   &=\Phi(c_i)+P_i(Y_i)+(H_i^p-H_i)(Y_i)+R_i^+(Y_i),\\
 \kappa_i&=z_i+H_i+h_i^+,\qquad Z_i=z-\kappa_i.
 \end{split}
\end{equation}
Here $P_i(0)=H_i(0)=R_i^+(0)=0$, and $\kappa_i$ is defined on the
henselian neighborhood of the special affine line. Then \(Z_i^p-Z_i=P_i(Y_i)\).

Enlarge $M$ to contain all conjugates of the finitely many chosen
constants, so that it is stable under $G_{\check F}$.
For each disk $D_i$, put $\mathscr B_i=M\langle Y_i\rangle$.
For $\gamma=(h,g)\in H\times G_{\check F}$ and $j=\gamma i$, define
\[
 A_{\gamma,i}:\mathscr B_i\longrightarrow\mathscr B_j
\]
to be the $g$-semilinear ring isomorphism induced by the source
substitution $h$ and the target coefficient action $g$, with the
support convention above. Thus $A_{\gamma,i}(a)=g(a)$ for $a\in M$.
The source and target substitutions preserve $\Phi$.
Define $f_{\gamma,i}\in\mathscr B_j$ by
$A_{\gamma,i}(Y_i)=f_{\gamma,i}(Y_j)$; its reduction is affine with
nonzero linear coefficient. The indexed composition law is
\[
 A_{\gamma,\delta i}\circ A_{\delta,i}=A_{\gamma\delta,i}.
\]
Extend $A_{\gamma,i}$ to the covering algebras by fixing $z$, and denote
this extension by
\[
 \widetilde A_{\gamma,i}:
 \mathscr B_i[z]/(z^p-z-\Phi)
 \longrightarrow\mathscr B_j[z]/(z^p-z-\Phi).
\]
Define $D_{\gamma,i}=\kappa_j-A_{\gamma,i}(\kappa_i)\in\mathscr B_j$.
In the Weil category replace $G_{\check F}$ by $W_{\check F}$.

\begin{proposition}[Descent on the residue cohomology]\label{desc:cocycle}
The function \(D_{\gamma,i}\) is integral and satisfies
\begin{align}
 \widetilde A_{\gamma,i}Z_i&=Z_j+D_{\gamma,i},\notag\\
 D_{\gamma,i}^p-D_{\gamma,i}
     &=A_{\gamma,i}P_i-P_j,\label{desc:torsor-cocycle}\\
 D_{\gamma\delta,i}
     &=D_{\gamma,\delta i}+A_{\gamma,\delta i}D_{\delta,i}.\notag
\end{align}
Let $\mathcal C_i$ be the residue cover
$Z_i^p-Z_i=\overline P_i(Y_i)$ over $k_M$.
The reductions define an isomorphism
$\theta_{\gamma,i}:\mathcal C_j\to{}^g\mathcal C_i$, where
${}^g\mathcal C_i$ is obtained by applying $g$ to its coefficients.
Its pullback, composed with the coefficient-conjugation identification
$H_c^1(\mathcal C_{i,\bar k},L)\to
H_c^1({}^g\mathcal C_{i,\bar k},L)$, preserves the character summands.

Define $t_{\gamma,i}:T(c_i)\to T(c_j)$ by transporting the original
coefficient linearization through the isomorphisms of
Lemma~\ref{tame:disk}. Define
\[
 S_i=\Lpsi{\Phi(c_i)}\otimes_L
          H_c^1(\A^1_{\bar k},\Lpsi{\overline P_i}).
\]
The chosen roots $z_i$ trivialize the first factors. In these
trivializations let $s_{\gamma,i}:S_i\to S_j$ be the cohomology map
induced by $\theta_{\gamma,i}$ and coefficient conjugation above.
Define the $L$-linear component map
\[
 \mathcal A_{\gamma,i}=t_{\gamma,i}\otimes s_{\gamma,i}:
       C_{D_i}(T)\longrightarrow C_{D_j}(T).
\]
These maps satisfy
$\mathcal A_{\gamma,\delta i}\circ\mathcal A_{\delta,i}
=\mathcal A_{\gamma\delta,i}$.
The source and target actions commute.
\end{proposition}

\begin{proof}
The first two identities follow from \eqref{desc:normalization}
and \(A_{\gamma,i}\Phi=\Phi\).
The right side of the second identity is integral.
Negative Gauss valuation of \(D_{\gamma,i}\) would give
$v_G(D_{\gamma,i}^p-D_{\gamma,i})=p\,v_G(D_{\gamma,i})<0$;
hence \(D_{\gamma,i}\) is integral.
The primitives $h_i^+$ and their transports have zero reduction. Hence the finite
expression
\[
             z_j-g(z_i)+H_j-A_{\gamma,i}H_i,
\]
where \(g\) is the target part of \(\gamma\), has nonnegative
Gauss valuation and the same residue as \(D_{\gamma,i}\).
Lemma~\ref{geo:integral} makes this expression regular on the
special affine line, so its residue is a polynomial.

Writing bars for reduction, the coordinate homomorphism
$\theta_{\gamma,i}^*:k_M[{}^g\mathcal C_i]\to k_M[\mathcal C_j]$ is
\[
 Y_i\longmapsto\overline f_{\gamma,i}(Y_j),\qquad
 Z_i\longmapsto Z_j+\overline D_{\gamma,i}(Y_j).
\]
Its defining equation is
\(\overline D_{\gamma,i}^{\,p}-\overline D_{\gamma,i}
=g(\overline P_i)(\overline f_{\gamma,i})-\overline P_j\).
It is invertible, since transport is invertible, and commutes with
all \(\F_p\)-translations.

The cocycle follows before reduction from cancellation:
\[
 \begin{split}
 D_{\gamma,\delta i}+A_{\gamma,\delta i}D_{\delta,i}
 &=(\kappa_{\gamma\delta i}-A_{\gamma,\delta i}\kappa_{\delta i})
     +A_{\gamma,\delta i}(\kappa_{\delta i}-A_{\delta,i}\kappa_i)\\
 &=\kappa_{\gamma\delta i}-A_{\gamma\delta,i}\kappa_i.
 \end{split}
\]
Since the source and target transports commute, the same identity
gives equality of their two mixed composites.

Transfer the original coefficient linearizations through the natural
identifications of Lemma~\ref{tame:disk}. Conjugation by these fixed
identifications preserves their cocycle and the commutation of source
and target transport. Tensoring with the scalar transitions gives
the asserted operators.

If \(k_E/k\) is nontrivial, index the source branches by
\(\beta:k_E\hookrightarrow\bar k\).
Target transport sends \(\beta\) to \(g\beta\), while source
support pullback sends it to \(\beta h^{-1}\).
The equality \(g(\beta h^{-1})=(g\beta)h^{-1}\) proves the required
commutation on these branches. The sum over the branches, with these permutations and coefficient
maps, is their direct image to \(k\).
\end{proof}

The contribution $z_j-g(z_i)$ to $D_{\gamma,i}$ gives the descent
of the stationary line $\Lpsi{\Phi(c_i)}$ in~\eqref{eq:component}.
For example, suppose $k=\F_q$ and $\Phi(c_i)=a\in k$, and let
$g\in G_{\check F}$ lift $\Frob_k$. Then
\(z_i-g(z_i)=\Tr_{\F_q/\F_p}(a)\);
the resulting translation acts by
\(\psi(\Tr_{\F_q/\F_p}(a))\).
Indeed, iterating $z_i^p-z_i=a$ gives
$z_i^q-z_i=\Tr_{\F_q/\F_p}(a)$, and $g$ is the inverse
of arithmetic Frobenius.

\subsection{Comparison with the local Fourier representation}\label{sec:fourier-comparison}

For a disk $D_i$ with its residue branch, define $M_{D_i}(T)$ to have
underlying $L$-space $C_{D_i}(T)$ and stabilizer action
\[
 G_{\check F_{D_i}}\longrightarrow\operatorname{GL}_L(C_{D_i}(T)),
 \qquad g\longmapsto\mathcal A_{(1,g),i}.
\]
Proposition~\ref{desc:cocycle} gives the action law. In the Weil
category use $W_{\check F_{D_i}}$ in place of $G_{\check F_{D_i}}$.

\begin{proposition}[Equivariant comparison]\label{desc:comparison}
The component operators of Proposition~\ref{desc:cocycle} make \(I_E\) in Proposition~\ref{ram:exhaustion}
\(H\times G_{\check F}\)-equivariant, and \(H\times W_{\check F}\)-equivariant
in the finite-field Weil category. The sum over a target orbit
is induced from the separable field fixed by the stabilizer of
the disk with its residue branch.

Write $i_i,r_i$ for the inclusion and retraction of
Proposition~\ref{geo:split} for the component $D_i$, and let
\(r_0:\operatorname{im}P_0\to B_\tau(E,T)\) be the boundary
identification. Define the $L$-linear map
$\mathcal R_E:\mathcal F_E\to B_\tau(E,T)\oplus\bigoplus_iC_{D_i}(T)$ by
\begin{equation}\label{desc:inverse}
 \mathcal R_E(w)=\bigl(r_0P_0w,\ (r_i(1-P_0)w)_i\bigr).
\end{equation}
This map is the inverse of $I_E$.
\end{proposition}

\begin{proof}
The scalar transition maps are coordinate maps in the original
Artin--Schreier torsor, and the coefficient transitions are the
original linearizations expressed in the disk evaluations.
Nearby cycles, restriction, extension-by-zero adjunction and proper
base change are functorial for these maps. The split inclusions
therefore intertwine the displayed component operators with the
original actions on \(\mathcal F_E\). The boundary identification is natural
by Proposition~\ref{tame:boundary}, and \(P_0\) commutes with both
actions. Thus \(I_E\) is equivariant, and it is an isomorphism by
Proposition~\ref{ram:exhaustion}.

The identities $r_ii_i=\operatorname{id}_{C_{D_i}(T)}$,
$r_ii_j=0$ for $i\ne j$, and $P_0i_D=0$ give \(\mathcal R_EI_E=1\);
surjectivity gives \(I_E\mathcal R_E=1\). The factors \(1-P_0\) ensure that
these retractions annihilate the boundary.

Over the splitting field, the scalar stationary line has finite
inertia and the residue cohomology is unramified. Together with
the continuous action on \(T(c_D)\), this proves continuity in
the Galois category and continuity on inertia in the Weil category.
If \(G_{\check F_D}\) is the stabilizer of the disk with its residue branch,
\eqref{desc:torsor-cocycle} identifies its orbit sum with
\(\Ind_{G_{\check F_D}}^{G_{\check F}}M_D(T)\) by transport along coset
representatives. Purely inseparable extensions preserve this
Galois group and its orbit. The source group can permute the
target orbits, so its average acts on their direct sum.

A change of centre within the same disk, or of scale, torsor root
or primitive, gives an isomorphism of the normalized charts and
Artin--Schreier coverings.
The coefficient identifications of Lemma~\ref{tame:disk} are
natural for this isomorphism. Substitution in
\eqref{desc:torsor-cocycle} conjugates the descent operators,
so the induced isomorphism of components is \(G_{\check F}\)-equivariant,
or \(W_{\check F}\)-equivariant in the Weil category.
\end{proof}

\begin{corollary}[Monodromy on a stationary component]\label{desc:monodromy}
Let $M/\check F$ split a stationary component, and normalize
$\ord_M(\varpi_M)=1$, so $\ord_M=e(M/\check F)\val_t$.
Choose tame generators using compatible roots of unity. If $N_T$
is the logarithm of the unipotent part of the tame monodromy of $T$,
then the nilpotent monodromy operator on the component
$T(c_D)\otimes_L S_D$, where
\[
 S_D=\Lpsi{\xi b(c_D)}\otimes_L
       H_c^1(\A^1_{\bar k},\Lpsi{P_D}),
\]
is
\[
 N_D=\ord_M(c_D)N_T\otimes\operatorname{id}_{S_D}.
\]
\end{corollary}
\begin{proof}
Write $c_D=\varpi_M^m u_D$ with $u_D$ a unit. The maps of tame
root extensions
\[
 v^{1/n}\longmapsto\varpi_M^{m/n}u_D^{1/n},\qquad (n,p)=1,
\]
together with the residue embedding, define the action on $T(c_D)$.
Thus evaluation multiplies the tame logarithm by $\ord_M(c_D)$.
The stationary line has finite inertia and the residue cohomology
is unramified, so both factors of $S_D$ have zero nilpotent monodromy.
\end{proof}

\begin{proposition}[Independence of the source uniformizer]\label{desc:parameter}
Replacing a formal uniformizer $v$ of $E$ by a uniformizer $w$ on
an algebraic source curve identifies the stationary disks, their
residue polynomials, and the component representations $M_D(T)$. The identifications preserve the exact phase at
each centre and commute with the source and target actions, in
both the Galois and Weil categories.
\end{proposition}
\begin{proof}
On a fixed residue branch write
$w=g(v)=a_1v+a_2v^2+\cdots$, with $a_i\in k_E$ and $a_1\ne0$.
On a disk $v=c+sY$ over a common finite extension $M/\check F$,
with $0<\val_t(c)<\val_t(s)$, one has
\[
 v_G\!\left(\frac{g(c+sY)-g(c)}{a_1s}-Y\right)>0.
\]
The inverse series has the same property. Thus $g$ identifies this
disk with $D(g(c),a_1s)$ and induces the identity on their residue
coordinates. The phase and its value at the centre are unchanged,
since both expressions for $b$ represent the same element of $E$.
Transport the Artin--Schreier primitive to the $w$-disk and truncate
its convergent expansion with error of positive Gauss valuation.
The resulting polynomial primitive still leaves an integral phase
with residue $P_D$. Lemma~\ref{geo:integral} makes this phase regular
on an algebraic chart, and~\eqref{cen:positive-primitive} removes the
positive remainder. Proposition~\ref{geo:split} therefore applies to
the transported disk.

First take the coefficient $L$, and let
$j_D:C_D(L)\to\mathcal F_E|_{G_M}$ be the split inclusion constructed
on the transported algebraic chart. Let $r$ be the lower jump of the
face of $D$. The change of coordinates preserves the
ramification-character calculation of Proposition~\ref{ram:character}.
Naturality of the component maps under the source deck action gives
\[
 \mathfrak F_\tau(B_h)j_D
    =\psi(-Q_\zeta(a_h))j_D,\qquad h\in H_r.
\]
Choose $h$ for which this scalar is not one. Averaging over $N$, as
in Proposition~\ref{ram:orthogonality}, gives $P_0j_D=0$.
The argument excluding strictly nested disks in Lemma~\ref{desc:stable}
applies to any two disks with nonconstant reduced residue for this phase.
Consequently a transported disk is either equal to a disk constructed
in the $w$-coordinate or disjoint from all of them. The latter is
impossible: Lemma~\ref{geo:model} and Proposition~\ref{geo:split}
would give an additional positive-rank summand in $\ker P_0$,
contradicting Proposition~\ref{ram:exhaustion}. The rank count in
Proposition~\ref{face:ranks} then shows that every $w$-disk occurs.
Finally, evaluation of $T$ at $v=c$ is evaluation of the same
representation at $w=g(c)$. Lemma~\ref{tame:disk} and the normalized
cover identifications conjugate the operators
\eqref{desc:torsor-cocycle}, including the residue-branch permutations.
This proves the parameter comparison with its source and target
actions, for both Galois and Weil coefficients.
\end{proof}

\subsection{Restriction, trace and independence of the cover}

Use $C_\tau(E,T)$ and its actions as defined in
Theorem~\ref{thm:main} and Proposition~\ref{desc:comparison}.
Let \(E'/E/F\) be a tower with \(E'/F\) and \(E/F\) finite Galois,
and let \(K=\Gal(E'/E)\), \(d=|K|\), and \(T'=V|_{G_{E'}}\).
The action of \(K\) here is the original pullback linearization
through \(E'/E\). Write
$\operatorname{Av}_K=d^{-1}\sum_{h\in K}\mathcal D_h$ for its averaging
endomorphism on $C_\tau(E',T')$.

\begin{proposition}[Restriction and trace under refinement]\label{desc:refinement}
There are natural maps
\[
 J:C_\tau(E,T)\to C_\tau(E',T'),\qquad
 Q:C_\tau(E',T')\to C_\tau(E,T),
\]
satisfying
\[
                  QJ=1,\qquad JQ=\operatorname{Av}_K.
\]
They are equivariant for \(\Gal(E'/F)\), acting on
\(C_\tau(E,T)\) through \(\Gal(E/F)\), and for \(G_{\check F}\)
(or \(W_{\check F}\) in the Weil category). They compose in towers.
\end{proposition}

\begin{proof}
Let $q:\Spec E'\to\Spec E$, let $\pi:\Spec E\to\Spec F$, and put
$\pi'=\pi\circ q$; thus $T'=q^*T$.
Define $u:\pi_*T\to\pi'_*T'$ by the unit $T\to q_*q^*T$,
and define $\operatorname{tr}:\pi'_*T'\to\pi_*T$ by summing the
sections on the finite fibres of $q$.
For $h\in K$, let $A_h:\pi'_*T'\to\pi'_*T'$ be the deck pullback
operator with the linearization of $T'=q^*T$.
These are maps of $G_F$-representations and satisfy
\[
 \operatorname{tr}u=d\,1,\qquad
 u\operatorname{tr}=\sum_{h\in K}A_h.
\]
Locally for the \'etale topology, $u$ is the diagonal map and
$\operatorname{tr}$ is the sum map on $d$ copies of the coefficient.
The deck operators permute these copies, so their sum sends every
entry to the sum of the entries. This proves both identities.

Extend the maps by zero at the source point and apply the local
Fourier construction with its slope projection. Denote the resulting
maps by
$U:\mathcal F_E\to\mathcal F_{E'}$ and
$\Tr:\mathcal F_{E'}\to\mathcal F_E$.
Functoriality preserves the two identities, both group actions,
and composition in towers.

Use the comparison of Proposition~\ref{desc:comparison} and the
inverse \eqref{desc:inverse} to define
\[
 J=\mathcal R_{E'}UI_E,\qquad
 Q=d^{-1}\mathcal R_E\Tr I_{E'}.
\]
Inserting \(I_E\mathcal R_E=1\) and \(I_{E'}\mathcal R_{E'}=1\) into the composites
gives $QJ=1$ and
$JQ=d^{-1}\sum_{h\in K}\mathcal R_{E'}\mathfrak F_\tau(A_h)I_{E'}
=\operatorname{Av}_K$ on $C_\tau(E',T')$.
Division by \(d\) is performed in \(L\), where it is allowed even if
\(\ell\mid d\). The \(J\)'s compose because restrictions compose;
the normalized \(Q\)'s compose because traces compose and degrees
multiply.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose a taming cover by Lemma~\ref{tame:finite} and put
\(T=\pi^*V\). The pullback \(H\)-linearization gives
\(V=(\pi_*T)^H\). Exactness of \(\mathfrak F_\tau\) therefore gives
\(\mathfrak F_\tau(V)=\mathcal F_E^H\).
The component decomposition of Proposition~\ref{ram:exhaustion}
is \(H\)- and target-equivariant by Proposition~\ref{desc:comparison}.
Grouping its summands into target orbits and taking \(H\)-invariants
gives \eqref{eq:main}, with the component presentation
\eqref{eq:component}.

For a refinement, Proposition~\ref{desc:refinement} identifies
\(C_\tau(E,T)\) with \(C_\tau(E',T')^K\); taking the quotient
source invariants compares the two formulas for \(V\).
A common Galois compositum compares any two taming covers.
For a coefficient morphism or a short exact sequence in \(V\),
choose a common taming extension. The disks then depend only on
the common scalar phase. The Gauss module, the tame-tower
identifications, the split maps and trace are natural in the
coefficient. The component functors and finite-group invariants
are exact over \(L\), so these identifications commute with the
short exact sequence. They also commute with scalar extension of
\(L\). Propositions~\ref{desc:comparison} and~\ref{desc:parameter}
give independence of the coordinate and torsor choices.
\end{proof}

\section{Quadratic specializations and the Legendre formula}
\label{sec:legendre}

For the quadratic calculation assume $p>2$. On the affine line with coordinate $Y$, put
$\Gpsi=H_c^1(\A^1_{\bar k},\Lpsi{Y^2})$, inflated through the
residue action in local formulas, and let
$\chi_2:\mu_2(\bar k)\to L^\times$ be the nontrivial character.
For $A\in K^\times$, where $\operatorname{char}K\ne2$, define
$\Ktwo{A}(g)=g(\sqrt A)/\sqrt A$ for $g\in G_K$.
For a finite field $k_0$ of odd characteristic, let $\chi_{2,k_0}$
be its quadratic multiplicative character.

\begin{lemma}\label{gauss:line}
For $A\in k^\times$ and $B\in k$, the following are
$G_k$-equivariant isomorphisms of lines:
\[
 \begin{aligned}
 H_c^1(\A^1_{\bar k},\Lpsi{AY^2+BY})
 &\simeq\Lpsi{-B^2/(4A)}\otimes\Ktwo{A}\otimes\Gpsi,\\
 \Gpsi&\simeq H_c^1(\mathbb G_{m,\bar k},\mathcal K_{\chi_2}\otimes\mathcal L_\psi).
 \end{aligned}
\]
For $k=\F_q$, geometric Frobenius acts on $\Gpsi$ by
$-\sum_{y\in k}\psi(\Tr_{k/\F_p}(y^2))$.
\end{lemma}
\begin{proof}
The square map has constant and quadratic Kummer summands. Since
$H_c^*(\A^1_{\bar k},\mathcal L_\psi)=0$, this gives the second
isomorphism and the action $-1$ of $Y\mapsto-Y$.
Completing the square and scaling by $\sqrt A$ give the first,
including its Kummer descent; the trace formula gives the scalar.
\end{proof}

For any prime $p$, a characteristic-$p$ ring $A$, and $m\ge0$, write $W_{m+1}(A)$
for $p$-typical Witt vectors, with Witt operations.
Define $\Fr_p:W_{m+1}(A)\to W_{m+1}(A)$ by $(a_i)\mapsto(a_i^p)$
and, for $m\ge1$, $V:W_m(A)\to W_{m+1}(A)$ by $(a_i)\mapsto(0,a_i)$;
put $\Fr_{p^h}=\Fr_p^h$ for $h\ge1$.
Over a $k$-scheme $X$, a Witt vector
$\mathbf a\in W_{m+1}(\Gamma(X,\mathcal O_X))$ defines the torsor
$\pi_{\mathbf a}:Y_{\mathbf a}\to X$ given by
$(\Fr_p-1)\mathbf z=\mathbf a$.
Extend $L$ to contain a primitive $p^{m+1}$-th root of unity and
choose an additive character $\Psi_m:W_{m+1}(\F_p)\to L^\times$ with
$\Psi_m(V^mc)=\psi(c)$ for $c\in\F_p$.
For $\mathbf c\in W_{m+1}(\F_p)$, define
$d_{\mathbf c}:Y_{\mathbf a}\to Y_{\mathbf a}$ by
$d_{\mathbf c}^*\mathbf z=\mathbf z+\mathbf c$.
Its pullback induces $T_{\mathbf c}\in\operatorname{Aut}_X((\pi_{\mathbf a})_*L)$.
Define
$\mathcal L_{\Psi_m}(\mathbf a)=\operatorname{Im}(e_{\Psi_m})$, where
$e_{\Psi_m}=p^{-m-1}\sum_{\mathbf c}\Psi_m(\mathbf c)^{-1}T_{\mathbf c}
\in\operatorname{End}_X((\pi_{\mathbf a})_*L)$.
This idempotent selects a rank-one lisse sheaf.
For $E=k((u))$ and $n\ge0$, define $\operatorname{fil}_nW_{m+1}(E)$
by the inequalities $p^{m-i}\ord_E(a_i)\ge-n$ for $0\le i\le m$.
Define $D_m:W_{m+1}(E)\to E\,du$ by
$D_m(\mathbf a)=\sum_{i=0}^ma_i^{p^{m-i}-1}da_i$.
For the remainder of this section assume $p>2$.
Let $T_z,\check T_{\check z}$ be the henselizations at closed points
$z,\check z$ of the two projective lines, with generic points
$\eta_z,\check\eta_{\check z}$.
For a coefficient $\mathcal U$ on $\eta_z$, define
$\mathfrak F_{(z,\check z)}(\mathcal U)$ by the construction of
Section~\ref{sec:fourier-conventions} on
$T_z\times_k\check T_{\check z}$, using the integrand
$\operatorname{pr}_z^*\mathcal U_!\otimes
\overline{\mathcal L}_\psi(b\xi)$. Here $\operatorname{pr}_z$ is
the first projection, $\mathcal U_!$ is extension by zero at $z$,
and the kernel is extended by zero from its regular locus.
The degree-one vanishing-cycle stalks for the second projection,
with their target Galois actions, give a coefficient on
$z\times_k\check\eta_{\check z}$~\cite[(3.4.1)]{AS10}.
Let $S$ be the spectrum of a henselian discrete valuation ring over
$k$, with generic point $\eta$,
perfect residue field $k_S$ finite over $k$, and finite generically
\'etale maps $f:S\to T_z$, $\check f:S\to\check T_{\check z}$.
Write $b,c$ for the meromorphic functions on $S$ obtained by pulling
back the affine coordinates under $f,\check f$, respectively.
For finite $z$, put $\widetilde f=(q_zf,\check f):
S\to z\times_k\check T_{\check z}$, where
$q_z:T_z\to z$ comes from the unique residue-field section.
Choose a uniformizer $u$ and identify the completed field of $S$
with $E=k_S((u))$.
For $\mathbf a\in W_{m+1}(E)$ with
$D_m(\mathbf a)=\alpha\,du\ne0$, put
$n=-\ord_E(u\alpha)$ and $\nu(h)=\ord_E(uh'/h)$ for $h=b,c$.
The weak Legendre conditions~\cite[\S\S2.13 and~2.16]{AS10} are
\begin{equation}\label{leg:conditions}
 \mathbf a\in\operatorname{fil}_nW_{m+1}(E),\qquad
 2\ord_E(\alpha+cb')\ge-n+\nu(c),\qquad
 2\nu(b)+p\nu(c)<(p-2)n.
\end{equation}
\begin{proposition}[The Legendre formula]\label{leg:formula}
Let $\mathcal G,\mathcal T$ be coefficients on $\eta$, with
$\mathcal T$ tame and
$\mathcal G|_E\simeq\mathcal T|_E\otimes\mathcal L_{\Psi_m}(\mathbf a)$,
satisfying~\eqref{leg:conditions}.
If $z$ is finite, then necessarily $\check z=\infty$.
For $z=\infty$, assume that $\check z=0$ and all slopes of
$f_*\mathcal G$ are $<1$, or that $\check z=\infty$ and all are $>1$.
Put
\begin{equation}\label{leg:stationary-line}
 \mathcal G_{\rm stat}=\mathcal G\otimes\Lpsi{bc}
       \otimes\Ktwo{-c'/(2b')}\otimes\Gpsi.
\end{equation}
Then, with the specified Galois or finite-field Weil actions,
\begin{equation}\label{leg:fourier}
 \mathfrak F_{(z,\check z)}(f_*\mathcal G)\simeq
 \begin{cases}\widetilde f_*\mathcal G_{\rm stat},&z\ne\infty,\\
 \check f_*\mathcal G_{\rm stat},&z=\infty.
 \end{cases}
\end{equation}
For finite $z$, the target is $z\times_k\check\eta_\infty$, whose
completed field is $\check F_z=k(z)((t))$; otherwise it is $\check F$.
\end{proposition}
\begin{proof}
First take $k_S=k$. Set $\epsilon=\alpha+cb'$ and
$r=(n-\nu(c))/2>0$. The inequalities give
$\ord_E(ub'c)=-n$, $\ord_E(u^2b'c')=-2r$, and
\begin{equation}\label{leg:bounds}
 pr>n+\nu(b),\qquad \ord_E(u\epsilon)+r\ge1,\qquad
 (p-2)r>\nu(b)+\nu(c).
\end{equation}
Choose $q^2=u^{2r}$ and set $s=uq$, $v=u+sY$.
The bounds verify the hypotheses of~\cite[Corollary~2.12]{AS10},
which gives residue $\overline{-s^2b'c'/2}\,Y^2$ for
$\mathbf a(v)-\mathbf a(u)+V^m(c(u)(b(v)-b(u)))$.
Its extension over the affine residue line and the separation of
target-conjugate disks are~\cite[Proposition~4.11 and Remark~4.12]{AS10};
for half-integral $r$ apply them after the tame quadratic extension.
Each disk contains just one root of $c(v)=c(u)$, so its stabilizer is $G_E$.

Lemma~\ref{tame:disk} makes $\mathcal T$ constant on the disk.
Since $-s^2b'c'/2=(-c'/(2b'))(sb')^2$, Lemma~\ref{gauss:line}
and the transport maps in Proposition~\ref{desc:cocycle} identify
its contribution with $\mathcal G_{\rm stat}$, including descent.
The split maps of Proposition~\ref{geo:split} used in
Theorem~\ref{thm:main} therefore give an inclusion of the stated direct image.
The conductor formula~\cite{Bry83,Kat89}, as recalled in
\cite[\S2.5]{AS10}, gives $\Sw(\mathcal G)=n\rk\mathcal T$:
the nonzero degree-$n$ class of $D_m(\mathbf a)$ prevents a lower
filtration representative. If $e_f,\delta_f$ are the ramification index and different exponent,
formula~\eqref{eq:conductor-induction} gives
$\Sw(f_*\mathcal G)=(n+\delta_f-e_f+1)\rk\mathcal T$.
Here $\delta_f=\ord_E(b')$ at finite $z$ and
$\ord_E(b')-2\ord_E(b)$ at infinity. Together with
$\ord_E(ub'c)=-n$, this gives
$\rk\mathfrak F_{(z,\check z)}(f_*\mathcal G)
=\deg(\check f)\rk\mathcal T$ by~\eqref{eq:fourier-ranks}.
At finite $z$, $-\ord_E(c)=n+\ord_E(b')+1>0$.
Thus the inclusion is an isomorphism. Summing over residue embeddings
proves the general case, with direct image $\widetilde f_*$ at finite $z$.
Naturality in $\mathcal T$ and equivariance of the transport maps
give the Galois and Weil isomorphisms.
\end{proof}
For $\rk\mathcal T=1$, this is Abbes--Saito's formula
\cite[Theorems~3.7 and~3.9]{AS10}.

\section{Power-map inductions}\label{sec:powers}

Assume $p>2$. For a positive integer $n$ prime to $p$, let $[n]$ denote the map
$v\mapsto v^n$, also on the punctured local fields.
Let $E=k((u))$, and let $e\ne0$ and $s>0$ be integers with
$p\nmid2es(s+e)$.
Let $a\in E$ have leading term $a_{-s}u^{-s}$, $a_{-s}\ne0$,
and let $\mathcal T$ be a continuous tame coefficient. Put
$b=u^e$, $c=-a'/b'$, and $\beta=a+bc$.
Define $\gamma:\Spec E\to\Spec F$ by $x=u^{|e|}$, and
$\delta:\Spec E\to\Spec\check F$ by $t=c^{-1}$ for $s+e>0$
and $t=c$ for $s+e<0$.
\begin{corollary}[Fourier transforms of power-map inductions]\label{pow:formula}
The maps $\gamma,\delta$ have tame degrees $|e|,|s+e|$, and
\begin{equation}\label{pow:fourier}
 \mathfrak F_\tau\gamma_*(\Lpsi{a}\otimes\mathcal T)
 \simeq\delta_*(\Lpsi{\beta}\otimes\mathcal T
                         \otimes\Ktwo{-u^2b'c'/2}\otimes\Gpsi).
\end{equation}
Here $\tau=(0,\infty)$ for $e>0$, $(\infty,\infty)$ for
$e<0$, $s>|e|$, and $(\infty,0)$ for $e<0$, $s<|e|$.
The rank is $|s+e|\rk\mathcal T$.
\end{corollary}
\begin{proof}
Put $\kappa=-u^2b'c'/2$. The leading terms, with each quotient in $1+uk[[u]]$, are
\begin{equation}\label{pow:leading}
 c\sim\frac{s}{e}a_{-s}u^{-s-e},\qquad
 \beta\sim\frac{s+e}{e}a_{-s}u^{-s},\qquad
 \kappa\sim\frac{s(s+e)}2a_{-s}u^{-s}.
\end{equation}
For $a\in k[u^{-1}]$, apply Proposition~\ref{leg:formula} with
$m=0$, $n=s$: $a'+cb'=0$, $\nu(b)=\nu(c)=0$, and the source
slope is $s/|e|$. The quadratic factors agree because
$\kappa=(-c'/(2b'))(ub')^2$.
For $a=a_0+h$, $a_0\in k[u^{-1}]$, $h\in uk[[u]]$, define
$c_0,\beta_0,\kappa_0$ using $a_0$. Hensel's lemma gives
$j=u(1+O(u^{s+1}))$ with $c_0(j)=c$.
Taylor expansion gives
$\beta_0(j)-\beta\in uk[[u]]$ and
$\kappa_0(j)/\kappa=(j/u)^{e+1}/j'\in1+u^{s+1}k[[u]]$.
The Artin--Schreier primitive \eqref{cen:positive-primitive} with reduction zero and the Kummer roots with reduction one
identify the phases, quadratic characters, and $j^*\mathcal T$ with
$\mathcal T$. Uniqueness makes these identifications defined over $k$.
\end{proof}

For the affine source map $b=v^r$, $r>0$, take
$(u,e)=(v,r)$ at zero and $(v^{-1},-r)$ at infinity, and put
$A(v)=a(u)$. The critical map is $\xi=-A'(v)/(rv^{r-1})$.
In both cases the leading term of the quadratic coefficient
$-u^2b'c'/2$ gives the affine-coordinate factor $\Ktwo{s(s+e)a_{-s}v^s/2}$: the principal unit and $v^{-2s}$
are squares. For rank-one $\mathcal T$ and $s<p$, substitution in
\eqref{pow:fourier} gives Fu's arithmetic formula
\cite[Theorem~0.1]{Fu10}.

For the next corollary let $k$ be algebraically closed, let
$\mathcal K$ be a continuous tame coefficient, and define
$\iota:\mathbb G_{m,k}\to\mathbb G_{m,k}$ by $v\mapsto v^{-1}$.
Write $\rho=\chi_2$ for the quadratic character.

\begin{corollary}[Geometric power-map formulas]\label{pow:geometric}
Retain the assumptions on the phase and exponents above. In each row
of the table below put $\xi=T^N$ and choose the indicated branch
$v(T)$ of
\begin{equation}\label{pow:critical-system}
 A'(v)+rv^{r-1}T^N=0,\qquad \beta(T)=A(v)+v^rT^N.
\end{equation}
Here $\lambda^{r+s}=(s/r)a_{-s}$ in the first row and
$\lambda^{s-r}=-r/(sa_{-s})$ in the other rows. The first two rows
are taken at $T=\infty$ and the last at $T=0$. Then
\begin{equation}\label{pow:fu-cases}
 \mathfrak F_\tau[r]_*(\Lpsi{A(v)}\otimes\mathcal K)
 \simeq[N]_*(\Lpsi{\beta(T)}\otimes\mathcal K_{\rm out}
                                         \otimes\mathcal K_{\rho^s}(T)),
\end{equation}
\[
\begin{array}{c|c|c|c|c}
 \tau&A(v)&N&v(T)\text{ leading term}&\mathcal K_{\rm out}\\ \hline
 (0,\infty)&a(v)&r+s&\lambda T^{-1}&\iota^*\mathcal K\\
 (\infty,\infty),\ s>r&a(v^{-1})&s-r&\lambda T&\mathcal K\\
 (\infty,0),\ s<r&a(v^{-1})&r-s&\lambda T^{-1}&\iota^*\mathcal K.
\end{array}
\]
\end{corollary}
\begin{proof}
The leading equations in the statement have simple roots, so
Hensel's lemma gives the branches. Apply Corollary~\ref{pow:formula}
to each branch. Substituting the leading term of $a$ in the
quadratic coefficient $-u^2b'c'/2$ gives $\mathcal K_{\rho^s}$;
constant lines are trivial over $k$.
For source tame monodromy $J$, the substitutions give
$J^{-1},J,J^{-1}$ in the three rows, with unchanged Jordan blocks.
Conjugate branches have isomorphic direct images. These are the
formulas of Fu~\cite[Theorems~0.2--0.4]{Fu10}.
\end{proof}

For the slope calculation, let $p$ be any prime, let $k$ be an
algebraically closed field of characteristic $p$, and let $r,s>0$ be
integers with $p\nmid rs$. Let $a(u)\in k((u))$ have leading term
$a_{-s}u^{-s}$, with $a_{-s}\ne0$, and let $\mathcal K$ be a
continuous tame coefficient over $k((v^{-1}))$.
The tame direct image
$V=[r]_*(\Lpsi{a(v^{-1})}\otimes\mathcal K)$ has slope $s/r$.
The slope projections of Section~\ref{sec:fourier-conventions} give
$\mathfrak F_{(\infty,\infty)}V=0$ for $s\le r$ and
$\mathfrak F_{(\infty,0)}V=0$ for $s\ge r$.
When $s=r$, finite nonzero targets are treated after linear twisting.

For the following two corollaries assume $p>2$, let $k=\overline{\F}_p$,
$f\in k[v]$ have degree $d>0$ and leading coefficient $f_d$,
and put $\mathcal K_{\chi,n}=\mathcal K_\chi\otimes U_n$,
where $n\ge1$, $\chi$ is a finite-order tame character valued in
$L^\times$, and a tame generator acts on $U_n=L^n$ by one unipotent
Jordan block.
\begin{corollary}[{\cite[Corollary~7]{RL18}}]\label{pow:rojas-zero}
Let $a>0$ be an integer with $p\nmid ad(a+d)$. Choose
$z\in k[[T^{-1}]]^\times$ with
$z^{a+1}T^{-(d-1)}f'(Tz)=a$, and put $g=f(Tz)+T^dz^{-a}$. Then
\[
 \mathfrak F_{(0,\infty)}[a]_*(\Lpsi{f(1/v)}\otimes\mathcal K_{\chi,n})
 \simeq[a+d]_*(\Lpsi{g}\otimes\mathcal K_{\chi^{-1},n}
                                      \otimes\mathcal K_{\rho^d}).
\]
\end{corollary}
\begin{proof}
Substitute $\xi=T^{a+d}$, $v=(Tz)^{-1}$ in
\eqref{pow:critical-system}. The leading equation
$df_dz^{a+d}=a$ has simple roots; the first row of~\eqref{pow:fu-cases} applies.
\end{proof}
\begin{corollary}[{\cite[Corollary~8]{RL18}}]\label{pow:rojas-infinity}
Let $a$ be an integer with $0<a<d$ and $p\nmid ad(d-a)$. Choose
$z\in k[[T^{-1}]]^\times$ with
$z^{a-1}T^{-(d-1)}f'(T/z)=-a$, and put $g=f(T/z)+T^dz^{-a}$. Then
\[
 \mathfrak F_{(\infty,\infty)}[a]_*(\Lpsi{f(v)}\otimes\mathcal K_{\chi,n})
 \simeq[d-a]_*(\Lpsi{g}\otimes\mathcal K_{\chi,n}
                                    \otimes\mathcal K_{\rho^d}).
\]
\end{corollary}
\begin{proof}
Use $\xi=T^{d-a}$, $v=T/z$ in~\eqref{pow:critical-system}.
The leading equation $z^{d-a}=-df_d/a$ has simple roots;
the second row of~\eqref{pow:fu-cases} gives the formula.
\end{proof}

\section{Geometric tame twists and Katz--Radon transforms}\label{sec:radon}

Let $k=\overline{\F}_p$, with $p$ arbitrary, and put $I=G_F=I_F$,
$P=P_F$. Identify source and target tame characters by compatible
roots of the local uniformizers $x,t$.
\begin{lemma}[Finite-image and tame factors]\label{rad:finite-tame}
After a finite coefficient extension, every continuous representation
$V$ of $I$ admits a decomposition $V\simeq\bigoplus_jS_j\otimes T_j$,
with $S_j$ irreducible of finite image and $T_j$ continuous and tame.
If $V$ has a single positive slope $a$, every $S_j$ has slope $a$.
\end{lemma}
\begin{proof}
Write $\rho:I\to\GL_L(V)$ for the action and put $N=\ker(\rho|_P)$; $P/N$ is finite by
Lemma~\ref{tame:finite}. In $I/N$, the prime-to-$p$ factor of the
closure of a tame-generator lift gives a complement; choose its
generator $\gamma$. Some positive integer $m$ prime to $p$ makes
$Z=\rho(\gamma)^m$ central. On each generalized $z$-eigenspace choose
an eigenvalue $u$ of $\rho(\gamma)$ with $u^m=z$, and define the endomorphism of this eigenspace
\[
 J=u\sum_{i\ge0}\binom{1/m}{i}(z^{-1}Z-1)^i.
\]
The sum is finite because $z^{-1}Z-1$ is nilpotent, and the binomial
identity gives $J^m=Z$. Being polynomial in the central operator
$Z$ on each of its generalized eigenspaces, $J$ commutes with
$\rho(I)$. The scalar $u$ is the value at $\gamma$ of a character
occurring in the original tame action, so it defines a continuous
tame character. The unipotent factor has continuous $\Z_\ell$-powers.
Thus $J$ defines a commuting continuous tame action.
After division by this action, the tame generator has order dividing
$m$ and the wild image is finite, so the resulting image is finite.
Its irreducible decomposition gives the $S_j$, and the commuting
action gives $T_j$ on their multiplicity spaces. Tame factors do not
change positive slopes.
\end{proof}

Write $a=c/d>0$ in lowest terms in the domain of $\mathfrak F_\tau$,
and put $N_\tau=dq_\tau(a)=c+d,c-d,d-c$ in the three cases
$(0,\infty),(\infty,\infty),(\infty,0)$, respectively.
Here $q_\tau$ is as in Corollary~\ref{ram:face-slope}.
\begin{proposition}[Tame twists and local Fourier transforms]\label{rad:transport}
If $V$ has slope $a$ and finite-order continuous tame characters
$\eta,\theta:I/P\to L^\times$ satisfy $\eta^d=\theta^{N_\tau}$, then
\begin{equation}\label{rad:twist}
 \mathfrak F_\tau(V\otimes\mathcal K_\eta(x))
 \simeq\mathfrak F_\tau(V)\otimes\mathcal K_\theta(t)
\end{equation}
as geometric inertia representations.
\end{proposition}
\begin{proof}
By Lemma~\ref{rad:finite-tame}, take $V=S\otimes T$ with $S$
irreducible of finite image and $T$ tame. Choose Galois $E/F$
trivializing $S,\eta$, and put $H=\Gal(E/F)$, $e_0=|H|$,
$R_E=\Ind_{G_E}^{G_F}L$. Choose a uniformizer $v$ of $E$,
and write $\eta_H:H\to L^\times$ for the character induced by $\eta$.
Corollaries~\ref{ram:face-slope} and~\ref{ram:slope-projector}
identify the slope-$a$ component sum
$M_a=\mathfrak F_\tau(R_E(a)\otimes T)$, where $R_E(a)$ is the
slope-$a$ summand, with its commuting
target-inertia and source $H$-actions. Its leading centres are
$uy_0$, $y_0\in k^\times$, with
\begin{equation}\label{rad:gcd}
 u^{C_*}=t,\qquad C_*=e_0N_\tau/d,\qquad
 d\mid e_0,\qquad \gcd(e_0,C_*)=e_0/d.
\end{equation}
The divisibility follows from the integer lower jump; the radii have
valuation greater than $\val_t(u)$.
If $(g,h)\in I_{\check F}\times H$ stabilizes a disk under
$D\mapsto h^{-1}gD$, its leading terms give
$\zeta=g(u)/u=\overline{h(v)/v}$, of order dividing $e_0/d$.

After extending $L$, represent $\eta,\theta$ by prime-to-$p$
rational representatives $\alpha_\eta,\alpha_\theta\in\Q$ of their
character exponents, using compatible roots of unity. The character relation gives
$e_0\alpha_\eta-C_*\alpha_\theta\in(e_0/d)\Z$; both exponents
are integers since $E$ trivializes $\eta$.
The Kummer description in Section~\ref{sec:fourier-conventions} gives
$\eta_H(h)=\zeta^{e_0\alpha_\eta}$ and
$\theta(g)=\zeta^{C_*\alpha_\theta}$, hence equality on the stabilizer.
Define $\delta:I_{\check F}\times H\to L^\times$ by
$\delta(g,h)=\eta_H(h)\theta(g)^{-1}$; it is trivial on each stabilizer.
In each joint orbit choose $D_0$. On the summand at $\gamma D_0$,
$\gamma\in I_{\check F}\times H$, multiplication by
$\delta(\gamma)^{-1}$ is well-defined and intertwines
$M_a\otimes\eta_H$ with $\mathcal K_\theta(t)\otimes M_a$.
It commutes with the coefficient maps on $T$.
Theorem~\ref{thm:main} and the slope projector give
$\mathfrak F_\tau(S\otimes T)=(M_a\otimes S_{\rm const})^H$,
where $S_{\rm const}$ is the $H$-representation defined by $S$.
Taking invariants proves~\eqref{rad:twist}, and direct sums give $V$.
Finally the intertwiner space is defined by linear equations over
$L$; its determinant polynomial is nonzero after extension, hence
at an $L$-point since $L$ is infinite. The isomorphism descends to $L$.
\end{proof}

The Fourier functors are equivalences; their quasi-inverses
$\mathfrak F_\tau^{-1}$ are the opposite-direction transforms
followed by sign pullback and twist $(1)$
\cite[Theorem~2.4.3(i)--(iii)(c) and (2.5.6)]{Lau87}.
For a finite-order tame character $\chi$, define
\[
 \rho^\tau_\chi(V)=\mathfrak F_\tau^{-1}
   (\mathcal K_{\chi^{-1}}(\xi)\otimes\mathfrak F_\tau(V)).
\]
\begin{corollary}[Katz--Radon transforms]\label{rad:formula}
Let $V$ have one positive slope $c/d$ in lowest terms, in the
indicated domain. If the finite-order tame character $\eta$ satisfies
the condition in the table, then
$\rho^\tau_\chi(V)\simeq V\otimes\mathcal K_\eta(b)$.
\[
\begin{array}{c|c|c}
 \tau&\text{source slope }c/d&\text{condition on }\eta\\ \hline
 (0,\infty)&c/d>0&\eta^d=\chi^{c+d}\\
 (\infty,\infty)&c/d>1&\eta^d=\chi^{-(c-d)}\\
 (\infty,0)&0<c/d<1&\eta^d=\chi^{d-c}.
\end{array}
\]
For tame $V$ in the first or third case,
$\rho^\tau_\chi(V)\simeq V\otimes\mathcal K_\chi(b)$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{rad:transport} and the inverse Fourier
equivalence. An affine-coordinate character is inverted when written
in a local uniformizer at infinity, giving the displayed signs.
For tame $V$, use Proposition~\ref{tame:boundary}.
These are Rojas-Le\'on's identities
\cite[Theorems~2.2, 4.1 and~4.5]{RL12}.
\end{proof}

\section{Additive-polynomial residue curves}\label{sec:additive}

\subsection{Curves and Heisenberg actions}\label{sec:heisenberg}

Let $k$ be a perfect field containing $\F_r$, where $r$ is a power
of $p$. An $r$-linearized polynomial is a sum $\sum_jd_jX^{r^j}$;
it defines an $\F_r$-linear map. For such an $R\in k[X]$, consider
 the affine curve over $k$
\[
 C_R:\quad Y^r-Y=XR(X),\qquad
 R(X)=\sum_{i=0}^e a_iX^{r^i},\quad a_e\ne0,\quad e\ge1,
\]
and put $Q=r^e$. In Sections~\ref{sec:additive}--\ref{sec:isogenies},
fix a nontrivial additive character $\psi:\F_r\to L^\times$ and use
$\Lpsi{f}$ for the construction of Section~\ref{sec:coefficients}
with $z^r-z=f$ and translation group $\F_r$.
If $\psi(t)=\psi_0(\Tr_{\F_r/\F_p}(at))$, with
$\psi_0:\F_p\to L^\times$ a nontrivial additive character and
$a\in\F_r^\times$, then
$\Lpsi{f}\simeq\mathcal L_{\psi_0}(af)$.
For odd $p$, put $\Gpsi=H_c^1(\A^1_{\bar k},\Lpsi{Y^2})$.
For $a\in\F_r$, define $\tau_a:C_R\to C_R$ by
$\tau_a(X,Y)=(X,Y+a)$. Define
$H_c^1(C_{R,\bar k},L)[\psi]$ to be the subspace of
$H_c^1(C_{R,\bar k},L)$ on which every induced pullback $\tau_a^*$
acts as multiplication by $\psi(a)$.
The Heisenberg description of this cohomology and its arithmetic use
are due to Takeuchi--Tsushima~\cite[Sections~2--3]{TT24}; the local
Weil construction is due to Tsushima~\cite[Sections~2--3]{Tsu24}.

Put
\begin{equation}\label{eq:additive-polynomials}
\begin{split}
 E_R(T)&=R(T)^Q+\sum_{i=0}^e(a_iT)^{r^{e-i}},\\
 f_R(X,T)&=-\sum_{i=0}^{e-1}
 \left(\sum_{j=0}^{e-i-1}(a_iX^{r^i}T)^{r^j}
                         +(XR(T))^{r^i}\right).
\end{split}
\end{equation}
Put $V_R=\{w\in\bar k:E_R(w)=0\}$ and
$H_R=\{(w,b)\in V_R\times\bar k:b^r-b=wR(w)\}$.

\begin{lemma}[The Heisenberg action]\label{res:heisenberg}
The polynomial $E_R$ is separable of degree $Q^2$, and $V_R$ is an
$\F_r$-vector space of dimension $2e$. The polynomial $f_R$ is
$\F_r$-linear in each variable, has degree at most $Q/r$ in $X$, and satisfies
\begin{equation}\label{eq:additive-identity}
 f_R(X,T)^r-f_R(X,T)=-X^QE_R(T)+XR(T)+TR(X).
\end{equation}
The formulas
\begin{equation}\label{eq:heisenberg-action}
\begin{split}
 (w,b)(w',b')&=(w+w',b+b'+f_R(w,w')),\\
 d_{(w,b)}(X,Y)&=(X+w,Y+b+f_R(X,w))
\end{split}
\end{equation}
define a group law on $H_R$ and automorphisms of $C_{R,\bar k}$ with
$d_{gg'}=d_{g'}\circ d_g$. Its centre is $Z=\{0\}\times\F_r$,
and its commutator pairing
\[
 \omega_R(w,w')=f_R(w,w')-f_R(w',w)
\]
is an alternating nondegenerate $\F_r$-bilinear form on $V_R$.
Pullback gives a representation
$\rho_R:H_R\to\GL_L(H_c^1(C_{R,\bar k},L)[\psi])$ by
$\rho_R(g)=d_g^*$.
\end{lemma}
\begin{proof}
Telescoping the sums in \eqref{eq:additive-polynomials} gives
\eqref{eq:additive-identity}. The same formulas give bilinearity,
the degree bound for $f_R$, and $E_R'=a_e\ne0$.
Thus $V_R$ has the asserted dimension. The identity verifies that
the maps $d_g$ preserve the curve, and bilinearity gives their
composition law and associativity of the group law. They commute
with central translations, so pullback preserves the $\psi$-summand.

The pairing takes values in $\F_r$ by \eqref{eq:additive-identity}.
For $w\ne0$, the polynomial $f_R(w,T)-f_R(T,w)$ has degree
$r^{2e-1}<Q^2$ and nonzero leading coefficient
$-(wa_e)^{r^{e-1}}$. It cannot vanish on all of $V_R$.
This proves nondegeneracy and identifies the centre.
\end{proof}

\subsection{Abelian quotients and character lines}\label{sec:character-lines}

Choose a maximal isotropic $\F_r$-subspace $W\subset V_R$:
$\omega_R|_{W\times W}=0$ and $\dim_{\F_r}W=e$.
Its inverse image $A$ under $H_R\to V_R$, $(w,b)\mapsto w$, is abelian.
Extend $L$ to contain all $|A|$-th roots of unity.
Choose $F_W\in\bar k[X]$ to be a nonzero scalar multiple of $\prod_{w\in W}(X-w)$,
with scalar in $k^\times$ when $W$ is Galois-stable.
It is separable and $\F_r$-linearized of degree $Q$: adjoining a line
to a subspace with monic polynomial $P$ replaces $P$ by
$P^r-P(v)^{r-1}P$, where $v$ generates the new line. Define
\[
 q_A:C_{R,\bar k}\longrightarrow\A^1_{s,\bar k},\qquad s=F_W(X).
\]
This is a finite \'etale $A$-torsor. If $W$ is Galois-stable, $A$ is the
geometric-point group of a finite \'etale group scheme over $k$, and
$q_A$ descends to a torsor over $k$ under that group scheme; individual
elements of $A$ need not be $k$-rational.

For a character $\chi:A\to L^\times$ with
$\chi(0,b)=\psi(b)$, let
\[
 \mathcal Q_\chi=
 \operatorname{Im}\left(\frac1{|A|}\sum_{a\in A}\chi(a)^{-1}d_a^*\right)
       \subset(q_A)_*L_{C_{R,\bar k}},
\]
where $d_a^*$ is the induced endomorphism of $(q_A)_*L$ over
$\A^1_{s,\bar k}$.

\begin{lemma}[Character lines]\label{res:lines}
The space $H_c^1(C_{R,\bar k},L)[\psi]$ has dimension $Q$.
Each $\mathcal Q_\chi$ is a rank-one lisse sheaf on $\A^1_{s,\bar k}$,
and
\[
 \dim H_c^1(\A^1_{\bar k},\mathcal Q_\chi)=1,\qquad
 H_c^i(\A^1_{\bar k},\mathcal Q_\chi)=0\ (i\ne1),\qquad
 \Sw_\infty(\mathcal Q_\chi)=2.
\]
\end{lemma}
\begin{proof}
Write $T_a=d_a^*$ and $e_\chi=|A|^{-1}\sum_a\chi(a)^{-1}T_a$.
Character orthogonality gives $e_\chi^2=e_\chi$. Since $q_A$ is an
$A$-torsor, its image is a rank-one lisse sheaf.
The central character sheaf of $C_R\to\A^1_X$ has reduced degree $Q+1$, so has Swan conductor $Q+1$. The Euler characteristic formula gives compact-support cohomology of dimension $Q$ in degree one and zero in other degrees. The pairing $\psi\circ\omega_R$ identifies $H_R/A$ with the group of additive characters of $W$: a nonzero $\F_r$-linear functional onto $\F_r$ is detected by $\psi$. Conjugation therefore acts transitively on the $Q$ characters of $A$ extending $\psi$, so all their multiplicities in this cohomology are equal. Their sum is $Q$, and each multiplicity is one. The torsor is geometrically connected, since every nontrivial central character has positive Swan conductor. Hence every such $\mathcal Q_\chi$ is geometrically nontrivial. Its other compact-support groups vanish, and the Euler characteristic on $\A^1$ gives Swan conductor two.
\end{proof}

\begin{lemma}[Linearized interpolation]\label{res:interpolation}
Let $U\subset\bar k$ be an $n$-dimensional $\F_{q_*}$-subspace,
where $n\ge1$ and $q_*$ is a power of $p$. Every $\F_{q_*}$-linear
map $U\to\bar k$ has a unique $q_*$-linearized polynomial
representative of degree at most $q_*^{n-1}$. For a basis
$u_1,\ldots,u_n$, let $q_i$ represent its coordinate maps. Then
\begin{equation}\label{eq:linearized-interpolation}
 q_i(u_j)=\delta_{ij},\qquad P(X)=\sum_iP(u_i)q_i(X)
\end{equation}
for every such representative $P$. If $U$ is $G_k$-stable and the
map is $G_k$-equivariant, its representative belongs to $k[X]$.
\end{lemma}
\begin{proof}
Evaluation on the basis is a linear map between $n$-dimensional
$\bar k$-spaces. It is injective: a polynomial of degree less than
$|U|$ that vanishes on $U$ is zero. Thus it is bijective, proving
existence, uniqueness, and the interpolation formula. Galois
invariance of the unique representative proves the last assertion.
\end{proof}

For $P(X)=\sum_jd_jX^{r^j}\in k[X]$,
define the adjoint $P^\dagger:\bar k\to\bar k$ by
$P^\dagger(u)=\sum_j(d_ju)^{r^{-j}}$, where $a^{r^{-j}}$ denotes the
unique $r^j$th root of $a\in\bar k$.

\subsection{The quotient in odd characteristic}\label{sec:odd-quotient}

Assume $p\ne2$ and $W$ is $G_k$-stable. Use the monic polynomial
$F_W(X)=\sum_{j=0}^e b_jX^{r^j}$, so $b_e=1$ and $b_0\ne0$.
\begin{lemma}[The odd-characteristic translation polynomial]\label{res:odd-translation}
Choose a basis $w_1,\ldots,w_e$ over a splitting field and its
coordinate polynomials $q_i$ from Lemma~\ref{res:interpolation}.
The polynomial
\[
 D(X)=\tfrac12\sum_iq_i(X)f_R(X,w_i)
\]
is independent of the basis, lies in $k[X]$, and satisfies, for every $w\in W$,
\begin{equation}\label{eq:odd-translation}
 D(X+w)-D(X)=f_R(X,w)+D(w),\qquad
 D(w)^r-D(w)=wR(w).
\end{equation}
\end{lemma}
\begin{proof}
Put $B_W(X,Y)=\sum_iq_i(Y)f_R(X,w_i)$.
For $w,w'\in W$, bilinearity gives $B_W(w,w')=f_R(w,w')$.
These values are independent of the basis and symmetric by isotropy.
The degree in either variable is less than $Q$, so interpolation
gives basis independence and symmetry of $B_W$. Thus $B_W$ and
$D(X)=B_W(X,X)/2$ descend to $k$. Expanding this last expression
gives the first identity in \eqref{eq:odd-translation}; evaluating
\eqref{eq:additive-identity} at $(w,w)$ gives the second.
\end{proof}

\begin{proposition}[Quadratic quotient]\label{res:odd-quotient}
Set $c=a_e/(2b_0)$. In $k[X]$ one has
\begin{equation}\label{eq:odd-quotient}
 XR(X)=cF_W(X)^2+D(X)^r-D(X).
\end{equation}
The map $(X,Y)\mapsto(s,Z)=(F_W(X),Y-D(X))$ is the quotient of
$C_R$ by $J_W=\{(w,D(w)):w\in W\}$ onto the curve $Z^r-Z=cs^2$.
It preserves the central $\F_r$-action and the point $(0,0)$. For a nonmonic polynomial $F_W=\sum b_jX^{r^j}$ with the same kernel, the coefficient is $c=a_e/(2b_0b_e)$.
\end{proposition}
\begin{proof}
The polynomial $XR-D^r+D$ is $W$-invariant by~\eqref{eq:additive-identity} and~\eqref{eq:odd-translation}. The invariant polynomial ring is $k[F_W]$: over $\bar k$, the extension $\bar k(X)/\bar k(F_W)$ has degree $Q$ with translation group $W$, and an invariant polynomial has no finite poles as a rational function of $F_W$. Its degree is at most $2Q$, its constant term is zero, and its linear coefficient is zero. Since $F_W'(0)\ne0$, it is $cF_W^2$. Differentiating, the coefficient of $X^Q$ in
$R+XR'+D'=2cF_W'F_W$ is $a_e=2cb_0$; here $\deg D'\le Q/r$. This proves the identity and the value of $c$. The subgroup and quotient follow from~\eqref{eq:odd-translation} and their finite \'etale degrees. Replacing $F_W$ by $\lambda F_W$ changes $c$ by $\lambda^{-2}$, proving the last assertion.
\end{proof}

\subsection{Character labels and Gauss lines}\label{sec:odd-character-lines}

The isomorphism $A\to W\times\F_r$, $(w,b)\mapsto(w,b-D(w))$,
expresses every character $\chi:A\to L^\times$ extending $\psi$ as
$\chi(w,b)=\mu(w)\psi(b-D(w))$, for a unique additive character
$\mu:W\to L^\times$. There is a unique $\F_r$-linear map $\lambda_\mu:W\to\F_r$ with
$\mu=\psi\circ\lambda_\mu$: nonzero linear functionals are onto,
and both character and functional sets have $Q$ elements.
Let $h_\mu$ represent $\lambda_\mu$ by~\eqref{eq:linearized-interpolation}.
Its $r$-Frobenius difference vanishes on $W$ and has degree at most $Q$,
so define $\beta_\mu\in\bar k$ by
\begin{equation}\label{eq:odd-label}
 h_\mu^r-h_\mu=\beta_\mu F_W.
\end{equation}
\begin{corollary}[Gauss lines]\label{res:odd-lines}
The geometric sheaf $\mathcal Q_\chi$ descends to $k(\beta_\mu)$ with
its fibre at $s=0$ normalized by the point $(X,Y)=(0,0)$. Over this field,
\begin{align}
 \mathcal Q_\chi&\simeq\Lpsi{cs^2+\beta_\mu s},\label{eq:odd-sheaf}\\
 H_c^1(\A^1_{\bar k},\mathcal Q_\chi)
 &\simeq J_c(\beta_\mu):=
 \Lpsi{-\beta_\mu^2/(4c)}\otimes\Ktwo{c}\otimes\Gpsi.\label{eq:odd-line}
\end{align}
Consequently
\begin{equation}\label{eq:odd-orbits}
 H_c^1(C_{R,\bar k},L)[\psi]\simeq
 \bigoplus_{[\beta]\in\ker F_W^\dagger/G_k}
 \Ind_{G_{k(\beta)}}^{G_k}J_c(\beta).
\end{equation}
\end{corollary}
\begin{proof}
Reduction gives $F_W^\dagger(\beta_\mu)=0$.
The map $\mu\mapsto\beta_\mu$ is $G_k$-equivariant and injective,
since $h^r=h$ forces $h$ constant. Both sets have $Q$ elements,
so it is bijective.

The coordinate $Y-D(X)+h_\mu(X)$ changes by
$b-D(w)+\lambda_\mu(w)$ under $(w,b)$, and its $r$-Frobenius difference is $cs^2+\beta_\mu s$. Since $D(0)=h_\mu(0)=0$, this map sends the point $(0,0)$ to zero and gives~\eqref{eq:odd-sheaf} over $k(\beta_\mu)$. Lemma~\ref{gauss:line} gives~\eqref{eq:odd-line}. The $G_k$-equivariance of $\mu\mapsto\beta_\mu$ gives~\eqref{eq:odd-orbits}.
\end{proof}

\subsection{Frobenius and changes of coordinate}\label{sec:odd-frobenius}

For $k=\F_q$, the Frobenius polynomial of a $G_k$-representation
$U$ is $\det(1-T\Frob_k;U)$, where $T$ is an indeterminate.
The $L$-polynomial of $C_R$ is this polynomial on the first cohomology
of its smooth projective completion.

\begin{proposition}[Frobenius factors of the character lines]\label{res:odd-frobenius}
Let $\beta\in\ker F_W^\dagger$ and $k'=k(\beta)$. The scalar of
$\Frob_{k'}$ on $J_c(\beta)$ is
\begin{equation}\label{eq:odd-frobenius}
 \tau_\beta=
 \psi\!\left(\Tr_{k'/\F_r}(-\beta^2/(4c))\right)
 \chi_{2,k'}(c)\,g_{\psi,k'},\qquad
 g_{\psi,k'}=-\sum_{y\in k'}\psi(\Tr_{k'/\F_r}(y^2)).
\end{equation}
A $G_k$-orbit of size $d$ contributes $1-\tau_\beta T^d$ to the
Frobenius polynomial. The line \eqref{eq:odd-line} is unchanged by
an affine change of quotient coordinate. Scaling the central
coordinate by $\zeta\in\F_r^\times$ multiplies the phase by $\zeta$
and replaces $\psi$ by $z\mapsto\psi(\zeta^{-1}z)$.
\end{proposition}
\begin{proof}
The prime-to-$p$ polar degree $Q+1$ gives one point at infinity on
$C_R$. Compact-support comparison therefore identifies its first
cohomology with that of the smooth projective completion.
Evaluate the three factors in \eqref{eq:odd-line} using
Lemma~\ref{gauss:line}; this gives \eqref{eq:odd-frobenius}.
Induction along an orbit of size $d$ gives the factor
$1-\tau_\beta T^d$.

When $W\subset k$, define $a(s)\in k[s]$ by
$X^q-X=a(F_W(X))$. For $s\in k$, $a(s)\in W$, and telescoping
\eqref{eq:odd-label} gives
\[
 \mu(a(s))=\psi(\Tr_{k/\F_r}(\beta_\mu s)).
\]
Thus the coefficient of $s$ in \eqref{eq:odd-sheaf} is the label
$\beta_\mu$ of the original character $\mu$. These character lines
are the ones evaluated in
\cite[Theorem~1.1 and Appendix~A]{TT24} and
\cite[Theorem~3.2]{ITaT24}.

For $s'=as+v$, with $a\in k^\times$ and $v\in k$, completing the square gives
\[
 cs^2+\beta s=\frac{c}{a^2}
       \left(s'-v+\frac{a\beta}{2c}\right)^2-\frac{\beta^2}{4c}.
\]
Since $\Ktwo{c/a^2}=\Ktwo{c}$, the line \eqref{eq:odd-line} is
unchanged. The assertion about the central coordinate follows by
substituting $Z'=\zeta Z$ in the torsor equation.

\end{proof}

\section{Characteristic-two quotients and Witt Gauss lines}\label{sec:char-two}

Let $r=2^f$ with $f\ge1$, and let $k=\F_q$ contain $\F_r$. Use the curve, group, and polynomials of Section~\ref{sec:additive}, and assume $A\subset k^2$: both coordinates of every $(w,b)\in A$ lie in $k$.

\subsection{The Witt quotient}

For a characteristic-two ring $A_0$, addition in $W_2(A_0)$ is
$(u,v)+(u',v')=(u+u',v+v'+uu')$, and
$\Fr_r:W_2(A_0)\to W_2(A_0)$ sends $(u,v)$ to $(u^r,v^r)$.
For a $k$-scheme $X_0$, a pair
$(f_0,f_1)\in W_2(\Gamma(X_0,\mathcal O_{X_0}))$, and an additive
character $\vartheta:W_2(\F_r)\to L^\times$, define
the rank-one lisse sheaf $\mathcal L_\vartheta(f_0,f_1)$ by the
character-projector construction of Section~\ref{sec:legendre},
using the finite \'etale torsor of degree $r^2$
\[
 \pi:Y=\{(\Fr_r-1)(Z_0,Z_1)=(f_0,f_1)\}\subset\A^2_{X_0}
       \longrightarrow X_0
\]
and its translation group $W_2(\F_r)$ in place of $W_2(\F_2)$.
Thus it is the image of the $\vartheta$-projector on $\pi_*L_Y$.
For a constant pair over $k$ it gives a $G_k$-character. Negation means additive inverse in $W_2$.

\begin{lemma}[A quotient coordinate in characteristic two]\label{res:two-coordinate}
The map $\ell_W:W\to\F_r$ defined by
$\ell_W(w)=f_R(w,w)^{1/2}$ is nonzero and $\F_r$-linear.
Put $U=\ker\ell_W$, choose $w_0\in W$ with $\ell_W(w_0)=1$, and define
\[
 z(X)=\frac{\prod_{u\in U}(X-u)}{\prod_{u\in U}(w_0-u)},\qquad
 F_W(X)=z(X)^r+z(X).
\]
Then $\deg z=Q/r$, $z(w)=\ell_W(w)$ for $w\in W$, and $F_W$ is
separable of degree $Q$ with kernel $W$.
\end{lemma}
\begin{proof}
Isotropy and bilinearity make $\ell_W$ linear. If it were zero,
$A$ would have exponent two. Every character $\chi$ extending
$\psi$ would then have order two, and $\mathcal Q_\chi$ would be
an Artin--Schreier sheaf of odd Swan conductor. This contradicts
Lemma~\ref{res:lines}. Hence $\ell_W$ is onto and $w_0$ exists.
The product defining $z$ is the normalized linearized polynomial
of the subspace $U$; on $W$ it agrees with $\ell_W$. Its degree is
$|U|=Q/r$, and its derivative is nonzero. Thus $z^r+z$ is separable
of degree $Q$, vanishes on $W$, and has precisely that kernel.
\end{proof}

Use $s=F_W(X)$ as quotient coordinate.

Choose an $\F_r$-basis $w_i$ of $W$, lifts $(w_i,b_i)\in A$, and
$q_i$ as in~\eqref{eq:linearized-interpolation}, with $q_*=r$.
Put $\ell_{W,i}=\ell_W(w_i)$ and $M_{ij}=f_R(w_i,w_j)+\ell_{W,i}\ell_{W,j}$.
The matrix $M$ is symmetric with zero diagonal. Define
\begin{equation}\label{eq:two-delta}
 \Delta(X)=\sum_{i<j}M_{ij}q_i(X)q_j(X)+\sum_i b_iq_i(X)^2.
\end{equation}
For $w=\sum_it_iw_i$ write
$d(w)=\sum_i b_it_i^2+\sum_{i<j}M_{ij}t_it_j$.

\begin{proposition}[Witt quotient]\label{res:two-quotient}
The map
\[
 \lambda:A\longrightarrow W_2(\F_r),\qquad
 (w,b)\longmapsto(\ell_W(w),b+d(w))
\]
is a surjective group homomorphism, and
\begin{equation}\label{eq:two-identity}
 XR(X)+\Delta(X)^r+\Delta(X)+z(X)^2+z(X)^{r+1}
                         =\alpha F_W(X)^2
\end{equation}
for a unique $\alpha\in k$. The map
$(X,Y)\mapsto(z(X),Y+\Delta(X))$ identifies $C_R/\ker\lambda$
with the pullback of the length-two Witt Lang torsor $\Fr_r-1$
by $s\mapsto(s,\alpha s^2)$.
\end{proposition}
\begin{proof}
For $w=\sum_jt_jw_j$, interpolation gives
$f_R(X,w)+z(X)\ell_W(w)=\sum_{i,j}M_{ij}q_i(X)t_j$.
Expanding~\eqref{eq:two-delta} yields
\[
 \Delta(w)=d(w),\qquad
 \Delta(X+w)+\Delta(X)=d(w)+f_R(X,w)+z(X)\ell_W(w).
\]
By~\eqref{eq:additive-identity},
$b_i^r+b_i=w_iR(w_i)$ and
$M_{ij}^r+M_{ij}=w_iR(w_j)+w_jR(w_i)$; hence
$d(w)^r+d(w)=wR(w)$ and $b+d(w)\in\F_r$.
The polarization of $d$ is $f_R(w,w')+\ell_W(w)\ell_W(w')$,
so~\eqref{eq:heisenberg-action} becomes Witt addition under $\lambda$.
Surjectivity follows from that of $\ell_W$ and $\lambda(0,b)=(0,b)$.

For $Z_0=z(X)$ and $Z_1=Y+\Delta(X)$, the action is translation by
$\lambda(w,b)$, and
\[
 (\Fr_r-1)(Z_0,Z_1)
  =(Z_0^r+Z_0,\ Z_1^r+Z_1+Z_0^2+Z_0^{r+1}).
\]
The second coordinate is $W$-invariant of degree at most $2Q$,
with zero constant and linear coefficients. Since the invariant ring
is $k[F_W]$ and $F_W'(0)\ne0$, it equals $\alpha F_W^2$.
Comparison of $X^{2Q}$ coefficients determines $\alpha$ uniquely.
The equivariant map of torsors induces an isomorphism on every
geometric fibre after quotienting by $\ker\lambda$, proving the claim.
\end{proof}

Put $\Delta'=\Delta+\alpha^{1/r}z^2$ and
$S(Z)=Z^r+(1+\alpha^{1/r}+\alpha)Z$.
Equation~\eqref{eq:two-identity} gives $\Delta'^r+\Delta'=XR+zS(z)$.
Thus $(X,Y)\mapsto(z(X),Y+\Delta'(X))$ is the quotient
$C_R\to C_S$ of Ito--Takeuchi--Tsushima
\cite[Proposition~4.10 and Lemma~4.11]{ITT26L}.
The change $(u,v)\mapsto(u,v+\alpha^{1/r}u^2)$ gives the quotient
in Proposition~\ref{res:two-quotient}.

\subsection{Witt character lines and Frobenius}

Choose an $\F_r$-linear map $r_0:W\to U$ whose restriction to $U$ is the identity. The map
\[
 A\longrightarrow W_2(\F_r)\times U,\qquad
 (w,b)\longmapsto(\lambda(w,b),r_0(w))
\]
is an isomorphism: its kernel is zero and the group orders agree.
For a character $\chi:A\to L^\times$ extending the fixed nontrivial
central character $\psi$, write $\chi=\vartheta\otimes\eta$ in these
coordinates, with $\vartheta:W_2(\F_r)\to L^\times$ and $\eta:U\to L^\times$.
Fix a faithful additive character $\vartheta_2:W_2(\F_2)\to L^\times$
and set $i=\vartheta_2(1,0)$, so $i^2=-1$. With $u$ the coordinate on
$\A^1_{\F_2}$, put
\[
 \mathcal G_4=H_c^1(\A^1_{\overline{\F}_2},\mathcal L_{\vartheta_2}(u,0)).
\]
For a perfect characteristic-two field $k_0$, write $\mathcal G_4|_{k_0}$
for its pullback from $\Spec\F_2$ to $\Spec k_0$.
For finite fields $k_0\subset k_1$ of characteristic two, the Witt trace
$\Tr_{W_2(k_1)/W_2(k_0)}$ sends $w$ to
$\sum_{j=0}^{[k_1:k_0]-1}\Fr_{|k_0|}^j(w)$, with Witt addition.
The perfect Witt trace pairing gives unique
$a\in\F_r^\times$ and $b\in\F_r$ such that
\begin{equation}\label{eq:two-character}
 \vartheta(w)=\vartheta_2\!\left(
 \Tr_{W_2(\F_r)/W_2(\F_2)}((a,b)w)\right).
\end{equation}
Its central restriction is
$\psi(t)=(-1)^{\Tr_{\F_r/\F_2}(\kappa t)}$ with $\kappa=a^2$.

Write $\eta(r_0(w))=(-1)^{\mu(w)}$, where $\mu:W\to\F_2$ is
additive. Let $h_\mu$ be its representative from
\eqref{eq:linearized-interpolation}, with $q_*=2$, of degree at most $Q/2$. Since $h_\mu^2+h_\mu$ vanishes
on $W$ and has degree at most $Q$, there is a unique $d_\mu\in k$ with
$h_\mu^2+h_\mu=d_\mu F_W$. Put $\beta_\chi=d_\mu/\kappa$.

\begin{lemma}[Evaluation of a Witt Gauss line]\label{res:witt-gauss}
Let $k_0$ be a perfect field of characteristic two, and let $A,B\in k_0$.
Put $c=\sqrt A+B$, using the unique square root in $k_0$. Then
\[
 H_c^1(\A^1_{\bar k_0},\mathcal L_{\vartheta_2}(u,Au^2+Bu))
 \simeq\mathcal L_{\vartheta_2}(-(c,0))\otimes\mathcal G_4|_{k_0}.
\]
This is a one-dimensional $G_{k_0}$-representation; the other
compact-support cohomology groups vanish. For fixed $A$, the
isomorphism commutes with base change in $B$.
Geometric Frobenius on $\mathcal G_4$ is the scalar $-1-i$.
\end{lemma}
\begin{proof}
Subtract $(\Fr_2-1)(0,\sqrt A\,u)$ to replace $(u,Au^2+Bu)$ by
$(u,cu)$. Witt translation gives
$(u,cu)+(c,0)=(u+c,0)$, proving the asserted constant factor.
These substitutions are defined over the parameter ring $k_0[B]$,
which proves the base-change assertion.

The cyclic degree-four cover for $\mathcal L_{\vartheta_2}(u,0)$ has
equations $z_0^2+z_0=u$ and $z_1^2+z_1=uz_0$.
Over the first extension the second phase reduces to $z_0^3+z_0$,
of break three; the upper breaks are one and two.
The Euler characteristic gives dimension one in degree one,
and nontrivial wild inertia gives vanishing in the other degrees.
The trace formula over $\F_2$ gives $-(1+i)$.
\end{proof}

\begin{theorem}[Characteristic-two character line]\label{res:two-line}
One has
\begin{equation}\label{eq:two-sheaf}
 \mathcal Q_\chi\simeq
 \mathcal L_\vartheta(s,\alpha s^2+\beta_\chi s).
\end{equation}
Put $c_\chi=\sqrt{\alpha+b/a^2}+a\beta_\chi$, with the unique
square root in $k$. Then
\begin{equation}\label{eq:two-line}
 H_c^1(\A^1_{\bar k},\mathcal Q_\chi)
 \simeq\mathcal L_{\vartheta_2}(-(c_\chi,0))\otimes\mathcal G_4|_k.
\end{equation}
Put $\vartheta_q=\vartheta_2\circ\Tr_{W_2(k)/W_2(\F_2)}$.
On $H_c^1(\A^1_{\bar k},\mathcal Q_\chi)$, $\Frob_k$ acts by the scalar
\begin{equation}\label{eq:two-frobenius}
 \tau_{R,\chi,q}=\vartheta_q(c_\chi,0)^{-1}
                         (-1-i)^{[k:\F_2]}.
\end{equation}
\end{theorem}
\begin{proof}
Define $\psi_2:\F_2\to L^\times$ by $\psi_2(t)=(-1)^t$.
Proposition~\ref{res:two-quotient}
identifies the $\vartheta$ factor with $\mathcal L_\vartheta(s,\alpha s^2)$;
$h_\mu^2+h_\mu=d_\mu F_W$ identifies the $\eta$ factor with
$\mathcal L_{\psi_2}(d_\mu s)=\mathcal L_\vartheta(0,\beta_\chi s)$.
Both maps are defined over $k$ and send $(0,0)$ to zero, proving
\eqref{eq:two-sheaf} with its arithmetic normalization.

Multiplication by $(a,b)$ in \eqref{eq:two-character}, followed by
$u=as$, gives $(u,Au^2+Bu)$, where $A=\alpha+b/a^2$ and
$B=a\beta_\chi$. The identity
$(\Fr_2-1)(1+\Fr_2+\cdots+\Fr_2^{f-1})=\Fr_r-1$
identifies the $r$- and $2$-Lang presentations.
Lemma~\ref{res:witt-gauss} gives \eqref{eq:two-line} with
$c_\chi=\sqrt A+B$. Its Frobenius scalar, restricted to $k$ and
multiplied by the constant Witt character, gives
\eqref{eq:two-frobenius}.
\end{proof}

The Frobenius evaluation~\eqref{eq:two-frobenius} is the formula of
Ito--Takeuchi--Tsushima~\cite[(5.1), Proposition~5.4 and Theorem~5.5,
also Theorem~1.1]{ITT26L}.

\subsection{Twists and their fourth-root multiplier}

Write $F_W(X)=\sum_i B_iX^{r^i}$. For $h\in k$ define
\[
 \lambda_h=F_W^\dagger(h),\quad
 R_h(X)=R(X)+\lambda_h^2X,\quad
 T_h(X)=\sum_i\sum_{j=1}^i
              (hB_i)^{r^{-j}}X^{r^{i-j}}.
\]
\begin{corollary}[Twist multiplier]\label{res:two-twist}
The map $(w,b)\mapsto(w,b+T_h(w)^2)$ identifies $A$ with a rational
maximal abelian subgroup $A_h$ for $R_h$. Let $\chi_h$ be the
character transported from $\chi$ by this map. Its Frobenius scalar satisfies
\begin{equation}\label{eq:two-twist}
 \tau_{R_h,\chi_h,q}
   =\vartheta_q(h,h^2+c_\chi h)\,\tau_{R,\chi,q}.
\end{equation}
\end{corollary}
\begin{proof}
Telescoping gives
\begin{equation}\label{eq:two-twist-torsor}
 T_h^r+T_h=hF_W+\lambda_hX.
\end{equation}
Changing the coefficient of $X$ in $R$ leaves $E_R,f_R,\omega_R$
unchanged by \eqref{eq:additive-polynomials}. The displayed identity
shows that $(w,b)\mapsto(w,b+T_h(w)^2)$ identifies $A$ with a rational
maximal abelian subgroup $A_h$ of the new curve. This defines $\chi_h$.

Use $s=F_W(X)$ and the lifts $(w_i,b_i+T_h(w_i)^2)\in A_h$.
Let $\Delta_h,\alpha_h$ be the polynomial and scalar in the Witt
quotient for $R_h$ with these lifts. We will prove
\[
 \Delta_h=\Delta+T_h^2,\quad \alpha_h=\alpha+h^2,\quad
 \beta_{\chi_h}=\beta_\chi,\quad c_{\chi_h}=c_\chi+h.
\]
By~\eqref{eq:linearized-interpolation}, $T_h=\sum_iT_h(w_i)q_i$.
Changing the lifts in~\eqref{eq:two-delta} therefore adds $T_h^2$
to $\Delta$; \eqref{eq:two-twist-torsor} then adds $h^2F_W^2$ to
\eqref{eq:two-identity}, giving $\alpha_h=\alpha+h^2$.
The terms $T_h(w)^2$ cancel in the quotient coordinate $b+d(w)$,
so the transported character has the same $\vartheta,\eta,\beta_\chi$.
The definition of $c_\chi$ gives $c_{\chi_h}=c_\chi+h$.
Finally, Witt subtraction gives
$(c_\chi,0)-(c_\chi+h,0)=(h,h^2+c_\chi h)$;
dividing the lines~\eqref{eq:two-line} proves~\eqref{eq:two-twist}.
\end{proof}
Ito--Takeuchi--Tsushima prove~\eqref{eq:two-twist} in~\cite[Theorem~1.2 and Theorem~7.5(2)]{ITT26L}.

\section{Additive isogenies and Fourier duality}\label{sec:isogenies}

Let $k$ be a perfect field containing $\F_r$, with the character
$\psi$ and adjoint of Section~\ref{sec:additive}.
For $h\ge0$ and $S(X)=\sum_{j=0}^h d_jX^{r^j}\in k[X]$ with
$d_0d_h\ne0$, define the additive isogeny
$S:\A^1_X\to\A^1_Y$ by $Y=S(X)$. It is finite \'etale of degree
$N=r^h$. Define
\[
 D_S:\A^1_{Z,k}\longrightarrow\A^1_{\xi,k},\qquad
 D_S^*(\xi)=S^\dagger(Z^N)
       =\sum_{j=0}^h d_j^{r^{-j}}Z^{r^{h-j}}.
\]
Write $D_S(Z)$ for this polynomial. The morphism is finite \'etale
of degree $N$, since its derivative is $d_h^{r^{-h}}\ne0$.
Let $\operatorname{pr}_X,\operatorname{pr}_\xi$ be the projections
from $\A^1_{X,k}\times_k\A^1_{\xi,k}$ onto the named factors.
For an $L$-sheaf $\mathcal Q$ on $\A^1_{X,k}$, define its
degree-one Fourier sheaf by
\[
 \widehat{\mathcal Q}
   =R^1\operatorname{pr}_{\xi!}
       (\operatorname{pr}_X^*\mathcal Q\otimes\Lpsi{X\xi}).
\]
Here $R^1\operatorname{pr}_{\xi!}$ is the first higher direct image
with proper supports, so $\widehat{\mathcal Q}$ is a sheaf on
$\A^1_{\xi,k}$. For a sheaf on $\A^1_{Y,k}$,
use dual coordinate $\eta$. Define
$\nu_N:\A^1_{Z,k}\to\A^1_{\eta,k}$ by $\nu_N^*(\eta)=Z^N$.

\begin{proposition}[Additive Fourier duality]\label{res:duality}
On $\A^1_{Y,k}$ let $\mathcal Q=\Lpsi{aY^2+bY}$ if $p\ne2$, and
$\mathcal Q=\mathcal L_\chi(aY,bY^2+cY)$ if $p=2$, where
$a\in k^\times$, $b,c\in k$, and $\chi$ is a character of $W_2(\F_r)$
nontrivial on $\{0\}\times\F_r$. One may also tensor $\mathcal Q$
with the pullback of a rank-one $G_k$-representation. Then
\begin{equation}\label{eq:isogeny-duality}
 \widehat{S^*\mathcal Q}
 \simeq(D_S)_*\nu_N^*\widehat{\mathcal Q}.
\end{equation}
This is an isomorphism of sheaves over $k$, and all the
compact-support cohomology in the formula is concentrated in degree one.
\end{proposition}
\begin{proof}
Define the polynomial
\[
 B_S(X,Z)=\sum_{j=1}^h\sum_{a=0}^{j-1}
             (d_j^{r^{-j}}Z^{r^{h-j}}X)^{r^a}
\]
in $k[X,Z]$. It satisfies
\begin{equation}\label{eq:isogeny-pairing}
 Z^NS(X)=D_S(Z)X+B_S(X,Z)^r-B_S(X,Z).
\end{equation}
The identity follows by telescoping the inner sums. The definition
of $B_S$ shows that it is additive in $Z$ and vanishes when $X=0$.

Over $\bar k$, $S_*L=\bigoplus_{\beta\in\ker S^\dagger}\Lpsi{\beta Y}$,
with $G_k$ permuting the summands. For $z^N=\beta$, one has $D_S(z)=0$
and~\eqref{eq:isogeny-pairing} gives
$B_S(X,z)^r-B_S(X,z)=\beta S(X)$.
As $k(\beta)$ is perfect and $B_S(0,z)=0$, this identifies the
summand over $k(\beta)$ with its normalization at zero.
Pull back by $\xi=D_S(Z)$. Identity~\eqref{eq:isogeny-pairing}
changes the Fourier pairing to $Z^NS(X)$; finite pushforward under
$S$ and the projection formula give the pullbacks of $\widehat{\mathcal Q}$
under $Z\mapsto Z^N+\beta$.
This is also the pullback of the right side of~\eqref{eq:isogeny-duality}.
For $z\in\ker D_S$, additivity
$B_S(X,Z+z)=B_S(X,Z)+B_S(X,z)$ identifies the translation descent
with the permutation $\beta\mapsto\beta+z^N$, since
$(Z+z)^N=Z^N+z^N$. Finite \'etale descent proves the isomorphism over $k$.
On geometric fibres, Lemmas~\ref{gauss:line} and~\ref{res:witt-gauss}
reduce each linear twist to a constant line tensored with
$\Lpsi{Y^2}$ or $\mathcal L_{\vartheta_2}(Y,0)$.
Their compactly supported cohomology is concentrated in degree one.
\end{proof}

\begin{corollary}[Quadratic Fourier transforms along an additive isogeny]\label{res:quadratic-duality}
Suppose $p\ne2$ and $c\in k^\times$. Then
\begin{equation}\label{eq:odd-duality}
 \widehat{S^*\Lpsi{cY^2}}
 \simeq(D_S)_*
 \left(\Lpsi{-Z^{2N}/(4c)}\otimes\Ktwo{c}\otimes\Gpsi\right).
\end{equation}
Put $\check F=k((t))$, $t=\xi^{-1}$, and $E'=k((Z^{-1}))$,
with embedding $\xi=D_S(Z)$. This is a separable totally ramified
extension of degree $N$, and
\[
 \mathfrak F_{(\infty,\infty)}(S^*\Lpsi{cY^2})
 \simeq\Ind_{G_{E'}}^{G_{\check F}}
       \left(\Lpsi{-Z^{2N}/(4c)}\otimes\Ktwo{c}\otimes\Gpsi\right).
\]
The local Fourier representation has rank $N$ and Swan conductor $N+1$.
For $S=F_W$ and $c$ as in Proposition~\ref{res:odd-quotient}, the
source is $\Lpsi{XR(X)}$ over $k$ whenever $W$ is $G_k$-stable.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{res:duality} to $\mathcal Q=\Lpsi{cY^2}$ and
use Lemma~\ref{gauss:line}. This gives \eqref{eq:odd-duality}.
The source has no finite singularity, so the stationary-phase
decomposition recalled before Proposition~\ref{tame:boundary} identifies its germ
at target infinity with the displayed local Fourier transform.
The morphism $\nu_N$ is radicial and induces an equivalence of
\'etale sites; it contributes no additional induction degree.

The source has Swan conductor $N+1$, and the output has rank $N$.
The inducing phase reduces to a quadratic phase of Swan conductor two,
and the different exponent of $E'/\check F$ is $2N-2$.
Conductor induction \eqref{eq:conductor-induction} gives output Swan
conductor $2+(2N-2)-(N-1)=N+1$.
The last assertion is \eqref{eq:odd-quotient}.
\end{proof}

\subsection{Residue formulas for additive isogenies}

\begin{proposition}[Residue evaluation in odd characteristic]\label{res:odd-isogeny}
Suppose $p\ne2$ and $a\in k^\times$. Define
\[
 R_{S,a}(X)=\frac12\left(\sum_{j=0}^h(ad_j^2)^{r^{-j}}\right)X
       +\sum_{i=1}^h\left(\sum_{j=0}^{h-i}
             (ad_jd_{j+i})^{r^{-j}}\right)X^{r^i}.
\]
There is an isomorphism over $k$
\[
 S^*\Lpsi{aY^2/2}\simeq\Lpsi{XR_{S,a}(X)}.
\]
If $k$ is finite, put $k'=k(\beta)$ for $\beta\in\ker S^\dagger$.
The corresponding Frobenius scalar is
\begin{equation}\label{eq:odd-isogeny-eigen}
 \tau_{\psi,\beta}=
 \psi\!\left(\Tr_{k'/\F_r}(-\beta^2/(2a))\right)
 \chi_{2,k'}(2a)\,g_{\psi,\F_r}^{[k':\F_r]}.
\end{equation}
Each residue orbit of size $d$ contributes
$1-\tau_{\psi,\beta}T^d$. In particular, if $\ker S^\dagger\subset k$,
the $L$-polynomial of $C_{R_{S,a}}$ is
\[
 \prod_{\psi\ne1}\prod_{\beta\in\ker S^\dagger}
             (1-\tau_{\psi,\beta}T),
\]
where $\psi$ ranges over the nontrivial additive characters of $\F_r$.
\end{proposition}
\begin{proof}
Write $R_{S,a}=\sum_iR_iX^{r^i}$, so
\[
 R_0=\tfrac12\sum_{j=0}^h(ad_j^2)^{r^{-j}},\qquad
 R_i=\sum_{j=0}^{h-i}(ad_jd_{j+i})^{r^{-j}}\quad(i>0).
\]
The monomial identity of Lemma~\ref{cen:reduction}, with $q=r$,
reduces the common $r$-powers in $aS(X)^2/2$ and gives $H\in k[X]$ with
\[
 \tfrac a2 S(X)^2=XR_{S,a}(X)+H(X)^r-H(X),\qquad H(0)=0.
\]
This proves the sheaf isomorphism.

Evaluate \eqref{eq:odd-duality} at $\xi=0$ and apply
\eqref{eq:odd-frobenius} with $c=a/2$. Since
$\chi_{2,k'}(a/2)=\chi_{2,k'}(2a)$ and
$g_{\psi,k'}=g_{\psi,\F_r}^{[k':\F_r]}$ by base change of $\Gpsi$,
this gives \eqref{eq:odd-isogeny-eigen}.
The orbit calculation in Proposition~\ref{res:odd-frobenius} gives
the nonsplit formula and its split specialization. The latter is
\cite[Theorem~1.1, also Theorem~3.3]{ITT26O}.
\end{proof}

For $p=2$, let $k\supset\F_r$ be any perfect field.
Use $\vartheta_2,i,\mathcal G_4$ from Theorem~\ref{res:two-line}, and put
$\psi_2(t)=\vartheta_2(0,t)$ and $\psi_r=\psi_2\circ\Tr_{\F_r/\F_2}$.
In the following proposition the Fourier kernel is
$\mathcal L_{\psi_2}(X\xi)$.

\begin{proposition}[Residue evaluation in characteristic two]\label{res:two-isogeny}
For $\lambda\in k$ one has
\begin{equation}\label{eq:two-isogeny-duality}
 \widehat{S^*(\mathcal L_{\vartheta_2}(Y,0)
                        \otimes\mathcal L_{\psi_2}(\lambda Y))}
 \simeq(D_S)_*
 \left(\mathcal L_{\vartheta_2}(-(Z^N+\lambda,0))\otimes\mathcal G_4\right).
\end{equation}
Suppose in addition that $S^\dagger(1)=0$, and define
\[
 \begin{split}
 R_{S,\lambda}(X)
 &=\sum_{i=1}^h\left(\sum_{j=0}^{h-i}(d_jd_{j+i})^{r^{-j}}\right)X^{r^i}\\
 &\quad+\left(\sum_{0\le i<j\le h}d_i^{r^{-i}}d_j^{r^{-j}}
                  +S^\dagger(\lambda)^2\right)X.
 \end{split}
\]
Then
\[
 S^*\mathcal L_{\vartheta_2}(Y,\lambda Y)
       \simeq\mathcal L_{\psi_r}(XR_{S,\lambda}(X)).
\]
For finite $k$, put $k'=k(\beta)$ for $\beta\in\ker S^\dagger$ and
$\vartheta_{k'}=\vartheta_2\circ\Tr_{W_2(k')/W_2(\F_2)}$. The corresponding
Frobenius scalar is
\begin{equation}\label{eq:two-isogeny-eigen}
 \tau_\beta=\vartheta_{k'}(\lambda+\beta,0)^{-1}(-1-i)^{[k':\F_2]}.
\end{equation}
Each orbit of size $d$ contributes $1-\tau_\beta T^d$ to the
Frobenius polynomial of a central character summand. If
$\ker S^\dagger\subset k$, the $\psi_r$-summand has polynomial
$\prod_\beta(1-\tau_\beta T)$, and the $L$-polynomial of
$C_{R_{S,\lambda}}$ is
\[
 \prod_\beta(1-\tau_\beta T)^{r-1}.
\]
\end{proposition}
\begin{proof}
Proposition~\ref{res:duality} and Lemma~\ref{res:witt-gauss}, with
$A=0$ and $B=Z^N+\lambda$, give \eqref{eq:two-isogeny-duality}.
To identify the source polynomial, put
\[
 A_i=\sum_{j=0}^{h-i}(d_jd_{j+i})^{r^{-j}}\quad(i\ge1),\qquad
 \gamma_S=\sum_{0\le i<j\le h}d_i^{r^{-i}}d_j^{r^{-j}}.
\]
Then $R_{S,\lambda}=\sum_{i=1}^h A_iX^{r^i}
 +(\gamma_S+S^\dagger(\lambda)^2)X$, the polynomial of
\cite{ITT26A}. For $u\in k[X]$, its Teichm\"uller vector is $(u,0)$.
Write $\sim$ for equality modulo $(\Fr_r-1)W_2(k[X])$.
Witt addition gives
\[
 (S(X),0)\sim
 \left(0,\gamma_SX^2+\sum_{i=1}^h A_iX^{1+r^i}\right).
\]
Indeed, $\sum_j(u_j,0)=(\sum_ju_j,\sum_{i<j}u_iu_j)$.
Reducing the $r^j$-powers in the first coordinate gives
$S^\dagger(1)X=0$; reducing common powers in the cross terms gives
the second coordinate. All primitives have zero constant.
The extra term $\lambda S(X)$ reduces to $S^\dagger(\lambda)X$,
whose square defines the same trace Artin--Schreier sheaf.
This proves the claimed source isomorphism.

For finite $k$, evaluate the constant Witt factor in
\eqref{eq:two-isogeny-duality} and the Frobenius scalar of
$\mathcal G_4$ in Lemma~\ref{res:witt-gauss}.
This gives \eqref{eq:two-isogeny-eigen}. Orbit induction gives
$1-\tau_\beta T^d$ in the nonsplit case.
Scaling $X$ by square roots in $\F_r^\times$ identifies the
nontrivial central character summands over $k$; in the split case
this gives the exponent $r-1$ and the polynomial of
\cite[Theorem~1.1, also Theorem~4.12]{ITT26A}.
\end{proof}

\subsection{Frobenius on a stationary component}

The formulas of Sections~\ref{sec:additive}--\ref{sec:isogenies}
evaluate the residue cohomology when, after an affine change of
coordinate, $P_D(Y)$ is Artin--Schreier-equivalent to $YR(Y)$,
with $R$ as in Section~\ref{sec:additive}.
Assume $k$ is finite. Let $k_D$ be the residue field of $\check F_D$
and choose $\phi_D\in W_{\check F_D}$ inducing geometric Frobenius.
Suppose there is a $W_{\check F_D}$-equivariant decomposition
\[
 M_D(T)\simeq B_D\otimes H_c^1(C_{R,\bar k_D},L)[\psi],
\]
where $C_R$ is defined over $k_D$ and, on a splitting extension
$M/\check F_D$, $B_D|_{W_M}=T(c_D)\otimes\Lpsi{\xi b(c_D)}$.
Write $\rho_{B_D}:W_{\check F_D}\to\operatorname{GL}_L(B_D)$ for its action.
If $\phi_D$ acts on the cohomology factor by $g_D^*\Frob_{k_D}$,
for a central-character-preserving automorphism
$g_D:C_{R,\bar k_D}\to C_{R,\bar k_D}$, then its operator on $M_D(T)$ is
\[
 \rho_{B_D}(\phi_D)\otimes g_D^*\Frob_{k_D}.
\]
After a residue extension making $A$ rational, the preceding formulas
evaluate the character lines; $g_D^*$ supplies their transport and may
change the maximal isotropic subspace. Without this tensor factorization,
use the complete transitions~\eqref{desc:torsor-cocycle}.

\section{Additive-polynomial Weil representations}\label{sec:tsushima}

Let $k=\F_q$, put $r=p$, $Q=p^e$ with $e\ge1$, and retain
$R$ and $C_R$ from Section~\ref{sec:additive}.
Choose $m>0$ prime to $p$ and put $d=\gcd\{p^i+1:a_i\ne0\}$,
so $p\nmid d$. Let $C_\Phi/\check F$ be the affine curve with coordinates $x,z$
\[
 z^p-z=\Phi(x),\qquad
 \Phi(x)=\sum_{a_i\ne0}a_it^{-m(p^i+1)/d}x^{p^i+1}
                     -t^{-m(Q+1)/d}x^Q,
\]
and define $V_{R,m,t}=H_c^1(C_{\Phi,\overline{\check F}},L)[\psi]$,
where $[\psi]$ is the eigenspace for pullback under
$(x,z)\mapsto(x,z+a)$ with eigenvalue $\psi(a)$ for every $a\in\F_p$.
The exponents are integers. This representation has
rank $Q$, since the reduced degree of the phase is $Q+1$.
Choose $\alpha,\beta,\gamma\in\check F^{\mathrm{sep}}$ satisfying
\begin{equation}\label{eq:tsushima-roots}
 \alpha^d=t,\quad s=\alpha^m,\quad
 E_R(\beta)=s^{-1},\quad
 \gamma^p-\gamma=\beta R(\beta).
\end{equation}
For $\sigma\in W_{\check F}$ set
\[
 A_\sigma=(\sigma\alpha/\alpha)^m,\quad
 b_\sigma=A_\sigma\sigma\beta-\beta,\quad
 c_\sigma=\sigma\gamma-\gamma-f_R(\beta,b_\sigma).
\]

Write $y=X$ and $a=Y$ for the coordinates of $C_R$, so that
$a^p-a=yR(y)$, and put $U_R=H_c^1(C_{R,\bar k},L)[\psi]$.
For $\sigma\in W_{\check F}$, define $n_\sigma\in\Z$ by the action
$c\mapsto c^{q^{-n_\sigma}}$ of $\sigma$ on $\bar k$.
Define $F_\sigma=\Frob_k^{n_\sigma}\in\operatorname{Aut}_L(U_R)$.

\begin{proposition}[Weil action]\label{res:tsushima}
The scalars $b_\sigma,c_\sigma$ lie in $\bar k$ and satisfy
$E_R(b_\sigma)=0$ and
$c_\sigma^p-c_\sigma=b_\sigma R(b_\sigma)$.
Define the geometric automorphism
$g_\sigma:C_{R,\bar k}\to C_{R,\bar k}$ by
\begin{equation}\label{eq:tsushima-action}
 g_\sigma(a,y)=
 \bigl(a+f_R(y,b_\sigma)+c_\sigma,
                   A_\sigma^{-1}(y+b_\sigma)\bigr).
\end{equation}
It preserves the central translations, so pullback induces
$g_\sigma^*:U_R\to U_R$.
There is an $L$-linear isomorphism $V_{R,m,t}\simeq U_R$ under which
$\sigma$ acts by the linear operator
\[
 T_\sigma=g_\sigma^*\circ F_\sigma\in\operatorname{Aut}_L(U_R).
\]
\end{proposition}
\begin{proof}
Every $A\in\mu_d(\bar k)$ satisfies
\[
 R(AX)=A^{-1}R(X),\quad
 E_R(AX)=AE_R(X),\quad
 f_R(AX,AY)=f_R(X,Y).
\]
The identities follow term by term from
$A^{p^i+1}=1$ whenever $a_i\ne0$.

Put $X=x/s$. Then the phase is $XR(X)-s^{-1}X^Q$.
The change of coordinates
\begin{equation}\label{eq:tsushima-coordinate}
 y=\beta-X,\qquad a=z+\gamma-f_R(X,\beta)
\end{equation}
gives $a^p-a=yR(y)$ by~\eqref{eq:additive-identity}.
It commutes with the central translations. The scaling identities above give
$E_R(b_\sigma)=0$. Since this polynomial is separable
with constant coefficients, $b_\sigma\in\bar k$.
Applying~\eqref{eq:additive-identity} again gives the
equation for $c_\sigma$, so it too is a residue constant.
Applying $\sigma$ to~\eqref{eq:tsushima-coordinate} while fixing
$x,z$ gives~\eqref{eq:tsushima-action}; its action on $\bar k$
contributes $F_\sigma$. Thus $T_\sigma=g_\sigma^*F_\sigma$
is the transported Weil action, and functoriality gives
$T_{\sigma\tau}=T_\sigma T_\tau$.
\end{proof}

Tsushima constructs this equal-characteristic representation
in~\cite[Definition~3.10]{Tsu24}.

\begin{remark}
Identity~\eqref{eq:additive-identity} and $f_R(0,Y)=0$ uniquely
determine $f_R$: two solutions differ by a constant in $\F_p$.
It is the polynomial of~\cite[Section~2 and Lemma~2.2]{Tsu24}.
The unnumbered display defining $\widetilde f$ between Remark~3.2
and~(3.3) of~\cite[Section~3.1]{Tsu24} has the misprint
$\widetilde a_j$ for $\widetilde a_i$ in its inner sum.
In equal characteristic, the printed coefficients give a polynomial
$f_{\rm alt}$.
For $R(X)=a_0X+a_1X^p+a_2X^{p^2}$, $a_2\ne0$, put
$\kappa=a_1-a_0$. Then
\[
 f_{\rm alt}(X,Y)-f_R(X,Y)=X^p\bigl(\kappa Y-(\kappa Y)^p\bigr).
\]
Take $K=k((\alpha))$, with $k$ finite and $\val(\alpha)=1$,
and choose $E_R(\beta)=\alpha^{-m}$ and
$\gamma^p-\gamma=\beta R(\beta)$, where $m>0$ and $p\nmid m$.
The valuation $\val(\beta)=-m/p^4$ and $\deg E_R=p^4$ give total
ramification of degree $p^4$; the normalized pole order
$m(p^2+1)$ of $\beta R(\beta)$ gives the further degree $p$.
After enlarging $k$ to contain all $b,c$ with
$E_R(b)=0$ and $c^p-c=bR(b)$, the maps
$\beta\mapsto\beta+b$, $\gamma\mapsto\gamma+f_R(\beta,b)+c$
are automorphisms.
If $\kappa\ne0$, some $b$ has $h=\kappa b-(\kappa b)^p\ne0$,
since $|\ker E_R|=p^4>p$. Using $f_{\rm alt}$ changes the central
constant to $c-\beta^ph$, of valuation $-m/p^3$, and gives
\[
 f_{\rm alt}(\beta,b)^p-f_{\rm alt}(\beta,b)
       -bR(\beta)-\beta R(b)=\beta^{p^2}h^p-\beta^ph,
\]
of valuation $-m/p^2$. Thus the integrality assumption (3.3)
of~\cite[Lemma~3.4]{Tsu24} fails for $f_{\rm alt}$; for $f_R$
the difference is zero and the central constant is $c$.
\end{remark}

Put $K=k((\eta^{-1}))$ and
$\widehat{\mathcal L}_R=\widehat{\Lpsi{XR(X)}}$ on $\A^1_{\eta,k}$,
using the Fourier sheaf of Section~\ref{sec:isogenies} with dual
coordinate $\eta$.

\begin{corollary}[Fourier realization and Swan conductor]\label{res:tsushima-fourier}
Adjoin $u$ with $t=u^{Qd}$, choosing $\alpha=u^Q$, and put
$\eta=-u^{-m}$. Let
$\iota_\eta:\Spec k((u))\to\Spec K$ be induced by
$\eta^{-1}\mapsto-u^m$. Then
\begin{equation}\label{eq:tsushima-fourier}
 V_{R,m,t}|_{G_{k((u))}}
       \simeq\iota_\eta^*(\widehat{\mathcal L}_R|_{\Spec K}).
\end{equation}
The infinity germ of $\widehat{\mathcal L}_R$ is
$\mathfrak F_{(\infty,\infty)}(\Lpsi{XR(X)})$, and
\[
 \Sw_{\check F}V_{R,m,t}=m(Q+1)/d.
\]
The Weil action is the action in Proposition~\ref{res:tsushima}.
\end{corollary}
\begin{proof}
The sheaf $\Lpsi{XR(X)}$ is lisse on $\A^1$ and has Swan conductor
$Q+1$ at infinity. The stationary-phase decomposition recalled before
Proposition~\ref{tame:boundary} therefore identifies the stated germ.
Over $k((u))$, the phase defining $V_{R,m,t}$ is
$XR(X)+(\eta X)^Q$. Put $H(X)=\sum_{j=0}^{e-1}(\eta X)^{p^j}$.
Then $(\eta X)^Q-\eta X=H^p-H$ and $H(0)=0$, identifying the
covering with the Fourier integrand and proving
\eqref{eq:tsushima-fourier}.

By \cite[Theorem~2.4.3(iii)(b)]{Lau87}, the infinity germ has
rank $Q$ and Swan conductor $Q+1$. The map
$\eta^{-1}\mapsto-u^m$ has tame degree $m$, so its pullback has
Swan conductor $m(Q+1)$.
The $Q$-power map $k((u))\to k((\alpha))$ is a field isomorphism
preserving normalized valuations. Composed after the inclusion
$k((\alpha))\hookrightarrow k((u))$, it is the $e$th iterate of
absolute Frobenius. Its pullback on the \'etale site is canonically
the identity, so this inclusion preserves Swan conductors.
Since $k((\alpha))/\check F$ is tame of degree $d$, tame restriction gives
$d\,\Sw_{\check F}V_{R,m,t}=m(Q+1)$, as in
\cite[Corollary~3.15]{Tsu24}.
\end{proof}

For odd $p$, the case $e=0$ is the quadratic case of
Lemma~\ref{gauss:line}. The pair $(p,e)=(2,0)$ is excluded:
$a_0X^2$ is Artin--Schreier-equivalent to the linear phase
$a_0^{1/2}X$.

\section{The determinant and local epsilon factors}\label{sec:epsilon}

Assume $k=\F_q$, and use the character $\psi:\F_p\to L^\times$
of Section~\ref{sec:main}. Let $T_0$ be the henselization of
$\A^1_k$ at $x=0$, let $\eta_0$ be its generic point, and let
$j:\eta_0\hookrightarrow T_0$ be the inclusion. Let $V$ be a coefficient
in the Galois or Weil category over $F=k((x))$, viewed on $\eta_0$
through completion.
For a local field $K$ of characteristic $p$ with finite residue field,
write $\Rec_K:K^\times\to W_K^{\rm ab}$ for local reciprocity,
normalized by geometric Frobenius. For a nonzero meromorphic
differential $\omega$ on $K$, put
$\psi_{K,\omega}(u)=\psi(\Tr_{k_K/\F_p}\Res_K(u\omega))$
and normalize additive Haar measure $du$ by
$\operatorname{vol}(\mathcal O_K)=1$.

For a coefficient $U$ of $W_K$, recall that
$\varepsilon_0(U,\omega)=\varepsilon(\Spec\mathcal O_K,j_{K!}U,\omega)$,
where $j_K:\Spec K\hookrightarrow\Spec\mathcal O_K$ is the inclusion.
These local constants are multiplicative in short exact sequences.
For a finite separable extension $K'/K$ and a virtual representation
$U'$ of $W_{K'}$ of rank zero, they satisfy
$\varepsilon_0(\Ind_{W_{K'}}^{W_K}U',\omega)
=\varepsilon_0(U',\omega|_{K'})$.
Together with the rank-one normalization, these properties
characterize them~\cite[Theorem~3.1.5.4 and Remark~3.1.5.7]{Lau87}.

For a rank-one coefficient $U$, let $\chi:K^\times\to L^\times$ be its
character under $\Rec_K$. Put $a(\chi)=0$ when $\chi$ is unramified;
otherwise let it be the least $a\ge1$ with
$\chi(1+\mathfrak m_K^a)=1$, where $\mathfrak m_K$ is the maximal
ideal of $\mathcal O_K$. For a uniformizer $\varpi_K$, put
$n=\ord_K(\omega/d\varpi_K)$ and $q_K=|k_K|$. The normalization is
\[
 \varepsilon_0(\chi,\omega)=
 \begin{cases}
 -\chi(\varpi_K)^{n+1}q_K^n,&a(\chi)=0,\\
 \displaystyle\int_{\varpi_K^{-a(\chi)-n}\mathcal O_K^\times}
       \chi(u)^{-1}\psi_{K,\omega}(u)\,du,&a(\chi)>0.
 \end{cases}
\]
This is the rank-one local constant of~\cite[(3.1.3.2)]{Lau87}
multiplied by $\det(-\Frob_{k_K};U^{I_K})$ to pass from $j_{K*}U$
to $j_{K!}U$~\cite[Theorem~3.1.5.4(iii),(v)]{Lau87}.
Here we take $K=F$ and $\omega=dx$, so $n=0$ and
$\varepsilon_0(V,dx)=\varepsilon(T_0,j_!V,dx)$.

\begin{proposition}[The Fourier determinant]\label{eps:determinant}
For $W=\mathfrak F_{(0,\infty)}V$ and $N=\dim W$, one has
\begin{equation}\label{eq:fourier-determinant}
 \varepsilon_0(V,dx)=(-1)^N\det(W)(\Rec_{\check F}(t)).
\end{equation}
\end{proposition}
\begin{proof}
For Galois coefficients this is Laumon's determinant formula
\cite[Theorem~3.6.2(i)(a)]{Lau87}. We extend it to the stated Weil category.

Multiplicativity and finite extension of coefficients reduce the identity
to absolutely irreducible representations.
Write $\rho:W_F\to\operatorname{GL}_L(V)$ for the action, choose an
arithmetic Frobenius lift $\varphi\in W_F$, and define
$\Phi_V=\rho(\varphi)\in\operatorname{GL}_L(V)$.
Wild inertia has finite image
$A$ by Lemma~\ref{tame:finite}. Modulo its kernel, choose a tame complement
as in Lemma~\ref{rad:finite-tame}. A power of its generator centralizes
$A$. Arithmetic Frobenius conjugates this power to its $|k|$th power
times an element of $A$; raising it further to $|A|$ kills this commuting
factor. Thus its monodromy operator $J$ satisfies
$\Phi_V J\Phi_V^{-1}=J^{|k|}$.
Its finite set of eigenvalues is stable under $z\mapsto z^{|k|}$,
so all eigenvalues are roots of unity. Replacing $J$ by a power makes
it unipotent. The nonzero space $\ker(J-1)$ is stable under inertia
and Frobenius, hence equals the whole representation by irreducibility.
The inertia image is therefore finite.

A power of Frobenius centralizes this image and, by Schur's lemma, acts
as a scalar. After adjoining a root of the scalar, an unramified twist
makes that power act trivially. Thus the representation is
$V_0\otimes\chi$, with $V_0$ of finite image and $\chi$ unramified.
If $\chi$ sends geometric Frobenius to $\alpha$, twisting $V_0$
by $\chi$ multiplies its epsilon factor by
$\alpha^{\rk V_0+\Sw V_0}$
\cite[(3.1.5.6)]{Lau87}.
The \hyperlink{lem:weil-fourier}{lemma on Weil coefficients} in
Section~\ref{sec:fourier-conventions} shows that the local Fourier
functor commutes with unramified twists. Thus the determinant is
multiplied by $\alpha^N$, where
$N=\rk V_0+\Sw V_0$ by \eqref{eq:fourier-ranks}.
This proves the identity after the coefficient extension and hence
over $L$.
\end{proof}

\begin{corollary}[Epsilon factors from stationary reduction]\label{cor:epsilon}
Let $E/F$, $H$, and $T$ be the taming data of Theorem~\ref{thm:main},
and put $N=\rk V+\Sw_F(V)$. With $C_{(0,\infty)}(E,T)$ as in
Section~\ref{sec:descent}, one has
\[
 \varepsilon_0(V,dx)
   =(-1)^N\left[\det\!\left(C_{(0,\infty)}(E,T)^H\right)\right]
       \bigl(\Rec_{\check F}(t)\bigr).
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:main} gives
$W\simeq C_{(0,\infty)}(E,T)^H$.
Substitute this isomorphism in \eqref{eq:fourier-determinant}.
\end{proof}
For the data of Proposition~\ref{leg:formula} with $\rk\mathcal T=1$
and $z=0$, take $V=f_*\mathcal G$. That proposition identifies
$W=\mathfrak F_{(0,\infty)}V$ with $\check f_*\mathcal G_{\rm stat}$.
The corollary then gives the determinant--epsilon formula of
Abbes and Saito~\cite[Theorem~9.2, equation~(9.2.1)]{AS10}.

Fix a field embedding $\iota:L\hookrightarrow\mathbb C$.
Put $V_\iota=V\otimes_{L,\iota}\mathbb C$ and
$\Psi_{dx}=\iota\circ\psi_{F,dx}$. This additive character has conductor
zero, and the measure giving $k[[x]]$ volume one is self-dual.
Write $\varepsilon_{\rm Lan}(s,V_\iota,\Psi_{dx})$ for Langlands's
epsilon factor~\cite[pp.~5--6, Theorem~A]{Lan70}. For a quasi-character
$\chi:F^\times\to\mathbb C^\times$, its value at $s=\tfrac12$ is the
local constant $\Delta_F(\chi,\Psi_{dx})$ used in the First and Second
Main Lemmas~\cite[Section~2.2, equation~(3)]{UedFML},
\cite[Section~2.1]{UedSML}.

\begin{proposition}[Comparison with Langlands's normalization]\label{eps:langlands}
Suppose that $V$ has finite inertia image.
Let $\Phi:V^{I_F}\to V^{I_F}$ be the operator induced by a geometric
Frobenius lift, and put
$a_F(V)=\Sw_F(V)+\dim_LV-\dim_LV^{I_F}$. Then
\begin{equation}\label{eq:epsilon-langlands}
 \varepsilon_{\rm Lan}\!\left(\tfrac12,V_\iota,\Psi_{dx}\right)
 =q^{-a_F(V)/2}
   \frac{\iota\bigl(\varepsilon_0(V,dx)\bigr)}
        {\iota\bigl(\det(-\Phi\mid V^{I_F})\bigr)}.
\end{equation}
In particular, if $V^{I_F}=0$ and $N=\rk V+\Sw_F(V)$, then
\[
 \varepsilon_{\rm Lan}(\tfrac12,V_\iota,\Psi_{dx})
     =q^{-N/2}\iota(\varepsilon_0(V,dx)).
\]
\end{proposition}
\begin{proof}
The denominator removes the factor for $j_!$ rather than $j_*$
\cite[Theorem~3.1.5.4(iii),(v) and Remark~3.1.5.8]{Lau87}.
After applying $\iota$, the integral for a ramified character of
conductor $m>0$ is $q^{m/2}\Delta_F(\chi,\Psi_{dx})$: after rescaling by $x^m$,
the finite Gauss sum has absolute value $q^{m/2}$ by finite Fourier
orthogonality. For an unramified character it is $-\chi(x)$, whereas
$\Delta_F(\chi,\Psi_{dx})=1$. Multiplicativity and induction extend
this comparison to finite-inertia Weil representations, using
\eqref{eq:conductor-induction} and the induction characterization in
\cite[Theorem~A]{Lan70}.
For $V^{I_F}=0$, the determinant of the operator on the zero space is
one and $a_F(V)=N$, giving the last assertion.
\end{proof}
Corollary~\ref{cor:epsilon} and Proposition~\ref{eps:langlands}
therefore also compute the Langlands-normalized factor.

\section*{Acknowledgments}
This paper was developed extensively with the assistance of ChatGPT (OpenAI), which was used to construct and refine arguments, carry out and check calculations, organize the proof, and develop the exposition. The author guided this process through iterative prompts and critically examined the mathematical progress at each stage, revising and verifying the arguments until the manuscript reached its present form.

\end{document}